\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Bombieri--Lang and diagonal systems]{Bombieri--Lang and the main conjecture for systems of diagonal equations}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\subjclass[2020]{11D45, 11L15, 11P55, 14G05, 14B05, 42B05, 42B20}
\keywords{Systems of diagonal equations, mean values of exponential sums, Bombieri--Lang conjecture, rational points, discrete restriction, canonical singularities, log canonical thresholds, oscillatory integrals, number fields}
\date{}

\begin{abstract}
Let $k_1<k_2<\dots<k_t$ be positive integers with sum $K$, and let $J_{s,\mathbf{k}}(X)$ denote the number of solutions of the system $\sum_{i=1}^s(x_i^{k_j}-x_{s+i}^{k_j})=0$ $(1\leqslant j\leqslant t)$ in positive integers $x_i$ not exceeding $X$. Assuming the weak Bombieri--Lang conjecture over $\mathbb{Q}$, we establish the main conjecture $J_{s,\mathbf{k}}(X)\ll X^{s+\varepsilon}+X^{2s-K}$ for every such system, and an asymptotic formula when $s>K$. When $t=1$ the critical case $s=K$ is Hypothesis $K^*$, which we deduced earlier from the same conjecture. With arbitrary complex weights, we obtain the conjectured discrete restriction estimates for every such system, up to a factor $X^\varepsilon$. In the proof, a block of variables is lifted to a family of complete intersections. For general values of the parameters these have canonical singularities, and are then of general type, as soon as the diagonal complete intersection attached to the block has log canonical threshold equal to its codimension. We establish this property unconditionally, in the sharp range for the size of the block, through a mean value estimate for an oscillatory integral over $\mathbb{C}$. The estimates at the critical exponent extend to number fields.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Let $t\geqslant 1$, let $\mathbf{k}=(k_1,\dots,k_t)$ be a vector of integers with $1\leqslant k_1<k_2<\dots<k_t$, and put $K=k_1+\dots+k_t$. Denote by $J_{s,\mathbf{k}}(X)$ the number of integral solutions of the system
\begin{equation}\label{system}
\sum_{i=1}^s\bigl(x_i^{k_j}-x_{s+i}^{k_j}\bigr)=0\quad(1\leqslant j\leqslant t)
\end{equation}
with $1\leqslant x_i\leqslant X$ for $1\leqslant i\leqslant 2s$. Write $e(\theta)$ for $e^{2\pi i\theta}$. By orthogonality, one has
\[
J_{s,\mathbf{k}}(X)=\int_{[0,1)^t}\Bigl|\sum_{1\leqslant x\leqslant X}e(\alpha_1x^{k_1}+\dots+\alpha_tx^{k_t})\Bigr|^{2s}\,\mathrm{d}\boldsymbol{\alpha}.
\]
We define $J_{s,\mathbf{k}}(X)$ by this formula for every real number $s\geqslant 1$. For integers $s$, the diagonal solutions, and an application of Cauchy's inequality to the values taken by the $t$ power sums, give the lower bound $J_{s,\mathbf{k}}(X)\gg X^s+X^{2s-K}$; compare \cite[Theorem~2]{Woo1993}. The main conjecture asserts that, for each $\varepsilon>0$, one has
\begin{equation}\label{MC}
J_{s,\mathbf{k}}(X)\ll X^{s+\varepsilon}+X^{2s-K}.
\end{equation}
When $k_t\geqslant 3$, this is conjectured in \cite{Woo1993} in the sharper form in which the factor $X^\varepsilon$ is absent. The restriction on $k_t$ is necessary. For $\mathbf{k}=(1,2)$ and $s=3$, Rogovskaya \cite{Rog1986} showed that $J_{3,\mathbf{k}}(X)=(18/\pi^2)X^3\log X+O(X^3)$; see \cite[\S1]{VW1995}. For Vinogradov's system $\mathbf{k}=(1,2,\dots,t)$ the estimate \eqref{MC} is now a theorem \cite{BDG2016,Woo2016,Woo2019}, and the case $\mathbf{k}=(2,3,\dots,t+1)$ was settled recently \cite{Woo2026}. For general $\mathbf{k}$, the bound $J_{s,\mathbf{k}}(X)\ll X^{s+\varepsilon}$ is known for $s\leqslant\frac12t(t+1)$, by \cite{Woo2019}. In the other direction, the bound $J_{s,\mathbf{k}}(X)\ll X^{2s-K+\varepsilon}$ holds for $s\geqslant\frac12k_t(k_t+1)$. This follows from Vinogradov's mean value theorem, on summing over the values taken by the power sums whose exponents do not occur in $\mathbf{k}$. When $s>\frac12k_t(k_t+1)$ the factor $X^\varepsilon$ can then be removed by the circle method, and there is an asymptotic formula; see Corollary~\ref{cor:unconditional}. Unless $\mathbf{k}$ is $(1,2,\dots,t)$, the critical case $s=K$ lies strictly between these two ranges. For $t=1$ and $k_1\geqslant 3$ the critical case of \eqref{MC} is Hypothesis $K^*$, which remains open; in \cite{DW2026} it is deduced from the weak Bombieri--Lang conjecture. Apart from the systems with $\mathbf{k}=(1,2,\dots,t)$ and $\mathbf{k}=(2,3,\dots,t+1)$, we are not aware of any for which the critical case is settled. For example, when $\mathbf{k}=(1,3)$ the conjectured bound $J_{4,\mathbf{k}}(X)\ll X^{4+\varepsilon}$ would sharpen the estimate $J_{4,\mathbf{k}}(X)\ll X^{13/3+\varepsilon}$ of \cite[Theorem~1.1]{Woo2015}.

Suppose now that $s$ is an integer. When $s$ is small, more is known and more is expected. Call a solution of \eqref{system} diagonal when $(x_{s+1},\dots,x_{2s})$ is a permutation of $(x_1,\dots,x_s)$. The number of diagonal solutions is $s!X^s+O(X^{s-1})$, and it is widely believed that they dominate whenever $s<K$, so that $J_{s,\mathbf{k}}(X)\sim s!X^s$ in this range; see \cite{Woo1996}. When $s\leqslant t$ every solution is diagonal, by a theorem of Steinig \cite{Ste1971}. When $s=t+1$ and $k_t\geqslant 2$, it is shown in \cite[Theorem~1]{Woo1993} that $J_{t+1,\mathbf{k}}(X)\ll X^{t+1}(\log 2X)^A$ for some number $A$ depending on $\mathbf{k}$. A paucity of non-diagonal solutions has been established in a number of cases, in the shape $J_{s,\mathbf{k}}(X)=s!X^s+O(X^{s-\delta})$ with $\delta>0$. Among them are Vinogradov's system with $s=t+1$ and $t\geqslant 3$, together with some of its relatives \cite{VW1995,VW1997,Woo2023}, several pairs of equations with $s=3$ \cite{SkW1997,VW1995,Woo1996}, and systems whose exponents are sufficiently large in terms of $s$ \cite{SW2010}. These papers contain further references. For Vinogradov's system with $t=2$ and $s=3$ there is no paucity, by the formula of Rogovskaya quoted above. For larger values of $s$, the mean values in which the variables are restricted to smooth numbers have been estimated by iterative methods; see \cite{Woo1991} for pairs of equations and \cite{Woo1997} for general systems. The bounds obtained in \cite[Theorem~1]{Woo1997} have the shape $X^{2s-K+\Delta_s+\varepsilon}$, in which the positive number $\Delta_s$ decays exponentially as $s$ grows.

We follow \cite{DW2026} in assuming the weak form of the conjecture of Bombieri and Lang \cite{Lan1986}.

\begin{conjecture}[Weak Bombieri--Lang over $\mathbb{Q}$]\label{conj:BL}
If $V/\mathbb{Q}$ is a smooth projective geometrically integral variety of positive dimension with big canonical bundle, then $V(\mathbb{Q})$ is contained in a proper Zariski closed subset of $V$.
\end{conjecture}

\begin{theorem}\label{thm:main}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d$ be an integer with $d\geqslant 3$. Then one has
\[
J_{K,\mathbf{k}}(X)\ll_{\mathbf{k},d}X^{K+2/d}.
\]
Consequently, for every real number $s\geqslant 1$ and every $\varepsilon>0$, one has
\begin{equation}\label{MCsharp}
J_{s,\mathbf{k}}(X)\ll_{\mathbf{k},s,\varepsilon}X^{s+\varepsilon}+X^{2s-K}.
\end{equation}
Moreover, for every real number $s>K$ there are positive numbers $C$ and $\eta$, depending only on $\mathbf{k}$ and on $s$, such that
\begin{equation}\label{asymp}
J_{s,\mathbf{k}}(X)=CX^{2s-K}+O\bigl(X^{2s-K-\eta}\bigr).
\end{equation}
\end{theorem}

Thus, conditionally on weak Bombieri--Lang, the main conjecture \eqref{MC} holds for every system \eqref{system}, and the mean value has an asymptotic formula as soon as $s>K$. The number $C$ in \eqref{asymp} is the product of the singular series and the singular integral of the system, which are defined in \S\ref{ss:circle}. The estimate at the critical exponent is the only conditional input. The other assertions follow from it, by H\"older's inequality when $s<K$ and by the circle method when $s>K$, and this part of the argument applies to every system. We show in Theorem~\ref{thm:circle} that if $s_0\geqslant K$ and $J_{s_0,\mathbf{k}}(X)\ll X^{2s_0-K+\varepsilon}$ for every $\varepsilon>0$, then $J_{s,\mathbf{k}}(X)$ has an asymptotic formula of the shape \eqref{asymp} for every $s>s_0$. Away from a thin set of major arcs, the exponential sum saves a power of $X$ over the trivial bound, by a Weyl-type estimate that is available for every system, and the estimate at the exponent $s_0$ then disposes of the minor arcs. On the major arcs the usual approximations apply, and the same estimate, used at a smaller scale, shows that the singular series and the singular integral converge when $s>s_0$.

In the range $s\leqslant K$ the estimate \eqref{MCsharp} retains the factor $X^\varepsilon$, in accordance with \eqref{MC}. The sharper form of the conjecture that is proposed in \cite{Woo1993} for $k_t\geqslant 3$ remains open in this range. When $s=K$ the method gives the bound $X^{K+2/d}$ for each $d$, and when $s<K$ the question is that of the paucity of non-diagonal solutions.

When $t=1$ and $k_1\geqslant 3$, the first assertion of Theorem~\ref{thm:main} is contained in \cite[Theorem~1.2]{DW2026}. For Vinogradov's system that assertion is weaker than what is known unconditionally \cite{BDG2016,Woo2016,Woo2019}, and the others then hold unconditionally, by Corollary~\ref{cor:unconditional}. We include that case only because the method treats all systems alike. When $\mathbf{k}=(1)$ the assertions are elementary. Since the hypothesis is qualitative, the implied constants are ineffective, here and in all the conditional results below.

Alp\"oge has recently announced that he and a collaborator have proved Vojta's conjecture \cite{Voj1987} and, among other results, a qualitative form of the Bombieri--Lang conjecture \cite{Alp2026}. Lean statements of these results have been released, but the proofs have not yet appeared. The qualitative statement allows number fields both for the variety and for its points, and taking both fields to be $\mathbb{Q}$ gives Conjecture~\ref{conj:BL}.\footnote{The statement is in the file \texttt{BombieriLangConjecture.lean} of the archive \cite{Alp2026}, which ends with the declaration \texttt{theorem statement :\ Statement}. One clause of the proposition \texttt{Statement} asserts the following. Let $V$ be a projective variety of general type and of positive dimension over a number field $k$. Then, for every number field $F\supseteq k$, the set $V(F)$ lies on a hypersurface that does not contain $V$. This is statement~(a) of the entry for the file in \cite{Desc2026}. In the file, general type is defined through valuations of the function field. A variety $V$ as in Conjecture~\ref{conj:BL} satisfies that definition: take the algebraically independent ratios of the sections defining a generically finite pluricanonical map of $V$, and note that these sections are regular at the centre of every divisorial valuation, by properness and smoothness.} If the announced proof is confirmed, then the conditional results of this paper hold unconditionally.

The method also handles coefficients and arbitrary right-hand sides.

\begin{theorem}\label{thm:coeff}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $d$ be an integer with $d\geqslant 3$, and let $a\in(\mathbb{Q}^\times)^{2K}$. Then one has
\[
\#\Bigl\{z\in\mathbb{Z}^{2K}\cap[-P,P]^{2K}:\ \sum_{i=1}^{2K}a_iz_i^{k_j}=\nu_j\ (1\leqslant j\leqslant t)\Bigr\}\ll_{a,\mathbf{k},d}P^{K+2/d}
\]
uniformly for $\nu\in\mathbb{Q}^t$ and $P\geqslant 1$.
\end{theorem}

The first assertion of Theorem~\ref{thm:main} follows from the case of Theorem~\ref{thm:coeff} in which $\nu=0$ and the vector $a$ has $K$ entries equal to $1$ and $K$ entries equal to $-1$. Theorem~\ref{thm:coeff} and the first assertion of Theorem~\ref{thm:main} extend to number fields, with the hypothesis unchanged; see Theorems~\ref{thm:nf} and \ref{thm:nfmean}.

The method applies also when the variables are confined to an arbitrary set of integers, and when the solutions are counted with weights. For a finite set $\mathcal{A}$ of integers, let $J_{s,\mathbf{k}}(\mathcal{A})$ denote the number of solutions of \eqref{system} with $x_i\in\mathcal{A}$ for $1\leqslant i\leqslant 2s$.

\begin{theorem}\label{thm:sets}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d$ be an integer with $d\geqslant 3$. Then for every $X\geqslant 1$ and every set $\mathcal{A}$ of integers of absolute value at most $X$, one has
\[
J_{K,\mathbf{k}}(\mathcal{A})\ll_{\mathbf{k},d}X^{2/d}(\#\mathcal{A})^K.
\]
\end{theorem}

For example, the number of solutions of \eqref{system} with $s=K$ in prime numbers not exceeding $X$ is $O(X^{K+2/d}(\log 2X)^{-K})$. Now let $X\geqslant 1$, and let $\mathfrak{w}=(\mathfrak{w}_x)$ be a family of complex numbers indexed by the integers $x$ with $|x|\leqslant X$. Put
\[
f(\boldsymbol{\alpha};\mathfrak{w})=\sum_{|x|\leqslant X}\mathfrak{w}_x\,e(\alpha_1x^{k_1}+\dots+\alpha_tx^{k_t}).
\]
By orthogonality, for every positive integer $s$ one has
\begin{equation}\label{orth}
\int_{[0,1)^t}|f(\boldsymbol{\alpha};\mathfrak{w})|^{2s}\,\mathrm{d}\boldsymbol{\alpha}=\sum_x\mathfrak{w}_{x_1}\cdots\mathfrak{w}_{x_s}\,\overline{\mathfrak{w}_{x_{s+1}}\cdots\mathfrak{w}_{x_{2s}}},
\end{equation}
in which the sum is over the solutions $x$ of \eqref{system} with $|x_i|\leqslant X$ for every $i$. Thus the mean value on the left counts each solution with a weight, and it equals $J_{s,\mathbf{k}}(\mathcal{A})$ when $\mathfrak{w}$ is the indicator function of a set $\mathcal{A}$.

\begin{theorem}\label{thm:weights}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d$ be an integer with $d\geqslant 3$. Then for every $X\geqslant 1$ and every family $\mathfrak{w}$ as above, one has
\[
\int_{[0,1)^t}|f(\boldsymbol{\alpha};\mathfrak{w})|^{2K}\,\mathrm{d}\boldsymbol{\alpha}\ll_{\mathbf{k},d}X^{2/d}\Bigl(\sum_{|x|\leqslant X}|\mathfrak{w}_x|^2\Bigr)^K.
\]
Consequently, for every real number $s\geqslant 1$ and every $\varepsilon>0$, one has
\[
\int_{[0,1)^t}|f(\boldsymbol{\alpha};\mathfrak{w})|^{2s}\,\mathrm{d}\boldsymbol{\alpha}\ll_{\mathbf{k},s,\varepsilon}X^\varepsilon\bigl(1+X^{s-K}\bigr)\Bigl(\sum_{|x|\leqslant X}|\mathfrak{w}_x|^2\Bigr)^s.
\]
\end{theorem}

The second estimate of Theorem~\ref{thm:weights} is the discrete restriction estimate that is conjectured for the curve $(x^{k_1},\dots,x^{k_t})$, apart from the factor $X^\varepsilon$ when $s>K$; see \cite[\S1]{HH2018} and \cite[\S1]{HW2022}. Apart from this factor, it contains the estimate \eqref{MCsharp}. Unconditionally, the estimate is known for every $\mathbf{k}$ when $s\leqslant\frac12t(t+1)$, by \cite[Theorem~1.1]{Woo2019}. For Vinogradov's system this covers the critical exponent, and the case $s>K$ then follows from the trivial bound for $f(\boldsymbol{\alpha};\mathfrak{w})$; see also \cite[\S4]{BDG2016}. So for Vinogradov's system the estimates of Theorem~\ref{thm:weights} are known unconditionally. For most other systems the estimate is not known at the critical exponent. The curve $(x,x^3)$ is a case in point. Here $K=4$. The estimate with $s\leqslant 3$ goes back to Bourgain \cite{Brg1993}, and Hughes and Wooley \cite{HW2022} established it for $s\geqslant 5$, after earlier work for larger exponents that is described there. Theorem~\ref{thm:weights} supplies the range $3<s<5$, which contains the critical exponent, conditionally. When $t=1$ and $k_1\geqslant 3$, the factor $X^\varepsilon$ can be removed in the range $s>K$ by means of a theorem of Henriot and Hughes \cite{HH2018}, who drew this conclusion from Hypothesis $K$; see Corollary~\ref{cor:powers}. Both theorems extend to number fields; see Theorem~\ref{thm:nfweights}.

Theorems~\ref{thm:sets} and \ref{thm:weights} are proved in \S\ref{sec:thin}. They rest on the fact that, under weak Bombieri--Lang and outside a fixed hypersurface, a suitable block of $K$ variables represents each vector at most $O(X^{2/d})$ times. For every system other than Vinogradov's, every block of $K$ variables is suitable. For Vinogradov's system the suitable blocks are those whose coefficients have nonzero sum, and there are enough of them. When $t=1$ the bound for a block is the observation, made in \cite[Remark~4.2]{DW2026}, that Hypothesis $K$ of Hardy and Littlewood holds away from a hypersurface, although the hypothesis itself fails for cubes \cite{Mah1936}. A pointwise bound of this kind is what the weights require. When $t=1$, the estimates of Theorem~\ref{thm:weights} are immediate under Hypothesis $K$, as is observed in \cite{HH2018}, whereas Hypothesis $K^*$, which is a mean value, is not known to imply them. So Theorem~\ref{thm:weights} is not a formal consequence of Theorem~\ref{thm:main}.

The proofs of these theorems have a geometric part and an analytic part, which meet in a condition on singularities. For $m\geqslant 1$ and $a\in(\mathbb{C}^\times)^m$ put
\[
F_{a,j}(z)=\sum_{i=1}^ma_iz_i^{k_j}\quad(1\leqslant j\leqslant t),
\]
and write $F_a$ for the morphism from $\mathbb{A}^m$ to $\mathbb{A}^t$ having these $t$ polynomials as its components. Let $\widehat{\Gamma}_a$ denote the fibre of $F_a$ over the origin, which is the closed subscheme of $\mathbb{A}^m$ defined by the vanishing of all the polynomials $F_{a,j}$. When $m\geqslant 2$ it is the affine cone over the closed subscheme $\Gamma_a$ of $\mathbb{P}^{m-1}$ defined by the same polynomials.

\begin{definition}\label{def:LC}
We say that \emph{$(\mathrm{LC}_a)$ holds} if the pair $(\mathbb{A}^m,t\cdot\widehat\Gamma_a)$ is log canonical.
\end{definition}

Here pairs are understood as in \cite{EM2004}, and the notions involved are recalled in \S\ref{sec:prelim}. The condition says that the ideal of $\widehat\Gamma_a$ has log canonical threshold at least $t$ at every point of $\widehat\Gamma_a$. It implies that $\widehat\Gamma_a$ is reduced, and that it is a complete intersection of codimension $t$ in $\mathbb{A}^m$; see Lemma~\ref{lem:reducedCI}. The threshold of a subscheme of codimension $t$ is at most $t$, so the condition asks for the largest possible value. When $\widehat\Gamma_a$ is normal and of codimension $t$, inversion of adjunction \cite[Corollary~3.2]{EM2004} shows that $(\mathrm{LC}_a)$ holds if and only if $\widehat\Gamma_a$ has log canonical singularities.

\begin{theorem}\label{thm:general}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and suppose that $K\geqslant 2$. Let $m\in\{K,K+1\}$, with $t\geqslant 2$ in case $m=K+1$, and let $d$ be an integer with $d\geqslant 3$. Let $a\in(\mathbb{Q}^\times)^{2K}$ be such that every set of $K+1$ indices in $\{1,\dots,2K\}$ contains a set $J$ of $m$ indices for which $(\mathrm{LC}_{a_J})$ holds, where $a_J=(a_i)_{i\in J}$. Then the estimate of Theorem~\ref{thm:coeff} holds for the vector $a$, uniformly for $\nu\in\mathbb{Q}^t$ and $P\geqslant 1$.
\end{theorem}

The hypothesis of Theorem~\ref{thm:general} is satisfied in the following cases. Put
\[
\kappa=\max\bigl\{K,\ \tfrac12t(t+1)+1\bigr\}.
\]
One has $K\geqslant\frac12t(t+1)$, with equality exactly when $\mathbf{k}=(1,2,\dots,t)$. Thus $\kappa=K+1$ for Vinogradov's system, and $\kappa=K$ for every other system.

\begin{theorem}\label{thm:LCplus}
Let $m\geqslant\kappa$ and let $a\in(\mathbb{C}^\times)^m$. Then the morphism $F_a$ is flat and surjective, and for each of its fibres $Z$ the pair $(\mathbb{A}^m,t\cdot Z)$ is log canonical. In particular, the condition $(\mathrm{LC}_a)$ holds, and every fibre of $F_a$ is a reduced complete intersection.
\end{theorem}

The condition $(\mathrm{LC}_a)$ in turn implies the other assertions of Theorem~\ref{thm:LCplus}, for every $m$; see Lemma~\ref{lem:flatF}. When $K\geqslant 2$, Theorems~\ref{thm:general} and \ref{thm:LCplus} give Theorem~\ref{thm:coeff}, on taking $m=\kappa$. When $K=1$ the system is a single linear equation in two variables, and Theorem~\ref{thm:coeff} is trivial. For $t=1$, Theorem~\ref{thm:LCplus} expresses the familiar fact that a diagonal form of degree $k$ in at least $k$ variables has log canonical threshold $1$.

Theorem~\ref{thm:LCplus} does not depend on Conjecture~\ref{conj:BL}, and its proof is analytic. By the analytic description of the log canonical threshold \cite{Mus2012}, its main assertion means that for each $\nu\in\mathbb{C}^t$ the function $\|F_a(z)-\nu\|^{-2\sigma}$ is locally integrable on $\mathbb{C}^m$ for every $\sigma<t$. A Fourier transformation on $\mathbb{C}^t$ reduces this to a mean value estimate of order $m$ for the oscillatory integral
\[
I(\alpha)=\int_{\mathbb{C}}\varphi(z)\,e\bigl(\mathrm{Re}(\alpha_1z^{k_1}+\dots+\alpha_tz^{k_t})\bigr)\,\mathrm{d}A(z)\quad(\alpha\in\mathbb{C}^t),
\]
in which $\varphi$ is a smooth cutoff. This mean value is the singular integral of the block system over the complex numbers. The integral satisfies the bound $|I(\alpha)|\ll H(\alpha)^{-2}$, where $H(\alpha)$ is formed from the Taylor coefficients of the phase. This is the complex analogue of the estimate with which Arkhipov, Karatsuba and Chubarikov \cite{AKC1979a,AKC1979b} determined the convergence exponent of the singular integral in Tarry's problem. It is a special case of a theorem of Wright \cite{Wri2020} on oscillatory integrals with polynomial phases in several complex variables. In one variable there is a short proof by integration by parts, which we give in \S\ref{sec:analytic} so as to keep the argument self-contained. The count of Arkhipov, Karatsuba and Chubarikov of the coefficient vectors $\alpha$ with $H(\alpha)\leqslant Q$ carries over to $\mathbb{C}$. It shows that $I\in L^q(\mathbb{C}^t)$ for every $q>\kappa$, which is what the argument requires. Except when $\mathbf{k}=(1)$, the range $m\geqslant\kappa$ in Theorem~\ref{thm:LCplus} cannot be improved.

\begin{theorem}\label{thm:LC}
Let $m\geqslant 1$ and let $a\in(\mathbb{C}^\times)^m$.
\begin{enumerate}
\item[(i)] If $(\mathrm{LC}_a)$ holds, then $m\geqslant K$.
\item[(ii)] Let $\mathbf{k}=(1,2,\dots,t)$. Then $(\mathrm{LC}_a)$ holds if and only if either $m\geqslant K+1$, or $m=K$ and $a_1+\dots+a_K\ne 0$.
\end{enumerate}
\end{theorem}

Suppose that $\mathbf{k}\ne(1)$. Then Theorems~\ref{thm:LCplus} and \ref{thm:LC} show that $(\mathrm{LC}_a)$ holds for every $a\in(\mathbb{C}^\times)^m$ if and only if $m\geqslant\kappa$. So blocks of fewer than $K$ variables cannot be used in Theorem~\ref{thm:general}. For Vinogradov's system a block of $K$ variables can be used exactly when its coefficients have nonzero sum. The vector with $K$ entries $1$ and $K$ entries $-1$ has blocks of $K$ entries with sum zero when $K$ is even. However, any $K+1$ nonzero numbers include $K$ numbers whose sum is not zero. So every vector $a$ satisfies the hypothesis of Theorem~\ref{thm:general} with $m=K$, for every system; see Lemma~\ref{lem:usable}. This is what makes Theorems~\ref{thm:sets} and \ref{thm:weights} available for every system, for their proofs require blocks of exactly $K$ variables; see Remark~\ref{rem:blocks}. Part (i) of Theorem~\ref{thm:LC} has a short proof by scaling. Part (ii) follows from part (i) and from Theorem~\ref{thm:LCplus}, because Vinogradov's system is invariant under translation along the diagonal. When the entries of $a$ have sum zero, the scheme $\widehat\Gamma_a$ is the product of a line and the scheme attached to the vector $a$ with one entry removed; see Lemma~\ref{lem:translation}. This also explains why $\kappa=K+1$ for Vinogradov's system. For this system with $t\geqslant 2$, when $m=K$ and the entries of $a$ have sum zero, the log canonical threshold of $\widehat\Gamma_a$ is at most $t-1/t$ at the points all of whose coordinates are equal, by Proposition~\ref{prop:diagthreshold}. These points correspond to the solutions of the block system that lie near the diagonal. For such a block the method itself breaks down: by Proposition~\ref{prop:noncan}, the lifted varieties described in \S\ref{ss:method} then have non-canonical singularities whenever $d\geqslant t$. For Vinogradov's system the condition $(\mathrm{LC}_a)$ can also be established geometrically, by induction on $t$; see \S\ref{ss:clusters}. For pairs of equations there is a geometric proof for every system, which is given in \S\ref{sec:pairs}. Neither proof makes use of oscillatory integrals.

Conditions of this kind have been much studied recently, in connection with push-forwards of measures. A morphism between smooth varieties is called (FRS) if it is flat and its fibres are reduced with rational singularities. Aizenbud and Avni \cite{AA2016} characterized such morphisms, over non-archimedean local fields, by the property that the push-forward of every smooth compactly supported measure has a continuous density, and Reiser \cite{Reis2018} extended one direction of this to the real field. Glazer and Hendel \cite{GH2019,GH2021} showed that a morphism from a smooth variety to a vector space, or to an algebraic group, that is dominant on each component of its source becomes (FRS) after sufficiently many convolutions with itself. A morphism between smooth varieties is called jet-flat when all of its jet maps are flat. Equivalently, the morphism is flat and the log canonical threshold of each of its fibres equals the dimension of the target; see \cite[Remark~2.8]{CGH2023}. Glazer, Hendel and Sodin \cite{GHS2026} related this weaker property to the integrability of the densities of push-forward measures, and Cluckers, Glazer and Hendel \cite{CGH2023} characterized both properties by the number of solutions of the associated congruences modulo prime powers; see also \cite{Ngu2023}. The morphism $F_a$ is the convolution of the $m$ monomial curves $z\mapsto a_i(z^{k_1},\dots,z^{k_t})$. When $t\geqslant 2$ these curves are not dominant, but none of them lies in a proper affine subspace of $\mathbb{A}^t$, because the constant function and the powers $z^{k_j}$ are linearly independent. So \cite[Theorem~1.7]{GH2019} shows that the convolution of sufficiently many copies of one of these curves is (FRS). For curves with different coefficients one may group the factors in blocks of $t$, each of which is dominant. Then \cite[Theorem~1.9]{GH2019}, which concerns convolutions of the members of a family of dominant morphisms, shows that the convolution of sufficiently many blocks is (FRS), and by \cite[Proposition~1.3]{GH2019} further factors do no harm. So $F_a$ is (FRS) for every $a\in(\mathbb{C}^\times)^m$ as soon as $m$ is sufficiently large in terms of $\mathbf{k}$. Here the numbering is that of the arXiv version of \cite{GH2019}. What is added in the present paper is the exact range. Theorem~\ref{thm:LCplus} says that $F_a$ is jet-flat as soon as $m\geqslant\kappa$, and we show in Proposition~\ref{prop:FRSm} that it is (FRS) as soon as $m\geqslant\kappa+1$. When $\mathbf{k}\ne(1)$ neither range can be improved, by Theorem~\ref{thm:LC} and Remark~\ref{rem:FRSsharp}. The morphisms $F_a$ are thus an explicit instance, with exact thresholds, of the phenomenon studied in \cite{GH2019,GH2021}.

\subsection{The method}\label{ss:method}
Put $D=dK-2$. Fix $m$ of the $2K$ variables in the system of Theorem~\ref{thm:coeff}, and write them as $x=c+L(u)$. Here $L\colon\mathbb{A}^D\to\mathbb{A}^m$ is diagonal of degree $d$, the entries of $u$ lie in $[1,P^{1/d}]$, and $c\in\mathbb{Z}^m$ is of size $O(P)$. Once the other $2K-m$ variables are fixed, the point $u$ lies on a complete intersection of multidegree $(dk_1,\dots,dk_t)$ in $\mathbb{P}^D$, whose dualizing sheaf is $\mathcal{O}(dK-D-1)=\mathcal{O}(1)$. When it has canonical singularities it is of general type, and the uniform version of weak Bombieri--Lang from \cite{DW2026} bounds its rational points outside a fixed closed set. The number of lifts of each block is $\gg P^{D/d}=P^{K-2/d}$, while the number of translates is $O(P^m)$. So each value of the block is attained $O(P^{m-K+2/d})$ times by blocks outside a fixed hypersurface. The other variables contribute a factor $P^{2K-m}$, and an exceptional set of dimension at most $K$ remains. When $m=K$ the bound for the block is $O(P^{2/d})$, which is of the strength of Hypothesis $K$. The other variables may then be confined to an arbitrary set, and this leads to Theorems~\ref{thm:sets} and \ref{thm:weights}. Not every block of $K$ variables need be admissible for this. It suffices that every set of $K+1$ variables contains an admissible block, for then the exceptional set still has dimension at most $K$.

The singularities at infinity of the lifted varieties are governed by the weighted cone in $\mathbb{A}^{m+1}$ defined by the equations $F_{a,j}(z)=\nu_jw^{dk_j}$ for $1\leqslant j\leqslant t$. Its section by the hyperplane $w=0$ is $\widehat\Gamma_a$. By inversion of adjunction, in the form due to Ein and Musta\c{t}\u{a} \cite{EM2004}, the cone has canonical singularities as soon as $(\mathrm{LC}_a)$ holds, and this is how the log canonical threshold enters.

In \S\ref{sec:prelim} we recall what we need about pairs, we show that the weighted cone has canonical singularities under $(\mathrm{LC}_a)$, and we deduce Theorem~\ref{thm:LC} from Theorem~\ref{thm:LCplus}. In \S\ref{sec:lift} we deduce that the lifted complete intersections are of general type. In \S\ref{sec:count} we prove Theorem~\ref{thm:general}, we deduce Theorem~\ref{thm:coeff} and the first assertion of Theorem~\ref{thm:main} from Theorem~\ref{thm:LCplus}, and we complete the proof of Theorem~\ref{thm:main} by the circle method. Thin sets and weights are treated in \S\ref{sec:thin}, where Theorems~\ref{thm:sets} and \ref{thm:weights} are proved. Theorem~\ref{thm:LCplus} is proved in \S\ref{sec:analytic}, where we also show that $F_a$ is (FRS) when $m\geqslant\kappa+1$. In \S\ref{sec:three} we examine the diagonal point of Vinogradov's system more closely, we show that the lifted varieties fail to have canonical singularities there, and we give a geometric proof of $(\mathrm{LC}_a)$ for this system. Pairs of equations are treated geometrically in \S\ref{sec:pairs}. In \S\ref{sec:nf} we extend the conditional results to number fields. In \S\ref{sec:remarks} we collect two further remarks.

Work on this paper was conducted while the second author was supported by NSF grant \mbox{DMS-2502625}. The authors thank ChatGPT Astra~6.2 for refereeing the paper.

\section{Pairs, thresholds and the weighted cone}\label{sec:prelim}

We work over the field of complex numbers throughout. By a variety we mean an integral separated scheme of finite type over that field.

\subsection{Pairs}\label{ss:pairs}
Let $X$ be a normal variety that is a local complete intersection, and let $K_X$ be a canonical divisor of $X$. It is a Cartier divisor, and it should not be confused with the integer $K$. Following \cite{EM2004}, by a pair $(X,Y)$ we mean such a variety $X$ together with a formal combination $Y=\sum_iq_iY_i$ of proper closed subschemes $Y_i$ of $X$ with real coefficients $q_i\geqslant 0$. A divisor over $X$ is a prime divisor $E$ on a normal variety $X'$ that is equipped with a proper birational morphism $\pi\colon X'\to X$, and the closure of $\pi(E)$ is the centre of $E$. We write $\operatorname{ord}_E(Y_i)$ for the order of vanishing along $E$ of the ideal of $Y_i$, we put $\operatorname{ord}_E(Y)=\sum_iq_i\operatorname{ord}_E(Y_i)$, and we define the log discrepancy of $E$ by
\[
a(E;X,Y)=\operatorname{ord}_E(K_{X'}-\pi^*K_X)+1-\operatorname{ord}_E(Y).
\]
When $Y=0$ we write $a(E;X)$. The pair $(X,Y)$ is log canonical if $a(E;X,Y)\geqslant 0$ for every divisor $E$ over $X$, and it is klt if these numbers are all positive. The variety $X$ has canonical singularities if $a(E;X)\geqslant 1$ for every divisor $E$ over $X$. Since $K_X$ is Cartier, the numbers $a(E;X)$ are integers. So $X$ is klt exactly when it has canonical singularities, and this is the case exactly when $X$ has rational singularities \cite[Theorem~5.22 and Corollary~5.24]{KM1998}. For a closed subset $W$ of $X$, the minimal log discrepancy $\mathrm{mld}(W;X,Y)$ is the infimum of the numbers $a(E;X,Y)$ over the divisors $E$ over $X$ whose centre is contained in $W$, with the convention that it is $-\infty$ whenever this infimum is negative. When $\dim X\geqslant 2$ a negative infimum is always $-\infty$, so the convention matters only when $X$ is a curve. Below, all that matters is whether these numbers are nonnegative. We say that a scheme has canonical singularities at a point if some open neighbourhood of that point is a normal variety with canonical singularities and is a local complete intersection.

We shall use inversion of adjunction in the following two forms, which are Theorem~1.1 and Corollary~3.2 of \cite{EM2004}.

\begin{theorem}[Ein and Musta\c{t}\u{a}]\label{thm:EM}
Let $(X,Y)$ be a pair as above, with $Y=\sum_iq_iY_i$.
\begin{enumerate}
\item[(i)] Let $\Pi$ be a normal effective Cartier divisor on $X$ that is not contained in the union of the subschemes $Y_i$. Then for every proper closed subset $W$ of $\Pi$ one has
\[
\mathrm{mld}(W;X,\Pi+Y)=\mathrm{mld}(W;\Pi,Y|_\Pi).
\]
\item[(ii)] Suppose that $X$ is a closed subvariety of codimension $r$ of a smooth variety $V$. Then for every proper closed subset $W$ of $X$ one has
\[
\mathrm{mld}(W;X,Y)=\mathrm{mld}(W;V,Y+r\cdot X).
\]
\end{enumerate}
\end{theorem}

In (i), the restriction $Y|_\Pi$ is the combination $\sum_iq_i(Y_i\cap\Pi)$ of scheme-theoretic intersections. In (ii), the subschemes $Y_i$ of $X$ are regarded as subschemes of $V$.

Let $V$ be a smooth variety, let $Z$ be a proper closed subscheme of $V$ and let $x$ be a point of $Z$. The log canonical threshold $\mathrm{lct}_x(V,Z)$ is the largest real number $q$ for which the pair $(V,q\cdot Z)$ is log canonical in some neighbourhood of $x$. Thus the pair $(V,q\cdot Z)$ is log canonical if and only if $\mathrm{lct}_x(V,Z)\geqslant q$ for every point $x$ of $Z$. One has $\mathrm{lct}_x(V,Z)\leqslant r$ when $Z$ has codimension $r$ at $x$. When $V$ is an open subset of $\mathbb{A}^m$ and $\mathcal{G}$ is a finite set of polynomials that generates the ideal of $Z$, the threshold has the following analytic description \cite[Theorems~1.1 and 1.2]{Mus2012}. It is the supremum of the real numbers $\sigma>0$ for which the function
\begin{equation}\label{analytic-lct}
\Bigl(\sum_{g\in\mathcal{G}}|g|^2\Bigr)^{-\sigma}
\end{equation}
is integrable, with respect to Lebesgue measure, on some neighbourhood of $x$ in $\mathbb{C}^m$. Here and below we write $\mathrm{d}A$ for Lebesgue measure on $\mathbb{C}$ and $\mathrm{d}V$ for Lebesgue measure on a complex vector space, and we write $\|\cdot\|$ for the Euclidean norm.

We shall also use two general properties of the threshold \cite[Properties~1.19 and~1.24]{Mus2012}. The first is additivity: for two ideals in disjoint sets of variables, the threshold at the origin of their sum is the sum of their thresholds. The second is semicontinuity: when the generators of an ideal depend polynomially on a parameter $\tau$, and vanish at the origin for every $\tau$, the threshold at the origin for $\tau$ near $0$ is at least the threshold for $\tau=0$. Here and below, the numbering in \cite{Mus2012} is that of the arXiv version.

The largest possible value of the threshold is attained only by reduced complete intersections, in the following sense.

\begin{lemma}\label{lem:reducedCI}
Let $G_1,\dots,G_t$ be polynomials in $m$ variables, let $U$ be an open subset of $\mathbb{A}^m$, and let $Z$ be the closed subscheme of $U$ that they define. Suppose that $Z$ is neither empty nor all of $U$, and that the pair $(U,t\cdot Z)$ is log canonical. Then $Z$ is reduced, and it is a complete intersection of codimension $t$ in $U$.
\end{lemma}

\begin{proof}
Write $G=(G_1,\dots,G_t)$, so that $\|G\|^2$ is the sum of the squares of the absolute values of the functions $G_j$. By hypothesis, and by the analytic description \eqref{analytic-lct}, the function $\|G\|^{-2\sigma}$ is locally integrable on $U$ for every $\sigma<t$.

Let $Z'$ be an irreducible component of $Z$, of codimension $r$. Then $r\leqslant t$. Near a smooth point of $Z'_{\mathrm{red}}$ that lies on no other component, each function $G_j$ is bounded by a constant multiple of the distance to $Z'$, so $\|G\|^{-2\sigma}$ is not integrable there when $\sigma\geqslant r$. Hence $r=t$, and $Z$ is a complete intersection of codimension $t$.

Being a complete intersection, the scheme $Z$ has no embedded components. To show that it is reduced it therefore suffices to find, on each component $Z'$, a point at which the Jacobian matrix of $G$ has rank $t$, for $Z$ is smooth at such a point. Suppose that $Z'$ contains no such point. The rank of the Jacobian matrix is lower semicontinuous, so we may choose a point $z_2$ of $Z'$ at which $Z'_{\mathrm{red}}$ is smooth, which lies on no other component, and near which this rank is constant along $Z'$. Choose local holomorphic coordinates $(x,u)\in\mathbb{C}^t\times\mathbb{C}^{m-t}$ centred at $z_2$ in which $Z'_{\mathrm{red}}$ is given by $x=0$. Write $G_j=\sum_lc_{jl}(x,u)x_l$ with holomorphic functions $c_{jl}$, and let $\mathcal{M}(u)$ be the matrix with entries $c_{jl}(0,u)$. The Jacobian matrix of $G$ at the point $(0,u)$ has the same rank as $\mathcal{M}(u)$, so $\mathcal{M}(u)$ is singular and of constant rank near $u=0$. Then the kernel of $\mathcal{M}(u)$ has a holomorphic nowhere vanishing section near $u=0$, and after a linear change of the coordinates $x$ that depends holomorphically on $u$ we may suppose that the first column of $\mathcal{M}(u)$ vanishes identically. Consequently $|c_{j1}(x,u)|\ll\|x\|$, and so
\[
\|G(x,u)\|\ll\|x\|\,|x_1|+\|x'\|,\quad\text{where}\quad x'=(x_2,\dots,x_t).
\]
For small $\tau>0$ let $\mathcal{R}_\tau$ be the region defined by the conditions $\tau<|x_1|\leqslant 2\tau$ and $\|x'\|\leqslant\tau^2$ together with $\|u\|\leqslant\delta_0$, for a fixed small $\delta_0>0$. The volume of $\mathcal{R}_\tau$ is $\gg\tau^{4t-2}$, and on $\mathcal{R}_\tau$ one has $\|G\|\ll\tau^2$. Hence
\[
\int_{\mathcal{R}_\tau}\|G\|^{-2\sigma}\,\mathrm{d}V\gg\tau^{4t-2-4\sigma}.
\]
The regions $\mathcal{R}_\tau$ with $\tau=2^{-i}$ are disjoint, so $\|G\|^{-2\sigma}$ is not integrable near $z_2$ when $t-\frac12\leqslant\sigma<t$. This contradicts the first paragraph of the proof.
\end{proof}

\subsection{The weighted cone}
Let $m\geqslant 1$ and $a\in(\mathbb{C}^\times)^m$, and recall the morphism $F_a$ and its fibre $\widehat\Gamma_a$ over the origin. For $\lambda\in\mathbb{C}^\times$ one has
\begin{equation}\label{dilate}
F_{a,j}(\lambda z)=\lambda^{k_j}F_{a,j}(z)\quad(1\leqslant j\leqslant t),
\end{equation}
so the dilations $z\mapsto\lambda z$ of $\mathbb{A}^m$ map fibres of $F_a$ to fibres.

\begin{lemma}\label{lem:flatF}
Suppose that $(\mathrm{LC}_a)$ holds. Then the morphism $F_a$ is flat and surjective, and for each of its fibres $Z$ the pair $(\mathbb{A}^m,t\cdot Z)$ is log canonical. Moreover, there is a dense open subset $\mathcal{U}_a$ of $\mathbb{A}^t$ over which the fibres of $F_a$ are smooth. When $a\in(\mathbb{Q}^\times)^m$, the set $\mathcal{U}_a$ may be taken to be defined over $\mathbb{Q}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reducedCI}, the fibre $\widehat\Gamma_a$ has dimension $m-t$ at each of its points. By the semicontinuity of fibre dimension, the points of $\mathbb{A}^m$ at which the fibre of $F_a$ through the point has dimension at most $m-t$ form an open set. This set contains the origin and is stable under dilations, so it is all of $\mathbb{A}^m$. Since each fibre is defined by $t$ equations, it follows that every nonempty fibre has pure dimension $m-t$. As $\mathbb{A}^m$ and $\mathbb{A}^t$ are smooth, the morphism $F_a$ is therefore flat. A flat morphism is open, and by \eqref{dilate} the image of $F_a$ is stable under the maps $(\nu_j)\mapsto(\lambda^{k_j}\nu_j)$. As it contains the origin, the image is $\mathbb{A}^t$. The assertions about the set $\mathcal{U}_a$ follow from generic smoothness, applied over $\mathbb{Q}$ when $a$ is rational.

It remains to consider the fibres. Let $z_1$ be a point of the fibre $Z$ of $F_a$ over a point $\nu$. For $\tau\in\mathbb{C}$ consider the $t$ polynomials $F_{a,j}(\tau z_1+p)-\tau^{k_j}\nu_j$ in the variables $p=(p_1,\dots,p_m)$. Their coefficients are polynomials in $\tau$, and by \eqref{dilate} they vanish at $p=0$ for every $\tau$. For $\tau=0$ they generate the ideal of $\widehat\Gamma_a$, whose threshold at the origin is at least $t$. For $\tau\ne 0$ they define the translate by $-\tau z_1$ of the fibre of $F_a$ over the point with the coordinates $\tau^{k_j}\nu_j$. By \eqref{dilate}, the dilation $z\mapsto\tau z$ maps $Z$ onto that fibre, and it maps $z_1$ to $\tau z_1$. So for every $\tau\ne 0$ the ideal generated by these polynomials has the threshold $\mathrm{lct}_{z_1}(\mathbb{A}^m,Z)$ at the origin. By the semicontinuity of the threshold, this number is at least $t$.
\end{proof}

For $\nu\in\mathbb{C}^t$ and an integer $d\geqslant 1$, consider the affine scheme
\[
\widehat{\mathcal{S}}_{a,\nu,d}=\bigl\{(z,w)\in\mathbb{A}^m\times\mathbb{A}^1:\ F_{a,j}(z)=\nu_jw^{dk_j}\ (1\leqslant j\leqslant t)\bigr\}.
\]

\begin{lemma}\label{lem:cone}
Suppose that $(\mathrm{LC}_a)$ holds, and let $\mathcal{U}_a$ be as in Lemma~\ref{lem:flatF}. Let $\nu\in\mathcal{U}_a$ and $d\geqslant 1$. Then $\widehat{\mathcal{S}}_{a,\nu,d}$ is a normal variety of dimension $m+1-t$, it is a complete intersection in $\mathbb{A}^{m+1}$, and it has canonical singularities.
\end{lemma}

\begin{proof}
Write $\widehat{\mathcal{S}}=\widehat{\mathcal{S}}_{a,\nu,d}$, and let $\Pi$ be the hyperplane $w=0$ in $\mathbb{A}^{m+1}$, which we identify with $\mathbb{A}^m$. The scheme $\widehat{\mathcal{S}}\cap\Pi$ is then $\widehat\Gamma_a$. By \eqref{dilate}, the map $(z,w)\mapsto(w^{-d}z,w)$ identifies the open subset $w\ne 0$ of $\widehat{\mathcal{S}}$ with the product of the fibre of $F_a$ over $\nu$ and the punctured line. This product is smooth of dimension $m+1-t$. Each irreducible component of $\widehat{\mathcal{S}}$ has dimension at least $m+1-t$, while $\widehat\Gamma_a$ has dimension $m-t$, so no component lies in $\Pi$. Hence $\widehat{\mathcal{S}}$ is a complete intersection of dimension $m+1-t$. At a point $(z_0,0)$ for which $z_0$ is a smooth point of $\widehat\Gamma_a$, the Jacobian matrix of $F_a$ has rank $t$, and so $\widehat{\mathcal{S}}$ is smooth there. By Lemma~\ref{lem:reducedCI} the scheme $\widehat\Gamma_a$ is reduced, so its singular locus has dimension at most $m-t-1$. Thus the singular locus of $\widehat{\mathcal{S}}$ has codimension at least two, and $\widehat{\mathcal{S}}$ is normal by Serre's criterion. Finally, the group $\mathbb{C}^\times$ acts on $\widehat{\mathcal{S}}$ by the rule $\lambda\cdot(z,w)=(\lambda^dz,\lambda w)$, and the closure of every orbit contains the origin. So $\widehat{\mathcal{S}}$ is connected, and being normal it is irreducible, hence a variety.

It remains to bound the log discrepancies. Let $Y$ denote the subscheme $\widehat{\mathcal{S}}\cap\Pi$ of $\widehat{\mathcal{S}}$, and let $W$ be its underlying closed set. Theorem~\ref{thm:EM}(ii), applied to the subvariety $\widehat{\mathcal{S}}$ of $\mathbb{A}^{m+1}$, gives
\[
\mathrm{mld}(W;\widehat{\mathcal{S}},Y)=\mathrm{mld}(W;\mathbb{A}^{m+1},Y+t\cdot\widehat{\mathcal{S}}).
\]
The ideal of $Y$ in $\mathbb{A}^{m+1}$ contains the ideal of $\Pi$, so $\operatorname{ord}_E(Y)\leqslant\operatorname{ord}_E(\Pi)$ for every divisor $E$ over $\mathbb{A}^{m+1}$. Hence
\[
\mathrm{mld}(W;\mathbb{A}^{m+1},Y+t\cdot\widehat{\mathcal{S}})\geqslant\mathrm{mld}(W;\mathbb{A}^{m+1},\Pi+t\cdot\widehat{\mathcal{S}}).
\]
By Theorem~\ref{thm:EM}(i), applied to the divisor $\Pi$ on $\mathbb{A}^{m+1}$, the right side equals the minimal log discrepancy $\mathrm{mld}(W;\Pi,t\cdot\widehat\Gamma_a)$. This number is nonnegative, because $(\mathrm{LC}_a)$ holds. Now let $E$ be a divisor over $\widehat{\mathcal{S}}$. If its centre lies in $W$, then $\operatorname{ord}_E(Y)=\operatorname{ord}_E(w)\geqslant 1$, and we have shown that $a(E;\widehat{\mathcal{S}},Y)\geqslant 0$. So $a(E;\widehat{\mathcal{S}})\geqslant 1$. Otherwise the centre of $E$ meets the smooth open set $w\ne 0$, and again $a(E;\widehat{\mathcal{S}})\geqslant 1$.
\end{proof}

\subsection{The boundary cases}\label{ss:necessary}
We now prove Theorem~\ref{thm:LC}. Part (i) rests on the dilations \eqref{dilate} and on the analytic description \eqref{analytic-lct}. Part (ii) follows from part (i) and from Theorem~\ref{thm:LCplus}, whose proof in \S\ref{sec:analytic} makes no use of the present subsection. The link is the next lemma, which expresses the invariance of Vinogradov's system under translation along the diagonal.

\begin{lemma}\label{lem:translation}
Let $\mathbf{k}=(1,2,\dots,t)$ and $m\geqslant 2$, and let $a\in(\mathbb{C}^\times)^m$ satisfy $a_1+\dots+a_m=0$. Put $a'=(a_1,\dots,a_{m-1})$. Then there is a linear automorphism of $\mathbb{A}^m$ that maps $\widehat\Gamma_a$ onto the product of $\widehat\Gamma_{a'}$ and a line. Consequently $(\mathrm{LC}_a)$ holds if and only if $(\mathrm{LC}_{a'})$ holds, and $\widehat\Gamma_a$ has rational singularities if and only if $\widehat\Gamma_{a'}$ has rational singularities.
\end{lemma}

\begin{proof}
Use the coordinates $p_i=z_i-z_m$ for $1\leqslant i<m$, together with $w=z_m$. Since the entries of $a$ have sum zero, the binomial theorem gives
\[
F_{a,j}(z)=\sum_{i<m}a_i\bigl((p_i+w)^j-w^j\bigr)=\sum_{e=1}^{j}\tbinom jew^{j-e}F_{a',e}(p)\quad(1\leqslant j\leqslant t).
\]
In the $j$-th of these expressions the polynomial $F_{a',j}(p)$ has the coefficient $1$. So the polynomials $F_{a,j}(z)$ generate the same ideal as the polynomials $F_{a',e}(p)$ with $1\leqslant e\leqslant t$. In the coordinates $(p,w)$ the scheme $\widehat\Gamma_a$ is therefore the product of $\widehat\Gamma_{a'}$ and the line with the coordinate $w$. By \eqref{analytic-lct}, the threshold of this product at a point $(p,w)$ is the threshold of $\widehat\Gamma_{a'}$ at $p$. Moreover, a product with a line has rational singularities exactly when the other factor has rational singularities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:LC}]
(i) Suppose that $(\mathrm{LC}_a)$ holds. By Lemma~\ref{lem:reducedCI}, the scheme $\widehat\Gamma_a$ is reduced and of codimension $t$, so $F_a$ is a submersion at some point $z^*$ of $\widehat\Gamma_a$. Let $0<\sigma<t$. By \eqref{analytic-lct}, the function $\|F_a\|^{-2\sigma}$ is integrable on a neighbourhood of the origin. Fix $\delta_0>0$ so small that the functions $F_{a,j}$ are part of a system of local coordinates on the ball $\|z-z^*\|\leqslant\delta_0$. For $0<\delta\leqslant 1$ let $\mathcal{R}_\delta$ be the set of points $\delta z$ in which $z$ lies in this ball and satisfies $|F_{a,j}(z)|\leqslant\delta^{k_t-k_j}$ for $1\leqslant j\leqslant t$. The volume of $\mathcal{R}_\delta$ is $\gg\delta^{2m+2tk_t-2K}$, and by \eqref{dilate} one has $\|F_a\|\ll\delta^{k_t}$ on $\mathcal{R}_\delta$. Hence the integral of $\|F_a\|^{-2\sigma}$ over $\mathcal{R}_\delta$ is $\gg\delta^{2(m-K)+2k_t(t-\sigma)}$. These integrals remain bounded as $\delta\to 0$, so $m-K+k_t(t-\sigma)\geqslant 0$. On letting $\sigma$ tend to $t$ we find that $m\geqslant K$.

(ii) Let $\mathbf{k}=(1,2,\dots,t)$, so that $\kappa=K+1$, and let $A$ denote the sum of the entries of $a$. Suppose first that $A\ne 0$. If $(\mathrm{LC}_a)$ holds, then $m\geqslant K$ by part (i). Conversely, let $m\geqslant K$. The vector $(a_1,\dots,a_m,-A)$ has $m+1$ entries, and their sum is zero. Since $m+1\geqslant\kappa$, this vector satisfies the condition, by Theorem~\ref{thm:LCplus}. So $(\mathrm{LC}_a)$ holds, by Lemma~\ref{lem:translation}. Suppose next that $A=0$, so that $m\geqslant 2$. If $m\geqslant K+1$, then $(\mathrm{LC}_a)$ holds by Theorem~\ref{thm:LCplus}. Conversely, if $(\mathrm{LC}_a)$ holds, then $(\mathrm{LC}_{a'})$ holds for the vector $a'$ of Lemma~\ref{lem:translation}, and part (i) gives $m-1\geqslant K$.
\end{proof}

For $\mathbf{k}=(1,2)$ the sufficiency in Theorem~\ref{thm:LC}(ii) has a direct proof, which does not depend on Theorem~\ref{thm:LCplus}. It is used in \S\S\ref{sec:three} and \ref{sec:pairs}. Write $\xi_0$ for the point $(1,\dots,1)$ of $\mathbb{A}^m$.

\begin{lemma}\label{lem:conic}
Let $\mathbf{k}=(1,2)$ and $m\geqslant 3$, and let $a\in(\mathbb{C}^\times)^m$ be such that $a_1+\dots+a_m\ne 0$. Then $(\mathrm{LC}_a)$ holds.
\end{lemma}

\begin{proof}
The quadratic form $F_{a,2}$ is nondegenerate, and the hyperplane $F_{a,1}=0$ is the orthogonal complement of the vector $\xi_0$ with respect to it. The value of $F_{a,2}$ at $\xi_0$ is $a_1+\dots+a_m$, which is not zero. So the restriction of $F_{a,2}$ to this hyperplane is a nondegenerate quadratic form in $m-1$ variables. Since $m-1\geqslant 2$, there are linear coordinates $(w,x_1,\dots,x_{m-1})$ on $\mathbb{C}^m$ in which the ideal of $\widehat\Gamma_a$ is generated by $w$ and by a polynomial of the form $x_1x_2+Q(x')$. Here $Q$ is a quadratic form in the remaining coordinates $x'=(x_3,\dots,x_{m-1})$.

Let $1<\sigma<2$. For a nonzero complex number $y$, the integral of $(|w|^2+|y|^2)^{-\sigma}$ over the complex line is $\pi|y|^{2-2\sigma}/(\sigma-1)$. Next let $c\in\mathbb{C}$, and let $x_1$ be a nonzero complex number. The substitution $y=x_1x_2+c$ shows that the integral of $|x_1x_2+c|^{2-2\sigma}$ over the disc $|x_2|\leqslant 1$ is $|x_1|^{-2}$ times the integral of $|y|^{2-2\sigma}$ over a disc of radius $|x_1|$. The latter integral is largest when the disc is centred at the origin, so it is $O(|x_1|^{4-2\sigma})$, uniformly in $c$. Moreover, the function $|x_1|^{2-2\sigma}$ is integrable on the disc $|x_1|\leqslant 1$. So the function $(|w|^2+|x_1x_2+Q(x')|^2)^{-\sigma}$ is integrable on the polydisc on which every coordinate has absolute value at most $1$. By \eqref{analytic-lct}, the threshold of $\widehat\Gamma_a$ is at least $2$ at every point in the interior of this polydisc. Since $\widehat\Gamma_a$ is stable under dilations, the same holds at all of its points, and so $(\mathrm{LC}_a)$ holds.
\end{proof}

When the entries of $a$ have sum zero, the threshold at the point $\xi_0$ can be bounded for every system. For Vinogradov's system with $m=K$ the bound in the following proposition is $t-1/t$, in accordance with Theorem~\ref{thm:LC}(ii).

\begin{proposition}\label{prop:diagthreshold}
Suppose that $t\geqslant 2$. Let $m\geqslant 2t-2$, and let $a\in(\mathbb{C}^\times)^m$ satisfy $a_1+\dots+a_m=0$. Then $\xi_0$ is a point of $\widehat\Gamma_a$, and one has
\[
\mathrm{lct}_{\xi_0}(\mathbb{A}^m,\widehat\Gamma_a)\leqslant\frac{m-1+\frac12t(t-1)}{t}.
\]
\end{proposition}

\begin{proof}
For $e\geqslant 0$ and $p\in\mathbb{C}^m$ put $P_e(p)=\sum_ia_ip_i^e$, so that $P_0=0$. By the binomial theorem, one has
\begin{equation}\label{shift1}
F_{a,j}(\xi_0+p)=\sum_{e=1}^{k_j}\tbinom{k_j}{e}P_e(p)\quad(1\leqslant j\leqslant t)
\end{equation}
and
\begin{equation}\label{shift2}
P_e(p+\eta\xi_0)=\sum_{l=1}^{e}\tbinom el\eta^{e-l}P_l(p)\quad(e\geqslant 1,\ \eta\in\mathbb{C}).
\end{equation}
In particular $F_a(\xi_0)=0$. Consider the forms $P_e$ with $1\leqslant e\leqslant t-1$. Their Jacobian matrix at a point $q$ has the entries $ea_iq_i^{e-1}$. If its rank is less than $t-1$, then some nonzero polynomial of degree at most $t-2$ vanishes at each of the numbers $q_i$, so these numbers take at most $t-2$ distinct values. The points $q$ with this property form a finite union of linear subspaces of dimension at most $t-2$. On the other hand, each component of the common zero locus of these $t-1$ forms has dimension at least $m-t+1$, which exceeds $t-2$. So the forms have a common zero $q^*$ whose coordinates take at least $t-1$ distinct values, and their Jacobian matrix has rank $t-1$ at $q^*$. By \eqref{shift2}, the common zero locus is stable under the translations $q\mapsto q+\eta\xi_0$, so we may suppose that $q^*_m=0$. Also by \eqref{shift2}, the derivative of $P_e$ at $q^*$ in the direction $\xi_0$ is $eP_{e-1}(q^*)$, which is zero when $1\leqslant e\leqslant t-1$. Hence the restrictions of these forms to the hyperplane $q_m=0$ have linearly independent differentials at $q^*$.

Let $\sigma$ be a positive real number for which the function $\|F_a\|^{-2\sigma}$ is integrable on some neighbourhood of $\xi_0$. In view of \eqref{analytic-lct}, it suffices to show that $2(m-1)+t(t-1)-2\sigma t\geqslant 0$. Fix $\delta_0>0$ so small that this neighbourhood contains every point $\xi_0+\eta\xi_0+q'$ with $|\eta|\leqslant\delta_0$ and $\|q'\|\leqslant\delta_0$, and that the forms $P_e$ with $1\leqslant e\leqslant t-1$ are part of a system of local coordinates on the set of points $q$ of the hyperplane $q_m=0$ with $\|q-q^*\|\leqslant\delta_0$. For $0<\delta\leqslant 1$ let $\mathcal{R}_\delta$ be the set of points $\xi_0+\eta\xi_0+\delta q$ in which $\eta\in\mathbb{C}$ satisfies $|\eta|\leqslant\delta_0$, and $q\in\mathbb{C}^m$ satisfies $q_m=0$ and $\|q-q^*\|\leqslant\delta_0$ together with
\[
|P_e(q)|\leqslant\delta^{t-e}\quad(1\leqslant e\leqslant t-1).
\]
Every point of $\mathbb{C}^m$ has a unique expression $\eta\xi_0+q$ with $q_m=0$. So the volume of $\mathcal{R}_\delta$ is
\[
\gg\delta^{2(m-1)}\prod_{e=1}^{t-1}\delta^{2(t-e)}=\delta^{2(m-1)+t(t-1)}.
\]
Let $\xi_0+p$ be a point of $\mathcal{R}_\delta$, with $p=\eta\xi_0+\delta q$. One has $P_l(\delta q)=\delta^lP_l(q)$, and this is $O(\delta^t)$ for every $l\geqslant 1$, by the definition of $\mathcal{R}_\delta$ when $l<t$. By \eqref{shift2} and \eqref{shift1} it follows that $\|F_a(\xi_0+p)\|\ll\delta^t$. Hence
\[
\int_{\mathcal{R}_\delta}\|F_a\|^{-2\sigma}\,\mathrm{d}V\gg\delta^{2(m-1)+t(t-1)-2\sigma t}.
\]
When $\delta$ is small the set $\mathcal{R}_\delta$ lies in the neighbourhood of $\xi_0$ fixed above, so these integrals remain bounded as $\delta\to 0$. The required inequality follows.
\end{proof}

We end this section with a consequence of Theorems~\ref{thm:LCplus} and \ref{thm:LC}. It supplies the blocks of $K$ variables that are used in \S\S\ref{sec:count}, \ref{sec:thin} and \ref{sec:nf}.

\begin{lemma}\label{lem:usable}
Suppose that $K\geqslant 2$, and let $a\in(\mathbb{C}^\times)^{K+1}$. Then there is an index $i$ such that $(\mathrm{LC}_{a'})$ holds for the vector $a'$ that is obtained from $a$ by removing the entry $a_i$.
\end{lemma}

\begin{proof}
If $\mathbf{k}$ is not $(1,2,\dots,t)$, then $\kappa=K$, and Theorem~\ref{thm:LCplus} shows that every index has this property. Let $\mathbf{k}=(1,2,\dots,t)$, and let $A$ be the sum of the entries of $a$. By Theorem~\ref{thm:LC}(ii), an index $i$ has the required property exactly when $A-a_i\ne 0$. Suppose that no index has it. Then $a_i=A$ for every $i$, and on summing over $i$ we find that $A=(K+1)A$. So $A=0$, and every entry of $a$ vanishes, which is not the case.
\end{proof}

\section{The lifted complete intersections}\label{sec:lift}

Throughout this section we suppose that $K\geqslant 2$. We fix $m\in\{K,K+1\}$, with $t\geqslant 2$ in case $m=K+1$, and an integer $d\geqslant 2$ satisfying
\begin{equation}\label{dcond}
(d-1)(t+1)>2+d(m-K).
\end{equation}
This inequality holds for every $d\geqslant 3$. It also holds for $d=2$ when $m=K$ and $t\geqslant 2$, and when $m=K+1$ and $t\geqslant 4$. Put $D=dK-2$, so that $D>m$ and $D>t$. Let $a\in(\mathbb{C}^\times)^m$, and let $B$ be an $m\times D$ matrix with complex entries and with columns $b_h$ for $1\leqslant h\leqslant D$, satisfying the following condition.
\begin{enumerate}
\item[(B1)] Any $m$ of the columns of $B$ are linearly independent.
\end{enumerate}
Put $L(u)=\sum_hb_hu_h^d$, which defines a morphism $L$ from $\mathbb{A}^D$ to $\mathbb{A}^m$. For $(c,\nu)\in\mathbb{A}^m\times\mathbb{A}^t$ put
\begin{equation}\label{Y}
Y_{c,\nu}=\bigl\{[u:w]\in\mathbb{P}^D:\ F_{a,j}\bigl(L(u)+cw^d\bigr)=\nu_jw^{dk_j}\ (1\leqslant j\leqslant t)\bigr\},
\end{equation}
and write $\widehat{Y}_{c,\nu}$ for the affine cone over $Y_{c,\nu}$ in $\mathbb{A}^{D+1}$. We shall also need the following condition, in which $S_J$ denotes the span of the columns $b_h$ with $h\in J$.
\begin{enumerate}
\item[(B2)] For every set $J$ of at most $t$ indices, the space $S_J$ meets $\widehat{\Gamma}_a$ only at the origin.
\end{enumerate}
When $(\mathrm{LC}_a)$ holds, the cone $\widehat\Gamma_a$ has codimension $t$ in $\mathbb{A}^m$, by Lemma~\ref{lem:reducedCI}, so a general linear subspace of dimension at most $t$ meets it only at the origin. Both conditions then hold for all matrices $B$ outside a proper Zariski closed subset of the space of matrices, and in particular for some matrix with integer entries.

We need two facts about rational singularities.

\begin{lemma}\label{lem:flat}
Let $f\colon\mathcal{X}\to\mathcal{T}$ be a flat morphism of schemes of finite type over $\mathbb{C}$. If $\mathcal{T}$ and every fibre of $f$ have rational singularities, then so does $\mathcal{X}$.
\end{lemma}

\begin{proof}
This is a theorem of Elkik \cite[Th\'eor\`eme~5]{Elk1978}, and we recall the argument. If $\mathcal{T}$ is smooth, then each fibre is locally cut out in $\mathcal{X}$ by a regular sequence. The claim then follows by repeated application of the fact, also proved in \cite{Elk1978}, that a scheme has rational singularities along an effective Cartier divisor which has rational singularities. In general let $\rho\colon\widetilde{\mathcal{T}}\to\mathcal{T}$ be a resolution and put $\widetilde{\mathcal{X}}=\mathcal{X}\times_{\mathcal{T}}\widetilde{\mathcal{T}}$. The projection $\widetilde{\mathcal{X}}\to\widetilde{\mathcal{T}}$ is flat with the same fibres, so $\widetilde{\mathcal{X}}$ has rational singularities. The projection $\rho'\colon\widetilde{\mathcal{X}}\to\mathcal{X}$ is proper and, by flatness, birational, and flat base change gives
\[
R\rho'_*\mathcal{O}_{\widetilde{\mathcal{X}}}=f^*R\rho_*\mathcal{O}_{\widetilde{\mathcal{T}}}=\mathcal{O}_{\mathcal{X}}.
\]
Composing with a resolution of $\widetilde{\mathcal{X}}$ shows that $\mathcal{X}$ has rational singularities.
\end{proof}

\begin{lemma}\label{lem:FRS}
Let $r$ and $N$ be integers with $N\geqslant r\geqslant 1$, and let $\beta_h$ $(1\leqslant h\leqslant N)$ be vectors in $\mathbb{C}^r$, any $r$ of which are linearly independent. Then the formula $\phi(x)=\sum_h\beta_hx_h^d$ defines a flat morphism from $\mathbb{A}^N$ to $\mathbb{A}^r$. If moreover $N>dr$, then every fibre of $\phi$ has rational singularities.
\end{lemma}

\begin{proof}
Let $x$ be a point of the fibre of $\phi$ over a point $y$, and put $J=\{h:x_h\ne 0\}$. The Jacobian matrix of $\phi$ at $x$ has columns $d\,x_h^{d-1}\beta_h$, so its rank is $\min\{|J|,r\}$. Hence, when $|J|\geqslant r$, the point $x$ is a smooth point of its fibre, and the fibre has dimension $N-r$ there. Suppose that $x\ne 0$ and $y=0$. Then $|J|>r$, because the vectors $\beta_h$ with $h\in J$ satisfy a nontrivial linear relation. Thus the fibre over the origin has dimension $N-r$. The dilations of $\mathbb{A}^N$ permute the fibres of $\phi$, so the argument in the proof of Lemma~\ref{lem:flatF} shows that every fibre has dimension $N-r$, and that $\phi$ is flat.

Now suppose that $N>dr$, and let $x$ and $J$ be as above, with $|J|<r$. Let $R$ be the span of the vectors $\beta_h$ with $h\in J$, which contains $y$, and let $\varpi$ be a projection of $\mathbb{C}^r$ onto a complement $R'$ of $R$. The map $(x'_h)_{h\in J}\mapsto\sum_{h\in J}\beta_hx_h'^d$ is \'etale onto $R$ near the point $(x_h)_{h\in J}$. Consequently, locally in the \'etale topology, the fibre of $\phi$ over $y$ is isomorphic near $x$ to the cone
\[
C=\Bigl\{(x'_h)_{h\notin J}:\ \sum_{h\notin J}\varpi(\beta_h)x_h'^d=0\Bigr\}
\]
near its vertex. Any $r-|J|$ of the vectors $\varpi(\beta_h)$ with $h\notin J$ are linearly independent. By the first part of the proof, applied to these vectors, the cone $C$ is the affine cone over a smooth complete intersection $Z$ of $r-|J|$ hypersurfaces of degree $d$ in $\mathbb{P}^{N-|J|-1}$. Since $N-|J|>d(r-|J|)$ and $d\geqslant 2$, the dimension of $Z$ is positive and its canonical bundle $\mathcal{O}_Z(d(r-|J|)-N+|J|)$ is anti-ample. A smooth complete intersection of positive dimension is projectively normal, so $C$ is the cone over $Z$ with respect to $\mathcal{O}_Z(1)$ in the sense of \cite[Chapter~3]{Kol2013}. So $C$ has a klt singularity at its vertex \cite[Lemma~3.1]{Kol2013}, and such a singularity is rational.
\end{proof}

In the terminology recalled in \S\ref{s:intro}, the second assertion of Lemma~\ref{lem:FRS} says that the morphism $\phi$ is (FRS) when $N>dr$.

\begin{proposition}\label{prop:lift}
Suppose that $a\in(\mathbb{Q}^\times)^m$ and that $(\mathrm{LC}_a)$ holds, and let $B$ be a matrix with integer entries satisfying {\rm (B1)} and {\rm (B2)}. Then there is a dense open subset $\mathcal{U}$ of $\mathbb{A}^{m+t}$, defined over $\mathbb{Q}$, with the following property. For every $(c,\nu)\in\mathcal{U}(\mathbb{C})$, the scheme $Y_{c,\nu}$ is a complete intersection of dimension $D-t$ in $\mathbb{P}^D$, and it is a normal variety with canonical singularities. Its dualizing sheaf is $\mathcal{O}_{Y_{c,\nu}}(1)$, and $Y_{c,\nu}$ is of general type.
\end{proposition}

\begin{proof}
\emph{The affine part.} By (B1) the morphism $L$ is surjective, and $F_a$ is surjective by Lemma~\ref{lem:flatF}. So the morphism $(c,u)\mapsto(c,F_a(L(u)+c))$ from $\mathbb{A}^{m+D}$ to $\mathbb{A}^{m+t}$ is surjective. It is defined over $\mathbb{Q}$. By generic smoothness there is a dense open subset $\mathcal{U}$ of $\mathbb{A}^{m+t}$, defined over $\mathbb{Q}$, over which this morphism is smooth. We may suppose that $\nu\in\mathcal{U}_a$ whenever $(c,\nu)\in\mathcal{U}$, where $\mathcal{U}_a$ is as in Lemma~\ref{lem:flatF}. Let $(c,\nu)\in\mathcal{U}(\mathbb{C})$. The open subset $w\ne 0$ of $Y_{c,\nu}$ is the fibre of this morphism over $(c,\nu)$, so it is smooth of dimension $D-t$.

\emph{Dimension.} The morphism $L$ is flat, by Lemma~\ref{lem:FRS} with $r=m$. Hence $L^{-1}(\widehat{\Gamma}_a)$ has codimension $t$ in $\mathbb{A}^D$. The closed subset $w=0$ of $Y_{c,\nu}$ is the set of points $[u:0]$ with $L(u)\in\widehat\Gamma_a$, and so it has dimension $D-1-t$. Every component of $Y_{c,\nu}$ has dimension at least $D-t$. So no component lies in the hyperplane $w=0$, and $Y_{c,\nu}$ is a complete intersection of dimension $D-t$.

\emph{Local structure at infinity.} In this paragraph we use only (B1), and the vector $a\in(\mathbb{C}^\times)^m$ and the point $(c,\nu)$ are arbitrary. Let $(u_0,0)$ be a point of $\widehat{Y}_{c,\nu}$ with $u_0\ne 0$, and put $J=\{h:u_{0,h}\ne 0\}$. Choose a subset $J_1$ of $J$ with $\min\{|J|,m\}$ elements, and a set $J_2$ of $m-|J_1|$ indices outside $J$. By (B1), the columns $b_h$ with $h\in J_1\cup J_2$ form a basis of $\mathbb{C}^m$. Let $R$ and $R'$ be the spans of the columns indexed by $J_1$ and by $J_2$, and let $\varpi$ be the projection onto $R'$ along $R$. Write $x$ for the coordinates $u_h$ with $h\notin J_1$, and put
\[
\psi(x,w)=\sum_{h\notin J_1}b_hx_h^d+cw^d\quad\text{and}\quad y=\sum_{h\in J_1}b_hu_h^d+(1-\varpi)\psi(x,w).
\]
Thus $y$ takes values in $R$. As $u_{0,h}\ne 0$ for $h\in J_1$, the passage from the coordinates $(u,w)$ to the coordinates $(y,x,w)$ is \'etale at $(u_0,0)$. In the new coordinates one has
\[
L(u)+cw^d=y+\phi(x)+\varpi(c)w^d,\quad\text{where}\quad\phi(x)=\sum_{h\notin J_1}\varpi(b_h)x_h^d.
\]
Consequently, near $(u_0,0)$ the cone $\widehat{Y}_{c,\nu}$ is the preimage of $\widehat{\mathcal{S}}_{a,\nu,d}$ under the morphism
\begin{equation}\label{Psi}
\Psi(y,x,w)=\bigl(y+\phi(x)+\varpi(c)w^d,\ w\bigr),
\end{equation}
and $\Psi$ maps the point $(u_0,0)$ to $(L(u_0),0)$. When $|J|\geqslant m$ we have $R'=0$, and $\Psi$ is a coordinate projection, hence smooth. When $|J|<m$ we have $J_1=J$, and $\phi$ is a morphism from $\mathbb{A}^{D-|J|}$ to $R'$ of the kind considered in Lemma~\ref{lem:FRS}, with $r=m-|J|$. Indeed, any $m-|J|$ of the vectors $\varpi(b_h)$ with $h\notin J$ are linearly independent, by (B1). Up to the automorphism $(y,y',w)\mapsto(y+y'+\varpi(c)w^d,w)$ of $R\times R'\times\mathbb{A}^1$, the morphism $\Psi$ is then the product of $\phi$ with the identity of $R\times\mathbb{A}^1$.

\emph{Points at infinity.} Let $(c,\nu)\in\mathcal{U}(\mathbb{C})$, let $(u_0,0)$ and $J$ be as in the last paragraph, and note that $L(u_0)\in\widehat\Gamma_a$. If $|J|\geqslant m$, then $\Psi$ is smooth, and $\widehat{Y}_{c,\nu}$ has rational singularities near $(u_0,0)$ because $\widehat{\mathcal{S}}_{a,\nu,d}$ has rational singularities, by Lemma~\ref{lem:cone}. Suppose that $|J|<m$. Then $L(u_0)\ne 0$ by (B1), and so $|J|\geqslant t+1$ by (B2). From \eqref{dcond} we obtain
\[
(D-|J|)-d(m-|J|)=(d-1)|J|-2-d(m-K)>0.
\]
By Lemma~\ref{lem:FRS}, the morphism $\phi$ is flat and its fibres have rational singularities. The same is therefore true of $\Psi$ and of the morphism from $\Psi^{-1}(\widehat{\mathcal{S}}_{a,\nu,d})$ to $\widehat{\mathcal{S}}_{a,\nu,d}$ that it induces. Lemma~\ref{lem:flat} now shows that $\widehat{Y}_{c,\nu}$ has rational singularities near $(u_0,0)$.

\emph{Conclusion.} Thus $\widehat{Y}_{c,\nu}$ has rational singularities away from the origin, and so $Y_{c,\nu}$ has rational singularities. In particular it is normal. It is connected, being a complete intersection of positive dimension in $\mathbb{P}^D$, and so it is a variety. Being Gorenstein, it has canonical singularities. By adjunction, its dualizing sheaf is $\mathcal{O}(\sum_jdk_j-D-1)$, which is $\mathcal{O}(1)$. Let $\rho\colon\widetilde Y\to Y_{c,\nu}$ be a resolution. Because the singularities are canonical, one has $\rho_*\mathcal{O}(lK_{\widetilde Y})=\mathcal{O}_{Y_{c,\nu}}(l)$ for each $l\geqslant 1$. So $\widetilde{Y}$ has maximal Kodaira dimension, and $Y_{c,\nu}$ is of general type.
\end{proof}

\section{Mean value estimates}\label{sec:count}

\subsection{The critical exponent}\label{ss:critical}
We say that weak Bombieri--Lang holds over a number field $\mathbb{F}$ if the assertion of Conjecture~\ref{conj:BL} holds with $\mathbb{F}$ in place of $\mathbb{Q}$. We use the following uniform form of this statement. Over the rational field it is proved in \cite[Proposition~2.1]{DW2026}, by means of Abramovich's fibered power theorem \cite{Abr1997b} and Lang map \cite{Abr1997a}, and the proof applies over any number field; see \cite[Remark~2.4]{DW2026}. Until \S\ref{sec:nf} only the case of the rational field is needed.

\begin{proposition}\label{prop:uniform}
Let $\mathbb{F}$ be a number field over which weak Bombieri--Lang holds. Let $T$ be a geometrically integral variety over $\mathbb{F}$, and let $\mathcal{Y}\subseteq\mathbb{P}^\ell\times T$ be a closed subscheme whose fibres over a dense open subset of $T$ are geometrically integral, of positive dimension and of general type. Let $\mathcal{Y}^\circ$ be the irreducible component of $\mathcal{Y}$ dominating $T$. Then there are a dense open subset $\mathcal{Y}^\ast$ of $\mathcal{Y}^\circ$ and a constant $b\geqslant 0$ with $\#(\mathcal{Y}_\tau(\mathbb{F})\cap\mathcal{Y}^\ast)\leqslant b$ for every $\tau\in T(\mathbb{F})$.
\end{proposition}

\begin{lemma}\label{lem:block}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $m$ and $d$ be as in \S\ref{sec:lift}, and let $a\in(\mathbb{Q}^\times)^m$ be such that $(\mathrm{LC}_a)$ holds. Then there is a nonzero polynomial $\Delta$ in $m$ variables, with rational coefficients, such that
\[
\#\bigl\{x\in\mathbb{Z}^m\cap[-P,P]^m:\ F_a(x)=\nu\ \text{and}\ \Delta(x)\ne 0\bigr\}\ll_{a,\mathbf{k},d}P^{m-K+2/d}
\]
uniformly for $\nu\in\mathbb{Q}^t$ and $P\geqslant 1$.
\end{lemma}

\begin{proof}
Fix a matrix $B$ with integer entries satisfying (B1) and (B2), and let $\mathcal{U}$ be as in Proposition~\ref{prop:lift}. Let $\mathcal{Y}\subseteq\mathbb{P}^D\times\mathbb{A}^{m+t}$ be the family \eqref{Y}, which is defined over $\mathbb{Q}$. Its open subset $w\ne 0$ is the graph of the map $(c,u)\mapsto F_a(L(u)+c)$, so it is isomorphic to $\mathbb{A}^{m+D}$. By Proposition~\ref{prop:lift}, the fibres of $\mathcal{Y}$ over $\mathcal{U}$ are geometrically integral, of positive dimension and of general type, and the open subset $w\ne 0$ is dense in each of them. So this open subset is dense in the component $\mathcal{Y}^\circ$ dominating $\mathbb{A}^{m+t}$. Proposition~\ref{prop:uniform}, applied over the rational field, gives a dense open subset $\mathcal{Y}^\ast$ of $\mathcal{Y}^\circ$ and a constant $b$ such that $Y_{c,\nu}$ has at most $b$ rational points in $\mathcal{Y}^\ast$, for all rational $(c,\nu)$. Choose a nonzero polynomial $\Lambda(c,u)$ with rational coefficients that vanishes on the complement of $\mathcal{Y}^\ast$ in the open subset $w\ne 0$. Since the map $(x,u)\mapsto(x-L(u),u)$ is an automorphism of $\mathbb{A}^{m+D}$, the polynomial $\Lambda(x-L(u),u)$ is nonzero. Write it as $\sum_\mu\Delta_\mu(x)u^\mu$, let $n_0$ be its total degree in $u$, and let $\Delta$ be one of the nonzero coefficients $\Delta_\mu$.

Let $N$ be the number to be estimated, and put $M=\lfloor P^{1/d}\rfloor$. We may suppose that $M\geqslant 2n_0$, since otherwise $P$ is bounded. Let $x$ be one of the points being counted. The polynomial $u\mapsto\Lambda(x-L(u),u)$ is nonzero and of degree at most $n_0$, so it vanishes at no more than $n_0M^{D-1}$ points of $\{1,\dots,M\}^D$. For each of the remaining points $u$ of this box, of which there are at least $M^D/2$, put $c=x-L(u)$. Then $c\in\mathbb{Z}^m$ satisfies $\|c\|_\infty\ll P$, and $[u:1]$ is a rational point of $Y_{c,\nu}$ that lies in $\mathcal{Y}^\ast$. The pair $(c,u)$ determines $x$, and for each $c$ there are at most $b$ such points $u$. Hence
\[
\tfrac12M^DN\leqslant b\cdot\#\{c\in\mathbb{Z}^m:\|c\|_\infty\ll P\}\ll P^m,
\]
and since $M^D\gg P^{D/d}=P^{K-2/d}$ the lemma follows.
\end{proof}

The exceptional solutions in the proof of Theorem~\ref{thm:general}, and again in \S\S\ref{sec:thin} and \ref{sec:nf}, are counted by means of the following lemma, which is a form of the Schwartz--Zippel bound for varieties. By the degree of a closed subset of $\mathbb{A}^n$ we mean the sum of the degrees of its irreducible components.

\begin{lemma}\label{lem:cartesian}
Let $Z$ be a closed subset of $\mathbb{A}^n$ of degree $\delta$, each of whose irreducible components has dimension at most $r$. Then for every finite nonempty set $\mathcal{A}$ of complex numbers, the set $Z$ contains at most $\delta(\#\mathcal{A})^r$ points of $\mathcal{A}^n$.
\end{lemma}

\begin{proof}
We argue by induction on $r$, for all closed subsets at once. Since $\mathcal{A}$ is not empty, the bound for a given $r$ implies the bound for every larger one. So it suffices to treat the case in which $Z$ is irreducible and of dimension $r$. If $r=0$, then $Z$ is a point. Suppose that $r\geqslant 1$. Then some coordinate function $z_i$ is not constant on $Z$. For $c\in\mathcal{A}$, the intersection of $Z$ with the hyperplane $z_i=c$ is a proper closed subset of $Z$. Each component of this intersection has dimension $r-1$, and the degree of the intersection is at most $\delta$, by B\'ezout's inequality \cite{Hei1983}. Every point of $Z$ in $\mathcal{A}^n$ lies in one of these $\#\mathcal{A}$ intersections, and the assertion follows from the inductive hypothesis, applied to each of them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Let $\mathcal{G}$ be the collection of the sets $J$ of $m$ indices for which $(\mathrm{LC}_{a_J})$ holds. For each $J\in\mathcal{G}$ let $\Delta_J$ be the polynomial given by Lemma~\ref{lem:block} for the vector $a_J$, and write $z_J$ for $(z_i)_{i\in J}$. Consider first the solutions $z$ with $\Delta_J(z_J)\ne 0$, for a given $J\in\mathcal{G}$. There are $O(P^{2K-m})$ possibilities for the coordinates $z_i$ with $i\notin J$, and each of them fixes the values of the sums $\sum_{i\in J}a_iz_i^{k_j}$. Lemma~\ref{lem:block} then allows $O(P^{m-K+2/d})$ choices of $z_J$. The remaining solutions lie on the closed subset
\[
\mathcal{E}=\{z\in\mathbb{A}^{2K}:\Delta_J(z_J)=0\ \text{for all}\ J\in\mathcal{G}\}.
\]
By hypothesis, any $K+1$ of the coordinate functions include the $m$ functions indexed by some $J\in\mathcal{G}$, and these satisfy a nontrivial polynomial relation on $\mathcal{E}$. So on each component of $\mathcal{E}$ at most $K$ of the coordinate functions are algebraically independent. These functions generate the function field of the component, and therefore $\dim\mathcal{E}\leqslant K$. Hence $\mathcal{E}$ has $O(P^K)$ integral points in the box, by Lemma~\ref{lem:cartesian}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coeff}, assuming Theorem~\ref{thm:LCplus}]
When $K=1$ the system in Theorem~\ref{thm:coeff} is the equation $a_1z_1+a_2z_2=\nu_1$, which has at most $2P+1$ solutions in the box. Suppose that $K\geqslant 2$, and take $m=\kappa$. If $m=K+1$, then $\mathbf{k}=(1,2,\dots,t)$ and $t\geqslant 2$. By Theorem~\ref{thm:LCplus}, the condition $(\mathrm{LC}_{a_J})$ holds for every set $J$ of $m$ indices. Since $m\leqslant K+1$, the vector $a$ satisfies the hypothesis of Theorem~\ref{thm:general}, and that theorem gives Theorem~\ref{thm:coeff}.

Now let $a$ be the vector whose first $K$ entries are $1$ and whose last $K$ entries are $-1$. Theorem~\ref{thm:coeff} with $\nu=0$, restricted to the positive box, gives $J_{K,\mathbf{k}}(X)\ll X^{K+2/d}$. This is the first assertion of Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}\label{rem:d2}
The proof of Theorem~\ref{thm:general} uses the hypothesis $d\geqslant 3$ only through the inequality \eqref{dcond}, and this inequality holds also for $d=2$ when $m=K$ and $t\geqslant 2$. By Lemma~\ref{lem:usable}, every vector $a\in(\mathbb{Q}^\times)^{2K}$ satisfies the hypothesis of Theorem~\ref{thm:general} with $m=K$. Theorem~\ref{thm:coeff} and the first assertion of Theorem~\ref{thm:main} therefore hold also for $d=2$, for every system with $t\geqslant 2$. When $t=1$ and $k_1\geqslant 3$, the case $d=2$ of that assertion is contained in \cite[Theorem~1.2]{DW2026}. The estimates obtained with $d=2$ are weaker than those with $d\geqslant 3$. The point of the remark is that, in these cases, the lifted varieties are of general type already when $d=2$.
\end{remark}

\subsection{Larger exponents}\label{ss:circle}
We turn to the remaining assertions of Theorem~\ref{thm:main}, which we prove by the circle method. This part of the argument uses the hypothesis of that theorem only through the estimate at the critical exponent, and it applies to every system. For $X\geqslant 1$ and $\boldsymbol{\alpha}\in\mathbb{R}^t$ put
\[
g(\boldsymbol{\alpha};X)=\sum_{1\leqslant x\leqslant X}e(\alpha_1x^{k_1}+\dots+\alpha_tx^{k_t}),
\]
so that $J_{s,\mathbf{k}}(X)$ is the integral of $|g(\boldsymbol{\alpha};X)|^{2s}$ over $[0,1)^t$. For a positive integer $q$, a vector $\mathbf{a}\in\mathbb{Z}^t$ and a vector $\boldsymbol{\gamma}\in\mathbb{R}^t$, put
\[
S(q,\mathbf{a})=\sum_{r=1}^qe\Bigl(\frac{a_1r^{k_1}+\dots+a_tr^{k_t}}{q}\Bigr)\quad\text{and}\quad v(\boldsymbol{\gamma})=\int_0^1e(\gamma_1y^{k_1}+\dots+\gamma_ty^{k_t})\,\mathrm{d}y.
\]
By a reduced pair we mean a pair $(q,\mathbf{a})$ of this kind with $1\leqslant a_j\leqslant q$ for every $j$ and with $\gcd(q,a_1,\dots,a_t)=1$. The points $q^{-1}\mathbf{a}$ of the torus $(\mathbb{R}/\mathbb{Z})^t$ that belong to distinct reduced pairs are distinct. Let $s\geqslant 1$ and $Q\geqslant 1$ be real numbers. We write $\mathfrak{S}_s(Q)$ for the sum of the numbers $|q^{-1}S(q,\mathbf{a})|^{2s}$ over the reduced pairs with $q\leqslant Q$, and we write $\mathfrak{J}_s(Q)$ for the integral of $|v(\boldsymbol{\gamma})|^{2s}$ over the box $[-Q,Q]^t$. Both numbers increase with $Q$, and we denote by $\mathfrak{S}_s$ and $\mathfrak{J}_s$ their limits as $Q\to\infty$, which may be infinite. These are the singular series and the singular integral of the system \eqref{system}. The pair with $q=1$ shows that $\mathfrak{S}_s(Q)\geqslant 1$, and one has $\mathfrak{J}_s(Q)\geqslant\mathfrak{J}_s(1)>0$, because $v$ is continuous and $v(0)=1$.

Put $n=\max\{k_t,2\}$. For every $\varepsilon>0$ one has
\begin{equation}\label{decay}
q^{-1}S(q,\mathbf{a})\ll q^{-1/n+\varepsilon}\quad\text{and}\quad v(\boldsymbol{\gamma})\ll(1+|\gamma_1|+\dots+|\gamma_t|)^{-1/n}
\end{equation}
for every reduced pair $(q,\mathbf{a})$ and every $\boldsymbol{\gamma}\in\mathbb{R}^t$. These bounds are \cite[Theorems~7.1 and~7.3]{Vau1997}, applied to polynomials of degree $n$ in which the powers that do not occur in the system have coefficient zero.

Now let $Q\geqslant 1$ and $X\geqslant 4Q^4$. For a reduced pair $(q,\mathbf{a})$ with $q\leqslant Q$, let $\mathfrak{M}(q,\mathbf{a})$ denote the set of points $q^{-1}\mathbf{a}+\boldsymbol{\beta}$ of the torus in which $\boldsymbol{\beta}\in\mathbb{R}^t$ satisfies $|\beta_j|\leqslant QX^{-k_j}$ for $1\leqslant j\leqslant t$. Let $\mathfrak{M}$ be the union of these boxes, and let $\mathfrak{m}$ be its complement in the torus.

\begin{lemma}\label{lem:major}
Let $s\geqslant 1$ and $Q\geqslant 1$ be real numbers, and let $X\geqslant 4Q^4$. Then the boxes $\mathfrak{M}(q,\mathbf{a})$ are pairwise disjoint, and one has
\[
\int_{\mathfrak{M}}|g(\boldsymbol{\alpha};X)|^{2s}\,\mathrm{d}\boldsymbol{\alpha}=X^{2s-K}\,\mathfrak{S}_s(Q)\,\mathfrak{J}_s(Q)+O\bigl(Q^{2t+3}X^{2s-K-1}\bigr),
\]
with an implied constant that depends only on $\mathbf{k}$ and $s$.
\end{lemma}

\begin{proof}
The sides of the boxes have length at most $2QX^{-1}$, which does not exceed $\frac12Q^{-3}$. In particular, each box is the bijective image of a box in $\mathbb{R}^t$. Let $(q,\mathbf{a})$ and $(q',\mathbf{a}')$ be distinct reduced pairs with $q\leqslant Q$ and $q'\leqslant Q$. For some $j$ the number $a_j/q-a'_j/q'$ is not an integer, and it then differs from every integer by at least $1/(qq')$, which is at least $Q^{-2}$. If the two boxes had a common point, this number would differ from some integer by at most $2QX^{-1}$. That is impossible, because $\frac12Q^{-3}<Q^{-2}$. There are at most $Q^{t+1}$ reduced pairs with $q\leqslant Q$, and each box has measure $2^tQ^tX^{-K}$. Hence the measure of the set $\mathfrak{M}$ does not exceed $2^tQ^{2t+1}X^{-K}$.

Let $\boldsymbol{\alpha}=q^{-1}\mathbf{a}+\boldsymbol{\beta}$ be a point of the box $\mathfrak{M}(q,\mathbf{a})$, and put $\gamma_j=\beta_jX^{k_j}$, so that $|\gamma_j|\leqslant Q$. We claim that
\begin{equation}\label{approx}
g(\boldsymbol{\alpha};X)=q^{-1}S(q,\mathbf{a})\,Xv(\boldsymbol{\gamma})+O(Q^2).
\end{equation}
This is a case of \cite[Theorem~7.2]{Vau1997}, and the proof is short. Write $\phi(y)=\beta_1y^{k_1}+\dots+\beta_ty^{k_t}$. For $0\leqslant y\leqslant X$ one has $|\phi'(y)|\leqslant tk_tQX^{-1}$. So for each integer $x$ with $q\leqslant x\leqslant X$, the number $e(\phi(x))$ differs by $O(qQX^{-1})$ from the mean value of $e(\phi(y))$ over the interval $[x-q,x]$. Fix a residue class modulo $q$. The intervals $[x-q,x]$ attached to the integers $x$ of this class with $q\leqslant x\leqslant X$ overlap only in their endpoints, and they cover the interval $[0,X]$ apart from a set of measure less than $2q$. There are at most $X/q$ of them, and at most one integer $x$ of the class satisfies $1\leqslant x<q$. Hence the sum of the numbers $e(\phi(x))$ over the integers $x$ of the class with $1\leqslant x\leqslant X$ is
\[
\frac1q\int_0^Xe(\phi(y))\,\mathrm{d}y+O(Q).
\]
The number $e\bigl((a_1x^{k_1}+\dots+a_tx^{k_t})/q\bigr)$ depends only on the residue class of $x$ modulo $q$. On summing over the $q$ classes we obtain \eqref{approx}, because $q\leqslant Q$, and because the integral of $e(\phi(y))$ over $[0,X]$ equals $Xv(\boldsymbol{\gamma})$, as one sees on replacing $y$ by $Xy$.

The numbers $|g(\boldsymbol{\alpha};X)|$ and $|q^{-1}S(q,\mathbf{a})Xv(\boldsymbol{\gamma})|$ are at most $X$, and on the interval $[0,X]$ the derivative of the function $y\mapsto y^{2s}$ is at most $2sX^{2s-1}$. So \eqref{approx} gives
\[
|g(\boldsymbol{\alpha};X)|^{2s}=|q^{-1}S(q,\mathbf{a})|^{2s}X^{2s}|v(\boldsymbol{\gamma})|^{2s}+O\bigl(Q^2X^{2s-1}\bigr).
\]
We integrate this over the box $\mathfrak{M}(q,\mathbf{a})$. In terms of the variables $\gamma_j$ the measure $\mathrm{d}\boldsymbol{\alpha}$ becomes $X^{-K}\,\mathrm{d}\boldsymbol{\gamma}$, so the first term on the right contributes the product of the numbers $X^{2s-K}|q^{-1}S(q,\mathbf{a})|^{2s}$ and $\mathfrak{J}_s(Q)$. On summing over the reduced pairs with $q\leqslant Q$ we obtain the main term of the lemma, and the error terms contribute $O(Q^2X^{2s-1})$ times the measure of $\mathfrak{M}$.
\end{proof}

\begin{lemma}\label{lem:convergence}
Let $s_0\geqslant 1$ be a real number, and suppose that $J_{s_0,\mathbf{k}}(X)\ll X^{2s_0-K+\varepsilon}$ for every $\varepsilon>0$. Let $s$ be a real number with $s>s_0$. Then $\mathfrak{S}_s$ and $\mathfrak{J}_s$ are finite, and for every $Q\geqslant 1$ one has
\[
\mathfrak{S}_s-\mathfrak{S}_s(Q)\ll Q^{-(s-s_0)/n}\quad\text{and}\quad\mathfrak{J}_s-\mathfrak{J}_s(Q)\ll Q^{-(s-s_0)/n}.
\]
\end{lemma}

\begin{proof}
Let $Q\geqslant 1$ and put $X=4Q^{2t+4}$. The integral in Lemma~\ref{lem:major}, with $s_0$ in place of $s$, is at most $J_{s_0,\mathbf{k}}(X)$, and $Q^{2t+3}\leqslant X$. So that lemma and the hypothesis give
\[
X^{2s_0-K}\,\mathfrak{S}_{s_0}(Q)\,\mathfrak{J}_{s_0}(Q)\leqslant J_{s_0,\mathbf{k}}(X)+O\bigl(X^{2s_0-K}\bigr)\ll X^{2s_0-K+\varepsilon}.
\]
Here $X\ll Q^{2t+4}$, and each of the two factors on the left is bounded below by a positive constant. Hence, for every $\varepsilon>0$ and every $Q\geqslant 1$, one has
\begin{equation}\label{scale}
\mathfrak{S}_{s_0}(Q)\ll Q^\varepsilon\quad\text{and}\quad\mathfrak{J}_{s_0}(Q)\ll Q^\varepsilon.
\end{equation}
Now let $R\geqslant 1$. By \eqref{decay}, one has
\[
|q^{-1}S(q,\mathbf{a})|^{2s-2s_0}\ll R^{-(2s-2s_0)/n+\varepsilon}\quad\text{and}\quad|v(\boldsymbol{\gamma})|^{2s-2s_0}\ll R^{-(2s-2s_0)/n}
\]
for every reduced pair with $R<q\leqslant 2R$, and for every point $\boldsymbol{\gamma}$ of the box $[-2R,2R]^t$ that lies outside $[-R,R]^t$. With \eqref{scale}, it follows that
\[
\mathfrak{S}_s(2R)-\mathfrak{S}_s(R)\ll R^{-(2s-2s_0)/n+\varepsilon}\,\mathfrak{S}_{s_0}(2R)\ll R^{-(2s-2s_0)/n+2\varepsilon},
\]
and in the same way that $\mathfrak{J}_s(2R)-\mathfrak{J}_s(R)\ll R^{-(2s-2s_0)/n+\varepsilon}$. We take $\varepsilon=(s-s_0)/(2n)$, and we sum over the numbers $R=2^iQ$ with $i\geqslant 0$. This gives the two estimates of the lemma, and it shows that $\mathfrak{S}_s$ and $\mathfrak{J}_s$ are finite.
\end{proof}

\begin{theorem}\label{thm:circle}
Let $s_0$ and $s$ be real numbers with $s>s_0\geqslant K$, and suppose that $J_{s_0,\mathbf{k}}(X)\ll X^{2s_0-K+\varepsilon}$ for every $\varepsilon>0$. Then the singular series $\mathfrak{S}_s$ and the singular integral $\mathfrak{J}_s$ are positive and finite, and there is a positive number $\eta$, depending only on $\mathbf{k}$, on $s_0$ and on $s$, such that
\[
J_{s,\mathbf{k}}(X)=\mathfrak{S}_s\,\mathfrak{J}_s\,X^{2s-K}+O\bigl(X^{2s-K-\eta}\bigr).
\]
\end{theorem}

\begin{proof}
The numbers $\mathfrak{S}_s$ and $\mathfrak{J}_s$ are positive, as was noted above, and they are finite by Lemma~\ref{lem:convergence}. Put $\delta=1/(2t+4)$, and fix a positive number $\tau$ with $\tau<\delta/n$ and $\tau^{-1}>4n(n-1)$. We may suppose that $X$ is large. Put $Q=X^\delta$, and let $\mathfrak{M}$ and $\mathfrak{m}$ be as above. Then $X\geqslant 4Q^4$ and $Q^{2t+3}=X^{1-\delta}$. So Lemmas~\ref{lem:major} and \ref{lem:convergence} give
\[
\int_{\mathfrak{M}}|g(\boldsymbol{\alpha};X)|^{2s}\,\mathrm{d}\boldsymbol{\alpha}=\mathfrak{S}_s\,\mathfrak{J}_s\,X^{2s-K}+O\bigl(X^{2s-K-\delta}+X^{2s-K-\delta(s-s_0)/n}\bigr).
\]

We claim that $|g(\boldsymbol{\alpha};X)|\leqslant X^{1-\tau}$ whenever $\boldsymbol{\alpha}$ lies in $\mathfrak{m}$. Let $\boldsymbol{\alpha}\in\mathbb{R}^t$, and suppose that $|g(\boldsymbol{\alpha};X)|>X^{1-\tau}$. The sum $g(\boldsymbol{\alpha};X)$ is the exponential sum over the integers $x$ with $1\leqslant x\leqslant X$ that belongs to a real polynomial of degree at most $n$ without constant term. In this polynomial the coefficient of $x^{k_j}$ is $\alpha_j$, and the other coefficients are zero. Since $\tau^{-1}>4n(n-1)$ and $\delta>n\tau$, and since $X$ is large, \cite[Theorem~1.6]{Woo2012} supplies a positive integer $q$ with $q\leqslant X^\delta$, and integers $b_i$ for $1\leqslant i\leqslant n$, such that the coefficient of $x^i$ differs from $b_i/q$ by at most $q^{-1}X^{\delta-i}$. When $i$ is not one of the exponents $k_j$, this means that $|b_i|\leqslant X^{\delta-i}$, and so $b_i=0$. Put $a_j=b_{k_j}$. Then $|\alpha_j-a_j/q|\leqslant QX^{-k_j}$ for $1\leqslant j\leqslant t$. Divide $q$ and the integers $a_j$ by their greatest common divisor, and then replace each $a_j$ by the integer in its residue class modulo $q$ that lies between $1$ and $q$. This produces a reduced pair $(q,\mathbf{a})$ with $q\leqslant Q$, and the image of $\boldsymbol{\alpha}$ in the torus lies in the box $\mathfrak{M}(q,\mathbf{a})$. This proves the claim. Consequently
\[
\int_{\mathfrak{m}}|g(\boldsymbol{\alpha};X)|^{2s}\,\mathrm{d}\boldsymbol{\alpha}\leqslant X^{(1-\tau)(2s-2s_0)}J_{s_0,\mathbf{k}}(X)\ll X^{2s-K-\tau(2s-2s_0)+\varepsilon}
\]
for every $\varepsilon>0$. We take $\varepsilon=\tau(s-s_0)$. Since $\tau<\delta/n$, the theorem follows with $\eta=\min\{\delta,\tau(s-s_0)\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, concluded]
The first assertion was proved in \S\ref{ss:critical}, and it shows that $J_{K,\mathbf{k}}(X)\ll X^{K+\varepsilon}$ for every $\varepsilon>0$. Let $s$ be a real number with $1\leqslant s<K$. H\"older's inequality between the moments of orders $2$ and $2K$, together with the formula $J_{1,\mathbf{k}}(X)=\lfloor X\rfloor$, gives
\[
J_{s,\mathbf{k}}(X)\leqslant J_{1,\mathbf{k}}(X)^{\frac{K-s}{K-1}}J_{K,\mathbf{k}}(X)^{\frac{s-1}{K-1}}\ll X^{s+\varepsilon}.
\]
This is \eqref{MCsharp} for $s<K$, and for $s=K$ the estimate \eqref{MCsharp} is the bound just mentioned. Now let $s>K$. Theorem~\ref{thm:circle} applies with $s_0=K$, and it gives \eqref{asymp} with $C=\mathfrak{S}_s\mathfrak{J}_s$. The estimate \eqref{MCsharp} follows from \eqref{asymp}.
\end{proof}

For the exponent $s_0=\frac12k_t(k_t+1)$ the hypothesis of Theorem~\ref{thm:circle} holds unconditionally, and we record the consequence.

\begin{corollary}\label{cor:unconditional}
Let $s$ be a real number with $s>\frac12k_t(k_t+1)$. Then the conclusion of Theorem~\ref{thm:circle} holds for $s$. In particular, one has $J_{s,\mathbf{k}}(X)\ll X^{2s-K}$.
\end{corollary}

\begin{proof}
Put $s_0=\frac12k_t(k_t+1)$, so that $s_0\geqslant K$. The integers $i$ with $1\leqslant i\leqslant k_t$ that are not among the exponents $k_j$ have sum $s_0-K$. For a solution of \eqref{system} with $s=s_0$ and with $1\leqslant x_l\leqslant X$ for every $l$, the corresponding power sums $\sum_{l=1}^{s_0}(x_l^i-x_{s_0+l}^i)$ are integers of absolute value at most $s_0X^i$, so together they take $O(X^{s_0-K})$ values. By orthogonality and the triangle inequality, the number of these solutions for which the power sums take given values is at most $J_{s_0,\mathbf{k}'}(X)$, where $\mathbf{k}'=(1,2,\dots,k_t)$. This number is $O(X^{s_0+\varepsilon})$, by Vinogradov's mean value theorem \cite{BDG2016,Woo2016,Woo2019}. Hence $J_{s_0,\mathbf{k}}(X)\ll X^{2s_0-K+\varepsilon}$, and Theorem~\ref{thm:circle} applies.
\end{proof}

\begin{remark}\label{rem:local}
The finiteness of $\mathfrak{S}_s$ and of $\mathfrak{J}_s$ concerns the system over the rings $\mathbb{Z}/q\mathbb{Z}$ and over $\mathbb{R}$. In Lemma~\ref{lem:convergence} it is deduced from a mean value estimate over the integers, which is conditional when $s_0=K$. We have argued in this way because it is the shortest route, and because it gives the range that Theorem~\ref{thm:circle} requires. For the singular integral no hypothesis is needed. The proof of Proposition~\ref{prop:Lq} applies over the real numbers, with the estimate of \cite{AKC1979b} for trigonometric integrals in place of Proposition~\ref{prop:osc}, and it shows that $\mathfrak{J}_s$ is finite whenever $2s>\kappa$. For the singular series, Corollary~\ref{cor:unconditional} gives the range $s>\frac12k_t(k_t+1)$ unconditionally. We have not examined what can be proved directly when $K<s\leqslant\frac12k_t(k_t+1)$.
\end{remark}

\section{Thin sets and discrete restriction}\label{sec:thin}

In this section we prove Theorems~\ref{thm:sets} and \ref{thm:weights}. As in \S\ref{sec:count}, we assume Theorem~\ref{thm:LCplus}, which is proved in \S\ref{sec:analytic}.

\subsection{Thin sets}
The following statement is Theorem~\ref{thm:general} in the case $m=K$, with an arbitrary set of integers in place of the box.

\begin{theorem}\label{thm:thin}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and suppose that $K\geqslant 2$. Let $d$ be an integer with $d\geqslant 3$, and let $a\in(\mathbb{Q}^\times)^{2K}$. Then one has
\[
\#\Bigl\{z\in\mathcal{A}^{2K}:\ \sum_{i=1}^{2K}a_iz_i^{k_j}=\nu_j\ (1\leqslant j\leqslant t)\Bigr\}\ll_{a,\mathbf{k},d}P^{2/d}(\#\mathcal{A})^K
\]
uniformly for $\nu\in\mathbb{Q}^t$, for $P\geqslant 1$ and for sets $\mathcal{A}$ of integers of absolute value at most $P$.
\end{theorem}

When $\mathcal{A}$ is the set of all integers of absolute value at most $P$, this is the estimate of Theorem~\ref{thm:coeff}. The proof uses only the blocks of $K$ variables for which the condition of Definition~\ref{def:LC} holds, and Lemma~\ref{lem:usable} shows that there are enough of them; see Remark~\ref{rem:blocks}.

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
We may suppose that $\mathcal{A}$ is not empty. Let $\mathcal{G}$ be the collection of the subsets $J$ of $\{1,\dots,2K\}$ with $K$ elements for which $(\mathrm{LC}_{a_J})$ holds, and write $z_J=(z_i)_{i\in J}$. By Lemma~\ref{lem:usable}, every set of $K+1$ indices contains a member of $\mathcal{G}$. The inequality \eqref{dcond} holds with $m=K$, because $d\geqslant 3$. So Lemma~\ref{lem:block} applies to the vector $a_J$ for each $J\in\mathcal{G}$, with $m=K$. It supplies a nonzero polynomial $\Delta_J$ in $K$ variables such that
\begin{equation}\label{block}
\#\bigl\{x\in\mathbb{Z}^K\cap[-P,P]^K:\ F_{a_J}(x)=\nu'\ \text{and}\ \Delta_J(x)\ne 0\bigr\}\ll_{a,\mathbf{k},d}P^{2/d}
\end{equation}
uniformly for $\nu'\in\mathbb{Q}^t$ and $P\geqslant 1$.

Consider the solutions $z\in\mathcal{A}^{2K}$ with $\Delta_J(z_J)\ne 0$, for a given $J\in\mathcal{G}$. There are $(\#\mathcal{A})^K$ possibilities for the coordinates $z_i$ with $i\notin J$, and each of them fixes the value of $F_{a_J}(z_J)$. By \eqref{block}, the number of these solutions is therefore $O(P^{2/d}(\#\mathcal{A})^K)$. The remaining solutions lie in the closed subset $\mathcal{E}$ of $\mathbb{A}^{2K}$ defined by the equations $\Delta_J(z_J)=0$, in which $J$ runs over $\mathcal{G}$. As in the proof of Theorem~\ref{thm:general}, on each component of $\mathcal{E}$ at most $K$ of the coordinate functions are algebraically independent, so each component has dimension at most $K$. By Lemma~\ref{lem:cartesian}, the set $\mathcal{E}$ contains $O((\#\mathcal{A})^K)$ points of $\mathcal{A}^{2K}$. The theorem follows on summing over $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sets}, assuming Theorem~\ref{thm:LCplus}]
When $K=1$ the system \eqref{system} is the equation $x_1=x_2$, and $J_{1,\mathbf{k}}(\mathcal{A})=\#\mathcal{A}$. Suppose that $K\geqslant 2$, and let $a$ be the vector whose first $K$ entries are $1$ and whose last $K$ entries are $-1$. Then $J_{K,\mathbf{k}}(\mathcal{A})$ is the number that is estimated in Theorem~\ref{thm:thin}, with $\nu=0$ and $P=X$.
\end{proof}

\begin{remark}\label{rem:blocks}
What makes the passage to thin sets possible is that \eqref{block} is a pointwise bound: outside a fixed hypersurface, a block of $K$ variables for which the condition of Definition~\ref{def:LC} holds represents each vector at most $O(P^{2/d})$ times. For a block of $K+1$ variables the bound of Lemma~\ref{lem:block} is $O(P^{1+2/d})$, and with such blocks the argument gives only the bound $O(P^{1+2/d}(\#\mathcal{A})^{K-1})$, which is of no use when $\mathcal{A}$ is thin. For Vinogradov's system, the condition $(\mathrm{LC}_{a_J})$ fails exactly for the blocks of $K$ variables whose coefficients have sum zero, by Theorem~\ref{thm:LC}(ii). When $K$ is even, the system \eqref{system} with $s=K$ has such blocks, namely those with as many coefficients $1$ as $-1$. They are not needed. By Lemma~\ref{lem:usable}, the other blocks confine the exceptional solutions to a closed set of dimension at most $K$, and this is all that the argument requires.
\end{remark}

\subsection{Weights}
We turn to Theorem~\ref{thm:weights}. Let $X\geqslant 1$. For a family $\mathfrak{w}$ of complex numbers indexed by the integers $x$ with $|x|\leqslant X$, let $\Upsilon(\mathfrak{w})$ denote the norm of the function $f(\boldsymbol{\alpha};\mathfrak{w})$ in $L^{2K}([0,1)^t)$, and let $\|\mathfrak{w}\|$ denote the Euclidean norm of $\mathfrak{w}$.

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
The function $f(\boldsymbol{\alpha};\mathfrak{w})$ depends linearly on $\mathfrak{w}$, so Minkowski's inequality gives $\Upsilon(\mathfrak{w}+\mathfrak{v})\leqslant\Upsilon(\mathfrak{w})+\Upsilon(\mathfrak{v})$. By \eqref{orth}, the number $\Upsilon(\mathfrak{w})$ does not decrease when each $\mathfrak{w}_x$ is replaced by its absolute value. Also by \eqref{orth}, one has $\Upsilon(\mathfrak{v})\leqslant\Upsilon(\mathfrak{v}')$ whenever $0\leqslant\mathfrak{v}_x\leqslant\mathfrak{v}'_x$ for every $x$, and $\Upsilon(\mathfrak{w})^{2K}=J_{K,\mathbf{k}}(\mathcal{A})$ when $\mathfrak{w}$ is the indicator function of a set $\mathcal{A}$. The first assertion of the theorem is the bound $\Upsilon(\mathfrak{w})^{2K}\ll X^{2/d}\|\mathfrak{w}\|^{2K}$, both sides of which are homogeneous of degree $2K$. So we may suppose that the numbers $\mathfrak{w}_x$ are real and nonnegative, and that $\|\mathfrak{w}\|=1$. Then $\mathfrak{w}_x\leqslant 1$ for every $x$.

Let $j_0$ be the least positive integer with $4^{j_0}\geqslant 2X+1$. For $0\leqslant j<j_0$ let $\mathcal{A}_j$ be the set of integers $x$ with $2^{-j-1}<\mathfrak{w}_x\leqslant 2^{-j}$, and let $\mathfrak{w}^{(j)}$ be the family that agrees with $\mathfrak{w}$ on $\mathcal{A}_j$ and vanishes elsewhere. Let $\mathfrak{w}'$ be the family that agrees with $\mathfrak{w}$ at the integers $x$ with $\mathfrak{w}_x\leqslant 2^{-j_0}$ and vanishes elsewhere. Then $\mathfrak{w}$ is the sum of these $j_0+1$ families, and so
\[
\Upsilon(\mathfrak{w})\leqslant\sum_{j<j_0}\Upsilon(\mathfrak{w}^{(j)})+\Upsilon(\mathfrak{w}').
\]
By the monotonicity noted above, and by Theorem~\ref{thm:sets} with $2d$ in place of $d$, one has
\[
\Upsilon(\mathfrak{w}^{(j)})^{2K}\leqslant 4^{-jK}J_{K,\mathbf{k}}(\mathcal{A}_j)\ll X^{1/d}\bigl(4^{-j}\,\#\mathcal{A}_j\bigr)^K,
\]
with an implied constant that depends only on $\mathbf{k}$ and $d$. In the same way, the number $\Upsilon(\mathfrak{w}')^{2K}$ is $O(X^{1/d}(4^{-j_0}(2X+1))^K)$, and hence it is $O(X^{1/d})$. Moreover, the number $4^{-j}\,\#\mathcal{A}_j$ is at most $4$ times the sum of $\mathfrak{w}_x^2$ over $x\in\mathcal{A}_j$, and these sums add up to at most $\|\mathfrak{w}\|^2$. Since $\|\mathfrak{w}\|=1$, Cauchy's inequality therefore gives
\[
\Upsilon(\mathfrak{w})\ll X^{1/(2dK)}\bigl(j_0^{1/2}+1\bigr).
\]
Since $j_0\ll\log 2X$, it follows that $\Upsilon(\mathfrak{w})^{2K}\ll X^{1/d}(\log 2X)^K$, and the right side here is $O(X^{2/d})$. This proves the first assertion.

For the second assertion, choose $d$ with $2/d<\varepsilon$. Suppose first that $s\geqslant K$. By Cauchy's inequality one has $|f(\boldsymbol{\alpha};\mathfrak{w})|^2\leqslant(2X+1)\|\mathfrak{w}\|^2$ for every $\boldsymbol{\alpha}$, and so the integral of $|f(\boldsymbol{\alpha};\mathfrak{w})|^{2s}$ is at most $((2X+1)\|\mathfrak{w}\|^2)^{s-K}\Upsilon(\mathfrak{w})^{2K}$. Suppose now that $1\leqslant s<K$. The set $[0,1)^t$ has measure $1$, so by H\"older's inequality the norm of the function $f(\boldsymbol{\alpha};\mathfrak{w})$ in $L^{2s}$ does not exceed its norm in $L^{2K}$. Thus
\[
\int_{[0,1)^t}|f(\boldsymbol{\alpha};\mathfrak{w})|^{2s}\,\mathrm{d}\boldsymbol{\alpha}\leqslant\Upsilon(\mathfrak{w})^{2s}.
\]
In both cases the second assertion follows from the first. We have not used the second moment of $f(\boldsymbol{\alpha};\mathfrak{w})$, which may exceed $\|\mathfrak{w}\|^2$ when every exponent $k_j$ is even.
\end{proof}

\begin{remark}\label{rem:levels}
The weights are not treated directly, because of the exceptional solutions. Let $J$ be a set of $K$ indices such that \eqref{block} is available for $a_J$ and for the complementary block, and consider first the solutions $z$ for which both $z_J$ and the complementary block lie outside the corresponding hypersurfaces. By \eqref{block}, each of the two blocks then determines the other up to $O(X^{2/d})$ possibilities, and the inequality of the arithmetic and geometric means bounds the contribution of these solutions to the right side of \eqref{orth} by $O(X^{2/d}\|\mathfrak{w}\|^{2K})$. For the other solutions we know only that they lie on a fixed proper closed subset, and a sum of weights over the integral points of a variety is not controlled by the dimension of the variety. The number of points with coordinates in a given set is so controlled, by Lemma~\ref{lem:cartesian}, and this is why the proof passes through Theorem~\ref{thm:sets}. The decomposition into the sets $\mathcal{A}_j$ costs only the factor $(\log 2X)^K$, which is harmless since $d$ is arbitrary.
\end{remark}

\begin{remark}\label{rem:multilinear}
Theorem~\ref{thm:weights} has a version with coefficients and right-hand sides, in the manner of Theorem~\ref{thm:coeff}. Let $d$ be an integer with $d\geqslant 3$, let $a_1,\dots,a_{2K}$ be nonzero integers and let $\nu\in\mathbb{Z}^t$. For $1\leqslant i\leqslant 2K$ let $\mathfrak{w}^{(i)}$ be a family of complex numbers indexed by the integers $x$ with $|x|\leqslant X$. By orthogonality, the sum of the products $\mathfrak{w}^{(1)}_{z_1}\cdots\mathfrak{w}^{(2K)}_{z_{2K}}$ over the solutions $z$ of the equations $\sum_ia_iz_i^{k_j}=\nu_j$ with $|z_i|\leqslant X$ is
\[
\int_{[0,1)^t}\prod_{i=1}^{2K}f\bigl(a_i\boldsymbol{\alpha};\mathfrak{w}^{(i)}\bigr)\,e(-\alpha_1\nu_1-\dots-\alpha_t\nu_t)\,\mathrm{d}\boldsymbol{\alpha}.
\]
The map $\boldsymbol{\alpha}\mapsto a_i\boldsymbol{\alpha}$ preserves the measure of the torus, so the norm of the function $f(a_i\boldsymbol{\alpha};\mathfrak{w}^{(i)})$ in $L^{2K}([0,1)^t)$ is $\Upsilon(\mathfrak{w}^{(i)})$. By H\"older's inequality and Theorem~\ref{thm:weights}, the sum is therefore $O(X^{2/d})$ times the product of the numbers $\|\mathfrak{w}^{(i)}\|$.
\end{remark}

\subsection{Powers}\label{ss:powers}
When $t=1$ and $k_1\geqslant 3$, the factor $X^\varepsilon$ can be removed from the second estimate of Theorem~\ref{thm:weights} in the range $s>K$, by means of a theorem of Henriot and Hughes \cite{HH2018}. In \cite[Corollary~1.2]{HH2018} the estimate of the following corollary is deduced from Hypothesis $K$. Our proof follows the same lines, with Theorem~\ref{thm:weights} supplying the estimate at the critical exponent in place of that hypothesis.

\begin{corollary}\label{cor:powers}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $k$ be an integer with $k\geqslant 3$, and let $p$ be a real number with $p>2k$. Then for every $X\geqslant 1$ and every family $\mathfrak{w}$ of complex numbers indexed by the integers $x$ with $|x|\leqslant X$, one has
\[
\int_0^1\Bigl|\sum_{|x|\leqslant X}\mathfrak{w}_x\,e(\alpha x^k)\Bigr|^p\,\mathrm{d}\alpha\ll_{k,p}X^{p/2-k}\Bigl(\sum_{|x|\leqslant X}|\mathfrak{w}_x|^2\Bigr)^{p/2}.
\]
\end{corollary}

\begin{proof}
Let $\mathbf{k}=(k)$, so that $K=k$ and the sum in question is $f(\alpha;\mathfrak{w})$. We may suppose that $X$ is an integer and that $\|\mathfrak{w}\|=1$. Put $\tau=\max\{2^{1-k},1/(k(k-1))\}$ and $\zeta=\tau/4$. By \cite[Theorem~1.1]{HH2018}, the integral of $|f(\alpha;\mathfrak{w})|^p$ over the set of $\alpha\in[0,1)$ with $|f(\alpha;\mathfrak{w})|\geqslant X^{1/2-\zeta}$ is $O(X^{p/2-k})$. On the complement of this set one has
\[
|f(\alpha;\mathfrak{w})|^p\leqslant X^{(1/2-\zeta)(p-2k)}|f(\alpha;\mathfrak{w})|^{2k}.
\]
By Theorem~\ref{thm:weights}, the integral over the complement is therefore $O(X^{p/2-k-\zeta(p-2k)+\varepsilon})$, for each $\varepsilon>0$. The corollary follows on taking $\varepsilon=\zeta(p-2k)$.
\end{proof}

When $\mathfrak{w}_x$ is $1$ for $1\leqslant x\leqslant X$ and is $0$ otherwise, Corollary~\ref{cor:powers} with $p=2s$ gives the bound $J_{s,\mathbf{k}}(X)\ll X^{2s-K}$ when $t=1$ and $s>K$, provided that $k_1\geqslant 3$. For this unweighted sum more is true, for every system, by Theorem~\ref{thm:main}. The content of Corollary~\ref{cor:powers} is the estimate with weights.

\section{Log canonical thresholds and oscillatory integrals}\label{sec:analytic}

In this section we prove Theorem~\ref{thm:LCplus}, and we show that the morphism $F_a$ is (FRS) when $m\geqslant\kappa+1$. For a polynomial $f\in\mathbb{C}[z]$ and a point $z\in\mathbb{C}$ put
\[
H_f(z)=\max_{l\geqslant 1}\bigl|f^{(l)}(z)/l!\bigr|^{1/l}.
\]

\subsection{An oscillatory integral in one complex variable}
The estimate of this subsection is Proposition~\ref{prop:osc}. It is the case of one variable of a theorem of Wright \cite[Theorem~1.1]{Wri2020}, in which the phase is normalized slightly differently, and it is the complex analogue of the estimate for trigonometric integrals in \cite{AKC1979b}. The proof given here is by integration by parts, and its one non-trivial ingredient is the following bound.

\begin{lemma}\label{lem:M}
Let $g\in\mathbb{C}[z]$ be a polynomial of degree $N\geqslant 1$, let $\zeta$ be a root of $g$ and let $\lambda>0$. Then
\[
\int_{|g(z)|\geqslant\lambda}\frac{\mathrm{d}A(z)}{|g(z)|^2\,|z-\zeta|^2}\leqslant\frac{432\pi N}{\lambda^2}.
\]
\end{lemma}

\begin{proof}
On replacing $g(z)$ by $\lambda^{-1}g(z+\zeta)$, we may suppose that $\lambda=1$ and $\zeta=0$. Write
\[
g(z)=g_0z\prod_{j=2}^N(z-\zeta_j),
\]
and for $r>0$ consider the maximum of $|g|$ on the circle $|z|=r$. By the maximum principle, this maximum is a continuous and strictly increasing function of $r$, and it takes every positive value. Let $r_0$ be the radius for which it equals $1$. Then $|g(z)|<1$ whenever $|z|<r_0$. Moreover, one has $1\leqslant|g_0|r_0\prod_j(r_0+|\zeta_j|)$, and therefore
\begin{equation}\label{glower}
|g(z)|\geqslant\frac{|z|}{r_0}\prod_{j=2}^N\frac{|z-\zeta_j|}{r_0+|\zeta_j|}
\end{equation}
for every $z$. Let $i\geqslant 0$ be an integer and put $r_i=2^ir_0$. Let $\mathcal{D}_i$ be the annulus defined by $r_i\leqslant|z|<2r_i$, and let $\Theta$ be the set of indices $j$ with $r_i/2<|\zeta_j|<4r_i$. For $z\in\mathcal{D}_i$, the factor with index $j$ in the product in \eqref{glower} is at least $\frac13$ when $j\notin\Theta$, and it is at least $|z-\zeta_j|/(5r_i)$ when $j\in\Theta$. Moreover, wherever $|g|\geqslant 1$ one has $|g|^{-2}\leqslant|g|^{-1/N}$. It follows that
\[
\int_{\mathcal{D}_i\cap\{|g|\geqslant 1\}}\frac{\mathrm{d}A(z)}{|g(z)|^2\,|z|^2}\leqslant\frac{3}{r_i^2}\Bigl(\frac{r_0}{r_i}\Bigr)^{1/N}\int_{\mathcal{D}_i}\prod_{j\in\Theta}\Bigl(\frac{5r_i}{|z-\zeta_j|}\Bigr)^{1/N}\,\mathrm{d}A(z).
\]
When $\Theta$ is empty the last integrand is $1$. Otherwise, by the inequality of the arithmetic and geometric means, it is at most the average over $j\in\Theta$ of the functions $(5r_i/|z-\zeta_j|)^{|\Theta|/N}$. Here the exponent $|\Theta|/N$ is less than $1$, and $|z-\zeta_j|<6r_i$ for $z\in\mathcal{D}_i$ and $j\in\Theta$. So in either case the last integral is at most
\[
\max_{0\leqslant\vartheta\leqslant 1}\int_{|u|<6r_i}\Bigl(\frac{5r_i}{|u|}\Bigr)^{\vartheta}\,\mathrm{d}A(u)\leqslant 72\pi r_i^2.
\]
Hence the annulus $\mathcal{D}_i$ contributes at most $216\pi2^{-i/N}$ to the integral in the lemma. The region of integration lies in the union of these annuli, and $\sum_{i\geqslant 0}2^{-i/N}=(1-2^{-1/N})^{-1}\leqslant 2N$. The lemma follows.
\end{proof}

\begin{proposition}\label{prop:osc}
Let $n\geqslant 1$ and let $\varphi\in C_c^\infty(\mathbb{C})$. There is a constant $C_1$, depending only on $n$ and $\varphi$, with the following property. Let $f\in\mathbb{C}[z]$ be a polynomial whose degree lies between $1$ and $n$, and let $H>0$ be such that $H_f(z)\geqslant H$ for every $z$ in the support of $\varphi$. Then
\[
\Bigl|\int_{\mathbb{C}}\varphi(z)\,e\bigl(\mathrm{Re}\,f(z)\bigr)\,\mathrm{d}A(z)\Bigr|\leqslant C_1H^{-2}.
\]
\end{proposition}

\begin{proof}
Write $\partial$ for the operator $\frac12(\partial/\partial x-i\,\partial/\partial y)$, where $z=x+iy$. Put $g=f'$, a nonzero polynomial of degree $N$ with $0\leqslant N\leqslant n-1$, and let $\zeta_i$ $(1\leqslant i\leqslant N)$ be its roots, repeated according to multiplicity. Since $e(\mathrm{Re}\,f)=\exp(\pi i(f+\overline{f}))$ and $\partial\overline{f}=0$, one has
\begin{equation}\label{dbar}
\partial\,e(\mathrm{Re}\,f)=\pi i\,g\,e(\mathrm{Re}\,f).
\end{equation}
Let $\eta$ be a smooth function with compact support on which $g$ does not vanish. Two integrations by parts, each using \eqref{dbar}, give
\begin{equation}\label{parts}
\int_{\mathbb{C}}\eta\,e(\mathrm{Re}\,f)\,\mathrm{d}A=-\frac1{\pi^2}\int_{\mathbb{C}}\partial\Bigl(\frac1g\,\partial\Bigl(\frac{\eta}{g}\Bigr)\Bigr)\,e(\mathrm{Re}\,f)\,\mathrm{d}A,
\end{equation}
and a short computation shows that
\begin{equation}\label{expand}
\partial\Bigl(\frac1g\,\partial\Bigl(\frac{\eta}{g}\Bigr)\Bigr)=\frac{\partial^2\eta}{g^2}-\frac{3g'\,\partial\eta}{g^3}+\frac{(3g'^2-gg'')\,\eta}{g^4}.
\end{equation}

Fix a smooth function $\chi\colon\mathbb{R}\to[0,1]$ that equals $1$ on $(-\infty,1]$ and vanishes on $[2,\infty)$. For $\lambda>0$ put $\psi=\chi(|g|^2/\lambda^2)$ and $\eta=\varphi(1-\psi)$. Then $\eta$ is smooth and vanishes wherever $|g|\leqslant\lambda$, and the derivatives of $\psi$ vanish outside the region in which $\lambda\leqslant|g|\leqslant\sqrt2\lambda$. Since $\partial|g|^2=g'\overline{g}$, in that region one has
\[
|\partial\psi|\ll\frac{|g'|}{|g|}\quad\text{and}\quad|\partial^2\psi|\ll\frac{|g'|^2}{|g|^2}+\frac{|g''|}{|g|},
\]
with absolute implied constants. Let $\Omega$ be the set of points of the support of $\varphi$ at which $|g|\geqslant\lambda$. By \eqref{expand}, the integrand on the right of \eqref{parts} vanishes outside $\Omega$, and on $\Omega$ one has
\[
\Bigl|\partial\Bigl(\frac1g\,\partial\Bigl(\frac{\eta}{g}\Bigr)\Bigr)\Bigr|\ll\frac1{|g|^2}\Bigl(1+\frac{|g'|^2}{|g|^2}+\frac{|g''|}{|g|}\Bigr),
\]
in which the implied constant depends only on $\varphi$. Now $g'/g$ is the sum of the functions $(z-\zeta_i)^{-1}$, and $g''/g$ is the sum of the products $(z-\zeta_i)^{-1}(z-\zeta_j)^{-1}$ over the ordered pairs of distinct indices. Hence both $|g'|^2/|g|^2$ and $|g''|/|g|$ are at most $N\sum_i|z-\zeta_i|^{-2}$. The integral of $|g|^{-2}$ over $\Omega$ is $O(\lambda^{-2})$, and Lemma~\ref{lem:M} bounds the contribution of each root. From \eqref{parts} we conclude that there is a constant $C$, depending only on $n$ and $\varphi$, such that
\begin{equation}\label{away}
\Bigl|\int_{\mathbb{C}}\varphi\,(1-\psi)\,e(\mathrm{Re}\,f)\,\mathrm{d}A\Bigr|\leqslant C\lambda^{-2}
\end{equation}
for every $\lambda>0$.

Now take $\lambda=H/2$. The function $\varphi\psi$ is bounded, and it vanishes outside the set $\mathcal{L}$ of points $z$ of the support of $\varphi$ with $|g(z)|\leqslant H/\sqrt2$. We claim that every point of $\mathcal{L}$ lies within a distance $N/H$ of some root of $g$. Then $\mathcal{L}$ has area at most $\pi N^3H^{-2}$, and the proposition follows from \eqref{away}. To prove the claim, let $z\in\mathcal{L}$. Since $H_f(z)\geqslant H$, there is an integer $l\geqslant 1$ with $|f^{(l)}(z)|\geqslant l!\,H^l$, and $l\geqslant 2$ because $|f'(z)|<H$. In particular $N\geqslant 1$. We may suppose that $g(z)\ne 0$, and we let $\delta$ be the distance from $z$ to the nearest root of $g$. The quotient $g^{(l-1)}(z)/g(z)$ is a sum of at most $N^{l-1}$ products of $l-1$ factors $(z-\zeta_i)^{-1}$, and so
\[
l!\,H^l\leqslant|g^{(l-1)}(z)|\leqslant|g(z)|\,(N/\delta)^{l-1}\leqslant H\,(N/\delta)^{l-1}.
\]
Hence $\delta\leqslant N/H$.
\end{proof}

\subsection{Mean values}
Put $n=k_t$, and fix a function $\varphi\in C_c^\infty(\mathbb{C})$ with $0\leqslant\varphi\leqslant 1$ that equals $1$ on the disc $|z|\leqslant\frac12$ and vanishes outside the disc $|z|\leqslant 1$. For $\alpha\in\mathbb{C}^t$ put
\[
f_\alpha(z)=\sum_{j=1}^t\alpha_jz^{k_j}\quad\text{and}\quad I(\alpha)=\int_{\mathbb{C}}\varphi(z)\,e\bigl(\mathrm{Re}\,f_\alpha(z)\bigr)\,\mathrm{d}A(z),
\]
and let $H(\alpha)$ denote the minimum of $H_{f_\alpha}(z)$ over the disc $|z|\leqslant 1$. When $\alpha\ne 0$ the polynomial $f_\alpha$ has degree between $1$ and $n$. So Proposition~\ref{prop:osc} supplies a constant $C_1$, depending only on $n$ and $\varphi$, such that
\begin{equation}\label{Ibound}
|I(\alpha)|\leqslant C_1H(\alpha)^{-2}\quad(\alpha\ne 0).
\end{equation}
The next lemma is the count of Arkhipov, Karatsuba and Chubarikov \cite{AKC1979b}, carried over to $\mathbb{C}$ as in \cite{Wri2020}.

\begin{lemma}\label{lem:measure}
There is a constant $C_2$, depending only on $\mathbf{k}$, with the following property. For every real number $Q\geqslant 1$, the set of $\alpha\in\mathbb{C}^t$ with $H(\alpha)\leqslant Q$ has measure at most $C_2Q^{2K+2}$. When $\mathbf{k}\ne(1,2,\dots,t)$, its measure is at most $C_2Q^{2K}(1+\log Q)$.
\end{lemma}

\begin{proof}
Let $\mathcal{N}$ be the set of points of the lattice $Q^{-1}(\mathbb{Z}+i\mathbb{Z})$ of modulus at most $2$. It has at most $25Q^2$ elements, and every point of the closed unit disc lies within $1/Q$ of one of them. Let $\alpha$ satisfy $H(\alpha)\leqslant Q$, and choose $z_*$ in the closed unit disc with $H_{f_\alpha}(z_*)\leqslant Q$, so that $|f_\alpha^{(h)}(z_*)/h!|\leqslant Q^h$ for $h\geqslant 1$. Choose $z_0\in\mathcal{N}$ with $|z_0-z_*|\leqslant 1/Q$. By Taylor's formula, for $1\leqslant l\leqslant n$ one has
\[
\Bigl|\frac{f_\alpha^{(l)}(z_0)}{l!}\Bigr|=\Bigl|\sum_{h=l}^n\binom hl\frac{f_\alpha^{(h)}(z_*)}{h!}(z_0-z_*)^{h-l}\Bigr|\leqslant\sum_{h=l}^n\binom hlQ^l\leqslant 2^{n+1}Q^l.
\]
Hence $\alpha$ lies in the set
\[
\mathcal{H}(z_0)=\bigl\{\alpha\in\mathbb{C}^t:\ |f_\alpha^{(l)}(z_0)/l!|\leqslant 2^{n+1}Q^l\ (1\leqslant l\leqslant n)\bigr\}.
\]
Put $\beta_i=f_\alpha^{(k_i)}(z_0)/k_i!$ for $1\leqslant i\leqslant t$. Since $\beta_i=\sum_{j\geqslant i}\binom{k_j}{k_i}\alpha_jz_0^{k_j-k_i}$, the linear map sending $\alpha$ to $\beta=(\beta_1,\dots,\beta_t)$ is given by a triangular matrix with diagonal entries $1$. It therefore preserves Lebesgue measure on $\mathbb{C}^t$. The conditions defining $\mathcal{H}(z_0)$ in which $l$ is one of the exponents $k_i$ confine $\beta$ to a polydisc of measure $\pi^t4^{(n+1)t}Q^{2K}$. The first assertion follows on summing over $z_0\in\mathcal{N}$.

Suppose now that $\mathbf{k}\ne(1,2,\dots,t)$, and let $l_0$ be the largest positive integer less than $n$ that is not one of the exponents $k_j$. Then each of the integers from $l_0+1$ to $n$ is one of these exponents, and we define $j_0$ by $k_{j_0}=l_0+1$. The coefficient of $z^{l_0}$ in $f_\alpha(z)$ is zero. On expanding $f_\alpha$ in powers of $z-z_0$, we find that
\[
\sum_{h=l_0}^n\binom h{l_0}\frac{f_\alpha^{(h)}(z_0)}{h!}(-z_0)^{h-l_0}=0.
\]
The term with $h=l_0+1$ is $-(l_0+1)z_0\beta_{j_0}$, and the terms with $h\geqslant l_0+2$ depend only on the coordinates $\beta_j$ with $j>j_0$. Suppose that $z_0\ne 0$. When $\alpha\in\mathcal{H}(z_0)$ and the latter coordinates are fixed, the condition with $l=l_0$ then confines $\beta_{j_0}$ to a disc of radius $2^{n+1}Q^{l_0}/|z_0|$. In any case, this coordinate lies in the disc of radius $2^{n+1}Q^{l_0+1}$ about the origin. Consequently, the measure of $\mathcal{H}(z_0)$ is at most
\[
\pi^t4^{(n+1)t}Q^{2K}\min\bigl\{1,(Q|z_0|)^{-2}\bigr\},
\]
in which the minimum is taken to be $1$ when $z_0=0$. The points of $\mathcal{N}$ are the numbers $\omega/Q$ in which $\omega$ is a Gaussian integer of modulus at most $2Q$, and the sum of $\min\{1,|\omega|^{-2}\}$ over these $\omega$ is $O(1+\log Q)$. The second assertion follows.
\end{proof}

\begin{proposition}\label{prop:Lq}
The function $I$ belongs to $L^q(\mathbb{C}^t)$ for every real number $q>\kappa$.
\end{proposition}

\begin{proof}
One has $|I(\alpha)|\leqslant\pi$ for every $\alpha$. By Lemma~\ref{lem:measure}, for each integer $i\geqslant 0$ the set where $H(\alpha)\leqslant 2^i$ has measure at most $C_2(i+1)2^{2\kappa i}$. In particular, the set where $H(\alpha)\leqslant 1$ has finite measure. By \eqref{Ibound}, the set where $2^i<H(\alpha)\leqslant 2^{i+1}$ contributes at most $C_1^q2^{-2iq}C_2(i+2)2^{2\kappa(i+1)}$ to the integral of $|I|^q$. The sum of these bounds over $i$ converges, because $q>\kappa$.
\end{proof}

\subsection{Integrability}
Let $\mathcal{P}$ denote the polydisc in $\mathbb{C}^m$ defined by $|z_i|\leqslant\frac12$ for $1\leqslant i\leqslant m$.

\begin{proposition}\label{prop:integrable}
Let $m\geqslant\kappa$, let $a\in(\mathbb{C}^\times)^m$ and let $0<\sigma<t$. Then there is a constant $C_4$ such that, for every $\nu\in\mathbb{C}^t$, one has
\[
\int_{\mathcal{P}}\|F_a(z)-\nu\|^{-2\sigma}\,\mathrm{d}V(z)\leqslant C_4.
\]
\end{proposition}

\begin{proof}
Put $\Phi(z)=\prod_i\varphi(z_i)$, and for $\alpha$ and $y$ in $\mathbb{C}^t$ write $\alpha\cdot y=\sum_j\alpha_jy_j$. The real part of $\alpha\cdot y$ is the Euclidean inner product of $\overline{\alpha}$ and $y$ in $\mathbb{R}^{2t}$, and the function $\|\alpha\|^2$ is unchanged when $\alpha$ is replaced by $\overline{\alpha}$. So for $\lambda>0$ the formula for the Fourier transform of a Gaussian function gives
\[
e^{-\pi\lambda\|y\|^2}=\lambda^{-t}\int_{\mathbb{C}^t}e^{-\pi\|\alpha\|^2/\lambda}\,e\bigl(\mathrm{Re}(\alpha\cdot y)\bigr)\,\mathrm{d}V(\alpha).
\]
Take $y=F_a(z)-\nu$, multiply by $\Phi(z)$ and integrate over $z$. The double integral converges absolutely, and $\alpha\cdot F_a(z)=\sum_if_{a_i\alpha}(z_i)$. Fubini's theorem therefore gives
\begin{equation}\label{gauss}
\begin{aligned}
\int_{\mathbb{C}^m}&\Phi(z)e^{-\pi\lambda\|F_a(z)-\nu\|^2}\,\mathrm{d}V(z)\\
&=\lambda^{-t}\int_{\mathbb{C}^t}e^{-\pi\|\alpha\|^2/\lambda}\,e\bigl(-\mathrm{Re}(\alpha\cdot\nu)\bigr)\prod_{i=1}^mI(a_i\alpha)\,\mathrm{d}V(\alpha).
\end{aligned}
\end{equation}
Now multiply by $\lambda^{\sigma-1}$ and integrate over $\lambda>0$, taking absolute values on the right. Put $C_3=\Gamma(t-\sigma)\pi^{2\sigma-t}/\Gamma(\sigma)$. By Tonelli's theorem and the two formulae
\[
\int_0^\infty\lambda^{\sigma-1}e^{-\pi\lambda x}\,\mathrm{d}\lambda=\Gamma(\sigma)(\pi x)^{-\sigma}\quad\text{and}\quad\int_0^\infty\lambda^{\sigma-t-1}e^{-\pi x/\lambda}\,\mathrm{d}\lambda=\Gamma(t-\sigma)(\pi x)^{\sigma-t},
\]
valid for $x>0$, we obtain
\begin{equation}\label{potential}
\int_{\mathbb{C}^m}\Phi(z)\|F_a(z)-\nu\|^{-2\sigma}\,\mathrm{d}V(z)\leqslant C_3\int_{\mathbb{C}^t}\|\alpha\|^{2\sigma-2t}\prod_{i=1}^m|I(a_i\alpha)|\,\mathrm{d}V(\alpha).
\end{equation}
The right side does not depend on $\nu$, and it remains to show that it is finite. The part of the integral with $\|\alpha\|\leqslant 1$ is finite, because $|I|\leqslant\pi$ and $2t-2\sigma<2t$. For the rest, choose $q$ with $m<q<mt/\sigma$, and let $q'$ be the exponent conjugate to $q/m$. Since $q>m\geqslant\kappa$, Proposition~\ref{prop:Lq} and a linear change of variable show that each of the functions $\alpha\mapsto I(a_i\alpha)$ lies in $L^q(\mathbb{C}^t)$, so by H\"older's inequality their product lies in $L^{q/m}(\mathbb{C}^t)$. Moreover, the function $\|\alpha\|^{2\sigma-2t}$ lies in $L^{q'}$ on the region $\|\alpha\|\geqslant 1$, because $(2t-2\sigma)q'>2t$ when $q/m<t/\sigma$. A second application of H\"older's inequality shows that the right side of \eqref{potential} is finite. Since $\Phi$ equals $1$ on $\mathcal{P}$, the proposition follows.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:LCplus}}
We first treat a single fibre.

\begin{proposition}\label{prop:lct}
Let $m\geqslant\kappa$, let $a\in(\mathbb{C}^\times)^m$ and $\nu\in\mathbb{C}^t$, and let $Z$ be the fibre of $F_a$ over $\nu$. Then the pair $(\mathbb{A}^m,t\cdot Z)$ is log canonical.
\end{proposition}

\begin{proof}
Write $G=F_a-\nu$. The components $G_j$ of $G$ generate the ideal of $Z$, and $\|G\|^2$ is the sum of the squares of their absolute values. Let $z_1\in\mathbb{C}^m$, and choose a real number $\lambda$ with $0<\lambda\leqslant 1$ for which $\lambda z_1$ lies in the interior of $\mathcal{P}$. Define $\nu'\in\mathbb{C}^t$ by $\nu'_j=\lambda^{k_j}\nu_j$. By \eqref{dilate} one has $F_{a,j}(\lambda z)-\nu'_j=\lambda^{k_j}G_j(z)$, and hence $\|F_a(\lambda z)-\nu'\|\leqslant\|G(z)\|$ for every $z$. By a change of variable and Proposition~\ref{prop:integrable}, applied with $\nu'$ in place of $\nu$, the function $\|G\|^{-2\sigma}$ is therefore integrable on a neighbourhood of $z_1$, for every $\sigma<t$. By the analytic description \eqref{analytic-lct}, the ideal of $Z$ therefore has log canonical threshold at least $t$ at each of the points of $Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:LCplus}]
Let $m\geqslant\kappa$ and $a\in(\mathbb{C}^\times)^m$. By Proposition~\ref{prop:lct} and Lemma~\ref{lem:reducedCI}, every nonempty fibre of $F_a$ is a reduced complete intersection of codimension $t$, and so it has pure dimension $m-t$. As in the proof of Lemma~\ref{lem:flatF}, it follows that $F_a$ is flat and surjective. The remaining assertions are contained in Proposition~\ref{prop:lct}, and $(\mathrm{LC}_a)$ is the case of the fibre over the origin.
\end{proof}

\begin{remark}\label{rem:sharp}
The proofs of Propositions~\ref{prop:integrable} and \ref{prop:lct} use only that $I\in L^q(\mathbb{C}^t)$ for every $q>m$. They show that, for any positive integer $m$ with this property, the condition $(\mathrm{LC}_a)$ holds for every $a\in(\mathbb{C}^\times)^m$. By Theorem~\ref{thm:LC}, this is not so when $m=\kappa-1$ and $\mathbf{k}\ne(1)$. Hence the exponent $\kappa$ in Proposition~\ref{prop:Lq} cannot be replaced by $\kappa-1$, except when $\mathbf{k}=(1)$. Wright \cite[Proposition~1.4]{Wri2020} states that, for $t\geqslant 2$, the function $I$ belongs to $L^q(\mathbb{C}^t)$ if and only if $q>\kappa$. The proof given there treats the case $\mathbf{k}=(1,2,\dots,t)$, and for the remaining cases the reader is referred to the real analogue, for which see \cite{ACK2004}. We have not used these statements. The real analogues concern the convergence exponent of the singular integral in Tarry's problem and in its incomplete variants, and are due to Arkhipov, Karatsuba and Chubarikov \cite{AKC1979a,AKC1979b}.
\end{remark}

\subsection{Rational singularities}
Let $m\geqslant 1$ and $a\in(\mathbb{C}^\times)^m$, and let $\Xi_a$ denote the set of points of $\mathbb{A}^m$ at which the Jacobian matrix of $F_a$ has rank less than $t$.

\begin{lemma}\label{lem:Xi}
The set $\Xi_a$ is closed, and its dimension is at most $t-1$.
\end{lemma}

\begin{proof}
The Jacobian matrix of $F_a$ at a point $z$ has the entries $k_ja_iz_i^{k_j-1}$. So $z$ lies in $\Xi_a$ exactly when there is a nonzero vector $\alpha\in\mathbb{C}^t$ for which the derivative $f_\alpha'$ of the polynomial $f_\alpha$ vanishes at each of the numbers $z_i$. When $\alpha\ne 0$ this derivative is a nonzero polynomial, because the exponents $k_j-1$ are distinct, and it has at most $n-1$ roots. So the closed subset of $\mathbb{P}^{t-1}\times\mathbb{A}^m$ consisting of the pairs $([\alpha],z)$ with $f_\alpha'(z_i)=0$ for $1\leqslant i\leqslant m$ has finite fibres over $\mathbb{P}^{t-1}$, and its dimension is at most $t-1$. The set $\Xi_a$ is its image in $\mathbb{A}^m$, which is closed because $\mathbb{P}^{t-1}$ is complete.
\end{proof}

\begin{proposition}\label{prop:FRSm}
Let $m\geqslant\kappa+1$ and let $a\in(\mathbb{C}^\times)^m$. Then every fibre of $F_a$ is normal and has rational singularities. Thus the morphism $F_a$ is (FRS).
\end{proposition}

\begin{proof}
For $\nu\in\mathbb{C}^t$ let $Z_\nu$ denote the fibre of $F_a$ over $\nu$. By Theorem~\ref{thm:LCplus} it is a reduced complete intersection of dimension $m-t$, and so its singular locus is $Z_\nu\cap\Xi_a$. One has $m\geqslant\frac12t(t+1)+2$, and this is at least $2t+1$, because $(t-1)(t-2)\geqslant 0$. By Lemma~\ref{lem:Xi}, the singular locus of $Z_\nu$ therefore has codimension at least $m-2t+1\geqslant 2$ in $Z_\nu$, and so $Z_\nu$ is normal, by Serre's criterion.

Near each point of the manifold $Z_\nu\setminus\Xi_a$ there is a holomorphic form $\widetilde\omega$ of degree $m-t$ on an open subset of $\mathbb{C}^m$ with
\[
\mathrm{d}z_1\wedge\dots\wedge\mathrm{d}z_m=\mathrm{d}F_{a,1}\wedge\dots\wedge\mathrm{d}F_{a,t}\wedge\widetilde\omega,
\]
and its restriction to $Z_\nu$ does not depend on the choice. These restrictions define a holomorphic form $\omega_\nu$ of degree $m-t$ on $Z_\nu\setminus\Xi_a$, which vanishes nowhere. It is regular in the algebraic sense, for it is locally the restriction of the quotient of a wedge product of $m-t$ of the forms $\mathrm{d}z_i$ by a minor of the Jacobian matrix of $F_a$. Write $|\omega_\nu|^2$ for the positive measure that $\omega_\nu$ defines on $Z_\nu\setminus\Xi_a$. In local holomorphic coordinates $x$ on this manifold, it is the product of Lebesgue measure and the square of the absolute value of the coefficient of $\mathrm{d}x_1\wedge\dots\wedge\mathrm{d}x_{m-t}$ in $\omega_\nu$.

We show first that, for every $\nu\in\mathbb{C}^t$, one has
\begin{equation}\label{fibremass}
\int_{(Z_\nu\setminus\Xi_a)\cap\mathcal{P}}|\omega_\nu|^2\leqslant C_5,\quad\text{where}\quad C_5=\int_{\mathbb{C}^t}\prod_{i=1}^m|I(a_i\alpha)|\,\mathrm{d}V(\alpha).
\end{equation}
The number $C_5$ is finite, by Proposition~\ref{prop:Lq} and H\"older's inequality, because $m>\kappa$. Let $\psi\colon\mathbb{C}^m\to[0,1]$ be a continuous function with compact support disjoint from $\Xi_a$. The map $F_a$ is a submersion at each point of the support of $\psi$. So, by the implicit function theorem and Fubini's theorem, the function
\[
D_\psi(\nu')=\int_{Z_{\nu'}\setminus\Xi_a}\psi\,|\omega_{\nu'}|^2
\]
is continuous on $\mathbb{C}^t$ and has compact support, and for every $\lambda>0$ one has
\[
\int_{\mathbb{C}^m}\psi(z)\,\lambda^te^{-\pi\lambda\|F_a(z)-\nu\|^2}\,\mathrm{d}V(z)=\int_{\mathbb{C}^t}D_\psi(\nu')\,\lambda^te^{-\pi\lambda\|\nu'-\nu\|^2}\,\mathrm{d}V(\nu').
\]
Suppose that $\psi\leqslant\Phi$, with $\Phi$ as in the proof of Proposition~\ref{prop:integrable}. The identity \eqref{gauss} holds for every $m$, and it shows that the left side is then at most $C_5$. The Gaussian functions on the right have integral $1$, and they concentrate at the point $\nu$ as $\lambda\to\infty$. So the right side tends to $D_\psi(\nu)$, and we find that $D_\psi(\nu)\leqslant C_5$. Now let $\psi$ increase to the function that equals $\Phi$ outside $\Xi_a$. Since $\Phi$ equals $1$ on $\mathcal{P}$, the bound \eqref{fibremass} follows.

Let $z_1$ be a point of $Z_\nu$. Choose a real number $\mu$ with $0<\mu\leqslant 1$ for which $\mu z_1$ lies in the interior of $\mathcal{P}$, and define $\nu'$ by $\nu'_j=\mu^{k_j}\nu_j$. By \eqref{dilate}, the dilation $z\mapsto\mu z$ maps $Z_\nu$ onto $Z_{\nu'}$ and maps $\Xi_a$ onto itself, and it pulls the form $\omega_{\nu'}$ back to $\mu^{m-K}\omega_\nu$. So \eqref{fibremass}, applied with $\nu'$ in place of $\nu$, shows that the measure $|\omega_\nu|^2$ gives finite mass to the part of $Z_\nu\setminus\Xi_a$ that lies in some neighbourhood of $z_1$.

It remains to deduce that $Z_\nu$ has canonical singularities, for these are rational \cite[Theorem~5.22]{KM1998}. We may replace $Z_\nu$ by one of its connected components, which are normal varieties. Since $\omega_\nu$ is regular and vanishes nowhere on the smooth locus, its divisor is a canonical divisor of $Z_\nu$, and it is zero. Let $E$ be a divisor over $Z_\nu$, lying on a normal variety $Z'$ with a proper birational morphism $\pi\colon Z'\to Z_\nu$. Then $a(E;Z_\nu)-1$ is the order of vanishing of the rational form $\pi^*\omega_\nu$ along $E$, and we have to show that this form has no pole along $E$. Suppose that it has a pole of order $l\geqslant 1$. Choose a point $x_0$ of $E$ at which $Z'$ and $E$ are smooth, and local coordinates $x$ on $Z'$ centred at $x_0$ in which $E$ is given by $x_1=0$. Then $\pi^*\omega_\nu$ is the product of $x_1^{-l}$, a holomorphic function, and the form $\mathrm{d}x_1\wedge\dots\wedge\mathrm{d}x_{m-t}$, and we may choose $x_0$ so that this function does not vanish there. The function $|x_1|^{-2}$ is not integrable near the origin of $\mathbb{C}$, so the measure defined by $\pi^*\omega_\nu$ gives infinite mass to every neighbourhood of $x_0$. On the other hand, the morphism $\pi$ restricts to an isomorphism between dense open subsets of $Z'$ and of $Z_\nu\setminus\Xi_a$, whose complements have measure zero. So the mass of a small neighbourhood of $x_0$ is at most the mass that $|\omega_\nu|^2$ gives to the part of $Z_\nu\setminus\Xi_a$ lying in a small neighbourhood of $\pi(x_0)$, which is finite. This contradiction completes the proof.
\end{proof}

\begin{remark}\label{rem:FRSsharp}
Suppose that $\mathbf{k}\ne(1)$. Then the range $m\geqslant\kappa+1$ in Proposition~\ref{prop:FRSm} cannot be improved, in the sense that for each $m\leqslant\kappa$ there are vectors $a$ for which $F_a$ is not (FRS). To see this, suppose that $F_a$ is (FRS). Then $\widehat\Gamma_a$ is a normal complete intersection of codimension $t$ with canonical singularities. So $(\mathrm{LC}_a)$ holds, as was noted after Definition~\ref{def:LC}, and therefore $m\geqslant K$, by Theorem~\ref{thm:LC}(i). Suppose that $m=K$. Then $\widehat\Gamma_a$ is a cone of dimension $K-t$, which is positive, and the form $\omega_0$ on its smooth locus is invariant under the dilations $z\mapsto\mu z$, by the computation in the proof above. So the measure $|\omega_0|^2$ gives the same positive mass to each of the shells defined by $2^{-i-1}<\|z\|\leqslant 2^{-i}$, and it gives infinite mass to every neighbourhood of the origin. On the other hand, since $\widehat\Gamma_a$ has canonical singularities, the pull-back of $\omega_0$ to a resolution has no poles, as in the proof above. So its mass over the preimage of a compact neighbourhood of the origin is finite. This contradiction shows that $F_a$ is not (FRS) for any $a$ when $m\leqslant K$. In the remaining case, which is that of Vinogradov's system with $m=K+1$, let the entries of $a$ have sum zero. By Lemma~\ref{lem:translation}, the scheme $\widehat\Gamma_a$ is then the product of a line and the scheme $\widehat\Gamma_{a'}$, where the vector $a'$ has $K$ entries. So, if $F_a$ were (FRS), then $\widehat\Gamma_{a'}$ would be a normal complete intersection of codimension $t$ with canonical singularities. The argument just given, applied to the vector $a'$, shows that this is not the case.
\end{remark}

\section{Vinogradov's system and the diagonal point}\label{sec:three}

By Theorem~\ref{thm:LC}(ii), the condition $(\mathrm{LC}_a)$ fails for Vinogradov's system with $t\geqslant 2$ when $m=K$ and the entries of $a$ have sum zero. By Lemma~\ref{lem:translation}, the scheme $\widehat\Gamma_a$ is then the product of a line and a cone in only $K-1$ variables. In this section we show that the lifted varieties of \S\ref{sec:lift} then fail to have canonical singularities, so that for such a block it is the method itself that breaks down, and we exhibit a divisor that accounts for the failure. By Lemma~\ref{lem:usable}, the counting arguments do not need these blocks. In \S\ref{ss:clusters} we give a geometric proof of $(\mathrm{LC}_a)$ for Vinogradov's system, in the cases in which it holds.

Let $m\geqslant 2$ and $a\in(\mathbb{C}^\times)^m$, and let $\Gamma_a\subseteq\mathbb{P}^{m-1}$ be the projective scheme defined by the vanishing of the forms $F_{a,j}$. For $\nu\in\mathbb{C}^t$ let
\[
\mathcal{V}_{a,\nu}=\bigl\{[z:v]\in\mathbb{P}^m:\ F_{a,j}(z)=\nu_jv^{k_j}\ (1\leqslant j\leqslant t)\bigr\}
\]
be the closed subscheme of $\mathbb{P}^m$ defined by these equations. It contains the fibre of $F_a$ over $\nu$ as the open subset $v\ne 0$, and its section by the hyperplane $v=0$ is $\Gamma_a$. For a point $\zeta$ of $\Gamma_a$ choose $i_0$ with $\zeta_{i_0}\ne 0$ and normalize $\zeta_{i_0}=1$. For an integer $d\geqslant 1$ let $\Sigma_{\zeta,d}$ be the germ at $(\zeta,0)$ of the scheme
\begin{equation}\label{Sigma}
\bigl\{(z,w)\in\mathbb{A}^m\times\mathbb{A}^1:\ z_{i_0}=1\ \text{and}\ F_{a,j}(z)=\nu_jw^{dk_j}\ (1\leqslant j\leqslant t)\bigr\}.
\end{equation}
When $d=1$ this is the germ of $\mathcal{V}_{a,\nu}$ at the point $[\zeta:0]$, with $w$ in the role of $v$. In general, the scheme \eqref{Sigma} is obtained from the affine chart $z_{i_0}=1$ of $\mathcal{V}_{a,\nu}$ by adjoining a root of order $d$ of the function $v$.

\subsection{Cyclic covers}
In the next lemma, a normal scheme is said to be klt, or to have canonical singularities, if each of its connected components has this property.

\begin{lemma}\label{lem:cyclic}
Let $X$ be a normal variety that is a local complete intersection, let $\gamma$ be a nonzero regular function on $X$ with divisor $\Gamma$, and for an integer $d\geqslant 1$ let $X_d$ be the closed subscheme of $X\times\mathbb{A}^1$ defined by the equation $w^d=\gamma$.
\begin{enumerate}
\item[(i)] Let $d\geqslant 2$, and suppose that $X_d$ is normal. Then $\Gamma$ is reduced, and $X_d$ is klt if and only if the pair $(X,(1-\frac1d)\Gamma)$ is klt.
\item[(ii)] Suppose that $\Gamma$ is reduced and that $X\setminus\Gamma$ is smooth. Then $X_d$ is normal for every $d\geqslant 1$, and the pair $(X,\Gamma)$ is log canonical if and only if $X_d$ has canonical singularities for every $d\geqslant 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The scheme $X_d$ is a local complete intersection, and the projection $\pi\colon X_d\to X$ is finite, and \'etale over the complement of $\Gamma$.

(i) Let $\Gamma'$ be a prime component of $\Gamma$, of multiplicity $e$. The local ring of $X$ at the generic point of $\Gamma'$ is a discrete valuation ring, in which $\gamma$ has valuation $e$. Since $d\geqslant 2$, the equation $w^d=\gamma$ defines a regular scheme over this ring only if $e=1$. As $X_d$ is normal, it follows that $\Gamma$ is reduced, and that $\pi$ is ramified to order $d$ along the preimage of each component of $\Gamma$. The Hurwitz formula therefore reads
\[
K_{X_d}=\pi^*\bigl(K_X+(1-\tfrac1d)\Gamma\bigr),
\]
and the assertion follows from \cite[Proposition~5.20]{KM1998}.

(ii) The scheme $X_d$ is smooth over the complement of $\Gamma$, and also at the points lying over smooth points of $X$ at which $\Gamma$ is smooth. As $X$ is normal and $\Gamma$ is reduced, the remaining points form a closed subset of codimension at least two. So $X_d$ is normal, by Serre's criterion. By (i), and trivially when $d=1$, the scheme $X_d$ is klt if and only if the pair $(X,(1-\frac1d)\Gamma)$ is klt, and $X_d$ is klt exactly when it has canonical singularities. It remains to show that $(X,\Gamma)$ is log canonical if and only if $(X,(1-\frac1d)\Gamma)$ is klt for every $d$. If $E$ is a divisor over $X$ whose centre lies in $\Gamma$, then
\[
a\bigl(E;X,(1-\tfrac1d)\Gamma\bigr)=a(E;X,\Gamma)+\tfrac1d\operatorname{ord}_E(\Gamma),
\]
and $\operatorname{ord}_E(\Gamma)\geqslant 1$. A divisor whose centre is not contained in $\Gamma$ has centre meeting the smooth variety $X\setminus\Gamma$, and so has log discrepancy at least $1$ for each of these pairs. Both implications follow, the converse on letting $d\to\infty$.
\end{proof}

\begin{lemma}\label{lem:slice}
Let $\nu\in\mathbb{C}^t$ and $d\geqslant 1$, let $(z_0,0)$ be a point of $\widehat{\mathcal{S}}_{a,\nu,d}$ with $z_0\ne 0$, and let $\zeta$ be the point of $\Gamma_a$ determined by $z_0$. Then $\widehat{\mathcal{S}}_{a,\nu,d}$ has canonical singularities at $(z_0,0)$ if and only if the germ $\Sigma_{\zeta,d}$ has canonical singularities.
\end{lemma}

\begin{proof}
Let $\mathcal{S}_1$ be the closed subscheme of $\widehat{\mathcal{S}}_{a,\nu,d}$ defined by $z_{i_0}=1$, whose germ at $(\zeta,0)$ is $\Sigma_{\zeta,d}$. The group $\mathbb{C}^\times$ acts on $\widehat{\mathcal{S}}_{a,\nu,d}$ by the rule $\lambda\cdot(z,w)=(\lambda^dz,\lambda w)$. The action map from $\mathbb{C}^\times\times\mathcal{S}_1$ to $\widehat{\mathcal{S}}_{a,\nu,d}$ is \'etale, and it maps a point of the form $(\lambda_0,(\zeta,0))$ to $(z_0,0)$. The lemma follows, because canonical singularities are preserved and detected by \'etale morphisms and by products with smooth varieties.
\end{proof}

\subsection{The diagonal point}
Let $\xi$ denote the point $[1:\dots:1]$ of $\mathbb{P}^{m-1}$, which lies on $\Gamma_a$ whenever the entries of $a$ have sum zero.

\begin{proposition}\label{prop:diagonal}
Suppose that $k_1=1$ and $t\geqslant 2$. Let $m\geqslant 2t$, let $a\in(\mathbb{C}^\times)^m$ satisfy $a_1+\dots+a_m=0$, and let $\nu\in\mathbb{C}^t$ with $\nu_1\ne 0$. Then, near the point $[\xi:0]$, the scheme $\mathcal{V}_{a,\nu}$ is a normal variety of dimension $m-t$ and a local complete intersection. Its blow-up at $[\xi:0]$ has a unique exceptional prime divisor $E$, and one has
\[
a(E;\mathcal{V}_{a,\nu})=m-1-\tbinom t2\quad\text{and}\quad\operatorname{ord}_E(\Gamma)=t,
\]
where $\Gamma$ denotes the divisor cut out on $\mathcal{V}_{a,\nu}$ by the hyperplane $v=0$.
\end{proposition}

\begin{proof}
Work in the chart $z_m=1$ with the coordinates $v$ and $p_i=z_i-1$ $(1\leqslant i<m)$, and put $P_e=\sum_{i<m}a_ip_i^e$. Since $\sum_ia_i=0$ we have $F_{a,j}(z)=\sum_{e=1}^{k_j}\binom{k_j}{e}P_e$. The equation with $j=1$ reads $P_1=\nu_1v$. So near $[\xi:0]$ the scheme $\mathcal{V}_{a,\nu}$ is isomorphic to the subscheme $\mathcal{W}$ of $\mathbb{A}^{m-1}$ defined by
\[
G_j=\sum_{e=1}^{k_j}\tbinom{k_j}{e}P_e-\nu_j\nu_1^{-k_j}P_1^{k_j}=0\quad(2\leqslant j\leqslant t),
\]
and $\Gamma$ corresponds to the divisor of $P_1$ on $\mathcal{W}$. Let $\mathcal{O}$ be the local ring of $\mathcal{W}$ at the origin, with maximal ideal $\mathfrak{m}$. We use repeatedly that for $1\leqslant\theta\leqslant t-1$ the $\theta\times(t-1)$ matrix with entries $\binom{k_j}{e}$, in which $1\leqslant e\leqslant\theta$ and $2\leqslant j\leqslant t$, has rank $\theta$. Indeed, each of its $\theta\times\theta$ minors is $\prod_e(e!)^{-1}$ times a product of the $k_j$ and a Vandermonde determinant in the distinct integers $k_j$.

\emph{Step 1: one has $P_1\in\mathfrak{m}^t$, and $P_e\in\mathfrak{m}^{e+1}$ for $1\leqslant e\leqslant t-1$.} We show by induction that $P_1\in\mathfrak{m}^\theta$ for $1\leqslant\theta\leqslant t$. This is clear when $\theta=1$. Suppose that $P_1\in\mathfrak{m}^\theta$ with $1\leqslant\theta<t$, and choose numbers $\lambda_j$ $(2\leqslant j\leqslant t)$ with $\sum_j\lambda_jk_j=1$ and with $\sum_j\lambda_j\binom{k_j}{e}=0$ for $2\leqslant e\leqslant\theta$. Since $\sum_j\lambda_jG_j$ vanishes in $\mathcal{O}$, one has
\[
P_1=-\sum_{e>\theta}\Bigl(\sum_j\lambda_j\tbinom{k_j}{e}\Bigr)P_e+\sum_j\lambda_j\nu_j\nu_1^{-k_j}P_1^{k_j}\in\mathfrak{m}^{\theta+1}+\mathfrak{m}^{2\theta}\subseteq\mathfrak{m}^{\theta+1}.
\]
This completes the induction. Similarly, for $2\leqslant e_0\leqslant t-1$, choosing the $\lambda_j$ so that $\sum_j\lambda_j\binom{k_j}{e}$ is $1$ when $e=e_0$ and is $0$ for the other $e$ with $1\leqslant e\leqslant e_0$, we obtain $P_{e_0}\in\mathfrak{m}^{e_0+1}+\mathfrak{m}^{2t}=\mathfrak{m}^{e_0+1}$.

\emph{Step 2: the tangent cone.} By Step~1 the initial ideal of $\mathcal{W}$ at the origin contains the forms $P_e$ with $1\leqslant e\leqslant t-1$, so the tangent cone lies in the cone $\mathcal{C}$ in $\mathbb{A}^{m-1}$ defined by the vanishing of these forms. If their Jacobian matrix has rank less than $t-1$ at a point $p$, then some nonzero polynomial of degree at most $t-2$ vanishes at every $p_i$. The numbers $p_i$ then take at most $t-2$ values, and $p$ lies in a finite union of linear spaces of dimension at most $t-2$. Since $m\geqslant 2t$, it follows that $\mathcal{C}$ is a complete intersection of dimension $m-t$ whose singular locus has codimension at least $m-2t+2\geqslant 2$. So $\mathcal{C}$ is normal, and being a cone it is irreducible. Let $\mathfrak{p}$ be its ideal, which is prime and is generated by the forms $P_e$ with $e\leqslant t-1$. As $\mathcal{W}$ is cut out by $t-1$ equations, one has $\dim\mathcal{W}\geqslant m-t=\dim\mathcal{C}$. So the tangent cone of $\mathcal{W}$ is $\mathcal{C}$, and its ideal, which contains $\mathfrak{p}$ and has radical $\mathfrak{p}$, equals $\mathfrak{p}$. Hence the associated graded ring of $\mathcal{O}$ is the normal domain $\mathbb{C}[p]/\mathfrak{p}$. It follows that $\mathcal{O}$ is a normal domain of dimension $m-t$, by \cite[Chapter~V, \S1, no.~4, Proposition~15]{Bou1989}, and that the exceptional divisor $E$ of the blow-up of $\mathcal{W}$ at the origin, which is the projectivization of $\mathcal{C}$, is irreducible and reduced. Moreover, the valuation $\operatorname{ord}_E$ equals the $\mathfrak{m}$-adic order on $\mathcal{O}$, and the ideal of $\mathcal{W}$ has a standard basis whose initial forms are the forms $P_e$, of degrees $e$ from $1$ to $t-1$. Adjunction for the strict transform in the blow-up of $\mathbb{A}^{m-1}$ gives
\[
a(E;\mathcal{W})=(m-1)-\sum_{e=1}^{t-1}e=m-1-\tbinom t2.
\]

\emph{Step 3: one has $\operatorname{ord}_E(P_1)=t$.} The matrix with entries $\binom{k_j}{e}$, in which $e$ and $j$ both run from $2$ to $t$, is invertible, by the argument used for the minors above. With Step~1, the equations $G_j=0$ therefore show that each of the forms $P_e$ with $2\leqslant e\leqslant t$ lies in $\mathfrak{m}^t$. Modulo $\mathfrak{m}^{t+1}$, these equations become $t-1$ independent linear relations among the classes of the forms $P_e$ with $1\leqslant e\leqslant t$ in $\mathfrak{m}^t/\mathfrak{m}^{t+1}$, and they express each of these classes as a multiple of the class of $P_1$. The class of $P_t$ is nonzero, since $P_t\notin\mathfrak{p}$. Indeed, the coordinates of a general point of the irreducible variety $\mathcal{C}$, which has dimension $m-t\geqslant t$, take at least $t$ distinct values, and near such a point the forms $P_e$ with $1\leqslant e\leqslant t$ define a smooth variety of dimension $m-t-1$. Hence the class of $P_1$ in $\mathfrak{m}^t/\mathfrak{m}^{t+1}$ is nonzero, and $\operatorname{ord}_E(P_1)=t$.
\end{proof}

\begin{proposition}\label{prop:noncan}
Let $\mathbf{k}=(1,2,\dots,t)$ with $t\geqslant 2$, let $a\in(\mathbb{C}^\times)^K$ satisfy $a_1+\dots+a_K=0$, and let $\nu\in\mathbb{C}^t$ with $\nu_1\ne 0$. Let $d$ be an integer with $d\geqslant t$, and let $\xi_0$ denote the point $(1,\dots,1)$, which lies on $\widehat\Gamma_a$.
\begin{enumerate}
\item[(i)] The scheme $\widehat{\mathcal{S}}_{a,\nu,d}$ does not have canonical singularities at the point $(\xi_0,0)$.
\item[(ii)] Let $B$ be a matrix satisfying {\rm (B1)}, with $m=K$, and let $c\in\mathbb{C}^K$. Then the scheme $Y_{c,\nu}$ defined by \eqref{Y} does not have canonical singularities at some point of the hyperplane $w=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:slice}, it suffices to show that the germ $\Sigma_{\xi,d}$ does not have canonical singularities. We take $i_0=K$.

Suppose first that $t=2$, so that $K=3$. In the coordinates $p_i=z_i-1$, the germ $\Sigma_{\xi,d}$ is defined by the equations
\[
a_1p_1+a_2p_2=\nu_1w^d\quad\text{and}\quad 2(a_1p_1+a_2p_2)+a_1p_1^2+a_2p_2^2=\nu_2w^{2d}.
\]
The first equation expresses $p_2$ in terms of $p_1$ and $w$, and the second then becomes the equation of a plane curve germ, which has no terms of degree less than two, because $d\geqslant 2$. So $\Sigma_{\xi,d}$ is a singular curve germ, and it is not normal.

Suppose now that $t\geqslant 3$. Then $K\geqslant 2t$, and Proposition~\ref{prop:diagonal} applies with $m=K$. Let $X$ be an open neighbourhood of $[\xi:0]$ in the chart $z_K=1$ of $\mathcal{V}_{a,\nu}$ which is a normal variety, and let $\gamma$ be the function $v$ on $X$. Then $\Sigma_{\xi,d}$ is a germ of the scheme $X_d$ of Lemma~\ref{lem:cyclic}. Since $K-\binom t2=t$, the divisor $E$ of Proposition~\ref{prop:diagonal} satisfies
\[
a\bigl(E;X,(1-\tfrac1d)\Gamma\bigr)=t-1-(1-\tfrac1d)t=\tfrac td-1,
\]
which is at most $0$, because $d\geqslant t$. So the pair $(X,(1-\frac1d)\Gamma)$ is not klt in any neighbourhood of $[\xi:0]$. If the germ $\Sigma_{\xi,d}$ is not normal, then it does not have canonical singularities. If it is normal, then by Lemma~\ref{lem:cyclic}(i), applied to small neighbourhoods $X$, it is not klt, and again it does not have canonical singularities.

(ii) Note that \eqref{dcond} holds, since $m=K$ and $t\geqslant 2$. By (B1) and Lemma~\ref{lem:FRS}, the morphism $L$ is surjective and flat, so each of its fibres has pure dimension $D-K$, which is positive. For a set $J$ of fewer than $K$ indices, the columns $b_h$ with $h\in J$ are linearly independent, so only finitely many points $u$ with $L(u)=\xi_0$ have all their nonzero coordinates indexed by $J$. Hence there is a point $u_0$ with $L(u_0)=\xi_0$ and with at least $K$ nonzero coordinates. The point $(u_0,0)$ lies on $\widehat{Y}_{c,\nu}$. By the third paragraph of the proof of Proposition~\ref{prop:lift}, near this point the cone $\widehat{Y}_{c,\nu}$ is the preimage of $\widehat{\mathcal{S}}_{a,\nu,d}$ under the morphism $\Psi$ of \eqref{Psi}, which is smooth and maps $(u_0,0)$ to $(\xi_0,0)$. By (i), the cone $\widehat{Y}_{c,\nu}$ does not have canonical singularities at $(u_0,0)$, and so $Y_{c,\nu}$ does not have canonical singularities at the point $[u_0:0]$.
\end{proof}

Proposition~\ref{prop:noncan}(i) gives a second proof that $(\mathrm{LC}_a)$ fails for Vinogradov's system when $m=K$ and the entries of $a$ have sum zero. Indeed, suppose that $(\mathrm{LC}_a)$ holds in the situation of that proposition, let $\mathcal{U}_a$ be as in Lemma~\ref{lem:flatF}, and choose $\nu\in\mathcal{U}_a$ with $\nu_1\ne 0$. By Lemma~\ref{lem:cone}, the scheme $\widehat{\mathcal{S}}_{a,\nu,d}$ then has canonical singularities for every $d\geqslant 1$, which is not the case.

When $t=2$ the failure of $(\mathrm{LC}_a)$ is visible directly. On the plane $a_1z_1+a_2z_2+a_3z_3=0$ the form $a_1z_1^2+a_2z_2^2+a_3z_3^2$ is then equal to $-a_1a_2a_3^{-1}(z_1-z_2)^2$, so $\widehat\Gamma_a$ is a line with multiplicity two. Its log canonical threshold is $\frac32$, which is the bound $t-1/t$ of Proposition~\ref{prop:diagthreshold}. For an example with $t=3$, let $\mathbf{k}=(1,2,3)$ and $a=(1,1,1,-1,-1,-1)$. Then $\Gamma_a$ is a surface in $\mathbb{P}^5$. It is the union of the six planes on which the coordinates $(z_4,z_5,z_6)$ are a permutation of $(z_1,z_2,z_3)$, and all six planes pass through $\xi$. When $\nu_1\ne 0$, the threefold $\mathcal{V}_{a,\nu}$ has an ordinary double point at $[\xi:0]$, the divisor $E$ is its exceptional quadric surface, and $\Gamma$ vanishes to order three along $E$. When $\nu=0$ the equations do not involve $v$, and $\mathcal{V}_{a,0}$ is the union of six linear spaces of dimension three, all of which pass through that point.

\begin{remark}\label{rem:diagonal}
Suppose that $(\mathrm{LC}_a)$ holds, and let $\nu\in\mathcal{U}_a$. Then Lemmas~\ref{lem:cone}, \ref{lem:slice} and \ref{lem:cyclic}(ii) show that the pair $(\mathcal{V}_{a,\nu},\Gamma)$ is log canonical near $\Gamma$, where $\Gamma$ is the section by the hyperplane $v=0$. In the situation of Proposition~\ref{prop:diagonal}, the divisor $E$ has log discrepancy $m-1-\binom{t+1}2$ for this pair. For $m\geqslant K$ this number is negative only when $\mathbf{k}=(1,2,\dots,t)$ and $m=K$. The bound of Proposition~\ref{prop:diagthreshold} exceeds $t-1$ by the quotient of $a(E;\mathcal{V}_{a,\nu})$ by $\operatorname{ord}_E(\Gamma)$. So it is less than $t$ exactly when the log discrepancy of $E$ for the pair $(\mathcal{V}_{a,\nu},\Gamma)$ is negative, and the two computations agree. For Vinogradov's system and $m=K+1$ the log discrepancy is zero, the smallest value compatible with log canonicity, so in this respect Theorem~\ref{thm:LCplus} has nothing to spare. By Lemma~\ref{lem:translation}, the singularity of $\widehat\Gamma_a$ along the diagonal is in that case the product of a line and the vertex of the cone over $\Gamma_{a'}$, which is a complete intersection in $\mathbb{P}^{K-1}$ with trivial dualizing sheaf. It is not a rational singularity; see Remark~\ref{rem:FRSsharp}.
\end{remark}

\begin{remark}\label{rem:congruences}
Jet-flatness can be read off from the number of solutions of congruences. Let $a$ be a vector of $m$ nonzero integers, and suppose that $m\geqslant t$, so that $F_a$ is dominant. For a prime $p$, an integer $h\geqslant 1$ and $\nu\in\mathbb{Z}^t$, let $N_a(p^h;\nu)$ denote the number of solutions $x$ modulo $p^h$ of the congruences $F_{a,j}(x)\equiv\nu_j$ modulo $p^h$ for $1\leqslant j\leqslant t$. Let $0<\sigma\leqslant t$, and suppose that every fibre of $F_a$ has log canonical threshold at least $\sigma$ at each of its points. Then, by \cite[Remark~2.8 and Theorem~4.12]{CGH2023}, there are constants $C$ and $M$ such that
\[
N_a(p^h;\nu)\leqslant Ch^Mp^{h(m-\sigma)}
\]
for every sufficiently large prime $p$, every $h\geqslant 1$ and every $\nu$. The theorem cited also contains a converse, in which bounds of this kind are required over all non-archimedean local fields of large residue characteristic. When $\sigma=t$ the hypothesis is that $F_a$ is jet-flat, and the bound is the expected number $p^{h(m-t)}$ of solutions, up to a power of $h$. For the morphisms $F_a$ the growth is governed by the solutions near the diagonal, and the two cases of Theorem~\ref{thm:LC}(ii) with $m=K$ can be seen in the simplest example. Let $\mathbf{k}=(1,2)$ and let $p$ be an odd prime. An elementary count shows that $N_a(p^h;0)=p^h(1+h(1-p^{-1}))$ when $a=(1,1,-1)$. When $a=(1,1,-2)$ one finds instead that $N_a(p^h;0)=p^{h+\lfloor h/2\rfloor}$. This is the number $p^{h(m-\sigma)}$ with $\sigma=\frac32$ when $h$ is even, and it is smaller by the factor $p^{1/2}$ when $h$ is odd. Here $\frac32$ is the log canonical threshold of the double line.
\end{remark}

\subsection{Clusters, and a geometric proof}\label{ss:clusters}
For Vinogradov's system, the cases of $(\mathrm{LC}_a)$ that hold were deduced in \S\ref{ss:necessary} from Theorem~\ref{thm:LCplus}, whose proof is analytic. In this subsection we establish them geometrically, by induction on the number of equations. For an integer $n\geqslant 1$, a finite nonempty set $S$ and a vector $a\in(\mathbb{C}^\times)^S$, let $\widehat\Gamma^{(n)}_a$ denote the closed subscheme of the affine space $\mathbb{A}^S$ defined by the polynomials $\sum_{i\in S}a_ip_i^e$ with $1\leqslant e\leqslant n$, where the $p_i$ are the coordinates. It is the scheme $\widehat\Gamma_a$ of the system $(1,2,\dots,n)$. We write $\vartheta_n(a)$ for its log canonical threshold at the origin, and we put $\vartheta_0(a)=0$ and $K_n=\frac12n(n+1)$. Since the scheme is stable under dilations, the pair $(\mathbb{A}^S,n\cdot\widehat\Gamma^{(n)}_a)$ is log canonical if and only if $\vartheta_n(a)=n$.

\begin{proposition}\label{prop:induction}
Let $n\geqslant 1$, and let $a\in(\mathbb{C}^\times)^S$ be a vector whose entries have nonzero sum. If $\#S\geqslant K_n$, then $\vartheta_n(a)=n$.
\end{proposition}

By Lemma~\ref{lem:translation}, it follows that $\vartheta_n(a)=n$ also when the entries of $a$ have sum zero and $\#S\geqslant K_n+1$. So Proposition~\ref{prop:induction} contains the sufficiency in Theorem~\ref{thm:LC}(ii). Its proof makes no use of \S\ref{sec:analytic}. It uses the additivity and the semicontinuity of the threshold, which were recalled in \S\ref{ss:pairs}.

\begin{lemma}\label{lem:clusters}
Let $\mathbf{k}=(1,2,\dots,t)$ and $a\in(\mathbb{C}^\times)^m$. Let $y$ be a point of $\widehat\Gamma_a$ whose coordinates take exactly $r$ distinct values $\varrho_1,\dots,\varrho_r$, where $r\leqslant t$. For $1\leqslant l\leqslant r$ put $S_l=\{i:y_i=\varrho_l\}$ and $a^{(l)}=(a_i)_{i\in S_l}$.
\begin{enumerate}
\item[(i)] For each $l$ with $\varrho_l\ne 0$, the entries of $a^{(l)}$ have sum zero.
\item[(ii)] Let $n_1,\dots,n_r$ be nonnegative integers with sum $t$. Then
\[
\mathrm{lct}_y(\mathbb{A}^m,\widehat\Gamma_a)\geqslant\vartheta_{n_1}(a^{(1)})+\dots+\vartheta_{n_r}(a^{(r)}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $A_l$ be the sum of the entries of $a^{(l)}$. Since $y$ lies on $\widehat\Gamma_a$, one has $\sum_lA_l\varrho_l^j=0$ for $1\leqslant j\leqslant t$. The vectors $(\varrho_l,\varrho_l^2,\dots,\varrho_l^t)$ attached to the nonzero values $\varrho_l$ are linearly independent, because these values are distinct and at most $t$ in number. Hence $A_l=0$ whenever $\varrho_l\ne 0$.

(ii) Use the coordinates $p_i=z_i-\varrho_l$ for $i\in S_l$, which are centred at the point $y$, and put $P^{(l)}_e=\sum_{i\in S_l}a_ip_i^e$. Let $\lambda$ be a polynomial in one variable, of degree at most $t$ and without constant term, and let $\lambda_j$ be the coefficient of its term of degree $j$. By Taylor's formula, one has
\[
\sum_{j=1}^t\lambda_jF_{a,j}=\sum_{l=1}^r\sum_{i\in S_l}a_i\lambda(\varrho_l+p_i)=\sum_{l=1}^r\sum_{e=1}^t\frac{\lambda^{(e)}(\varrho_l)}{e!}P^{(l)}_e.
\]
The terms with $e=0$ are absent because they are the numbers $\lambda(\varrho_l)A_l$. These vanish by (i), and because $\lambda$ has no constant term. The derivative of $\lambda$ may be any polynomial of degree less than $t$. The polynomials $\lambda$ form a vector space of dimension $t$. Since $n_1+\dots+n_r=t$, Hermite interpolation shows that the linear map which takes $\lambda$ to the numbers $\lambda^{(e)}(\varrho_l)/e!$ with $1\leqslant e\leqslant n_l$ and $1\leqslant l\leqslant r$ is an isomorphism of this space onto $\mathbb{C}^t$. Choose the polynomials $\lambda$ that correspond to the standard basis of $\mathbb{C}^t$. They give $t$ polynomials $G_{l,e}$, one for each pair $(l,e)$ with $1\leqslant e\leqslant n_l$, such that $G_{l,e}-P^{(l)}_e$ is a linear combination of the polynomials $P^{(l')}_{e'}$ with $e'>n_{l'}$. The polynomials $G_{l,e}$ are obtained from the polynomials $F_{a,j}$ by an invertible matrix, and so they generate the ideal of $\widehat\Gamma_a$.

Put $q=(2n_1+1)\cdots(2n_r+1)$, and give each coordinate $p_i$ with $i\in S_l$ the weight $\mu_l=q/(2n_l+1)$, which is an integer. Then $n_l\mu_l<\frac12q<(n_{l'}+1)\mu_{l'}$ for all $l$ and $l'$. So the weighted degree of each of the polynomials $P^{(l')}_{e'}$ with $e'>n_{l'}$ exceeds that of $P^{(l)}_e$, which is $e\mu_l$, whenever $e\leqslant n_l$. For $\tau\in\mathbb{C}^\times$ let $\psi_\tau$ be the linear map that multiplies each coordinate $p_i$ with $i\in S_l$ by $\tau^{\mu_l}$. Then $\tau^{-e\mu_l}G_{l,e}\circ\psi_\tau$ is a polynomial in $p$ and $\tau$. It vanishes at $p=0$, and it reduces to $P^{(l)}_e$ when $\tau=0$. For $\tau\ne 0$ these $t$ polynomials generate the ideal of $\psi_\tau^{-1}(\widehat\Gamma_a)$, whose threshold at the origin is the threshold of $\widehat\Gamma_a$ at $y$. For $\tau=0$ they generate the sum of the ideals of the schemes $\widehat\Gamma^{(n_l)}_{a^{(l)}}$ with $n_l\geqslant 1$, which involve disjoint sets of variables. The assertion follows from the semicontinuity and the additivity of the threshold. The variables of the sets $S_l$ with $n_l=0$ play no part.
\end{proof}

\begin{lemma}\label{lem:count}
Let $t\geqslant 3$ and $2\leqslant r<t$, and let $s_1,\dots,s_r$ be positive integers with $s_1+\dots+s_r\geqslant K_t$ and with $s_l\geqslant 2$ for $l\geqslant 2$. Then there are positive integers $n_1,\dots,n_r$ with sum $t$ such that $s_1\geqslant K_{n_1}$ and such that, for each $l\geqslant 2$, either $n_l=1$ or $s_l\geqslant K_{n_l}+1$.
\end{lemma}

\begin{proof}
Let $n_1$ be the largest integer with $K_{n_1}\leqslant s_1$. For $l\geqslant 2$ let $n_l$ be the largest integer with $K_{n_l}+1\leqslant s_l$ if $s_l\geqslant 4$, and let $n_l=1$ otherwise. These numbers are positive, and they satisfy
\[
s_1\leqslant K_{n_1+1}-1\quad\text{and}\quad s_l\leqslant K_{n_l+1}\quad(2\leqslant l\leqslant r).
\]
For positive integers $x$ and $y$ one has $K_{x+1}+K_{y+1}\leqslant K_{x+y}+3$, because the difference between the two sides is $(x-1)(y-1)$. Applying this inequality $r-1$ times, we obtain
\[
K_t\leqslant s_1+\dots+s_r\leqslant K_{n-r+2}+3r-4,\quad\text{where}\quad n=n_1+\dots+n_r.
\]
Suppose that $n\leqslant t-1$. Then the right side is at most $K_{t-r+1}+3r-4$. This number does not increase with $r$ in the range $2\leqslant r\leqslant t-1$, since it changes by $r+2-t$ when $r$ is replaced by $r+1$. For $r=2$ it is $K_t-t+2$, which is less than $K_t$ because $t\geqslant 3$. This is a contradiction, and so $n\geqslant t$. The conditions imposed on the numbers $n_l$ persist when these numbers are decreased, as long as they remain positive. Since $r\leqslant t\leqslant n$, we may decrease them in this way until their sum is $t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:induction}]
We argue by induction on $n$. When $n=1$ the scheme is a hyperplane, and its threshold is $1$. When $n=2$ the assertion is Lemma~\ref{lem:conic}. Let $t\geqslant 3$, and suppose that the proposition holds for every $n<t$. By Lemma~\ref{lem:translation}, for $2\leqslant n<t$ one then has $\vartheta_n(a)=n$ also when the entries of $a$ have sum zero and $\#S\geqslant K_n+1$. Moreover $\vartheta_1(a)=1$ for every vector $a$.

Now let $\mathbf{k}=(1,2,\dots,t)$, so that $K=K_t$, let $m\geqslant K$, and let $a\in(\mathbb{C}^\times)^m$ be a vector whose entries have a nonzero sum $A$. We have to show that $(\mathrm{LC}_a)$ holds. Let $y$ be a point of $\widehat\Gamma_a$ other than the origin. If its coordinates take at least $t$ distinct values, then the Jacobian matrix of $F_a$ has rank $t$ at $y$. So $\widehat\Gamma_a$ is smooth of codimension $t$ there, and its threshold at $y$ is $t$. Suppose that they take $r$ distinct values, where $r<t$, and let $S_l$ and $a^{(l)}$ be as in Lemma~\ref{lem:clusters}. By part (i) of that lemma, the entries of $a^{(l)}$ have sum zero whenever $\varrho_l\ne 0$. Since $A\ne 0$, one of the values is $0$, say $\varrho_1$, and the entries of $a^{(1)}$ have sum $A$. Since $y$ is not the origin, one has $r\geqslant 2$, and for $l\geqslant 2$ the set $S_l$ has at least two elements. Let $n_1,\dots,n_r$ be the integers supplied by Lemma~\ref{lem:count} for the numbers $s_l=\#S_l$. They are less than $t$, and by the first paragraph one has $\vartheta_{n_l}(a^{(l)})=n_l$ for every $l$. By Lemma~\ref{lem:clusters}(ii), the threshold of $\widehat\Gamma_a$ at $y$ is therefore at least $t$. Thus the pair $(\mathbb{A}^m,t\cdot\widehat\Gamma_a)$ is log canonical outside the origin.

It remains to deal with the origin. By Lemma~\ref{lem:reducedCI}, the scheme $\widehat\Gamma_a$ is, outside the origin, a reduced complete intersection of codimension $t$. Each of its components has dimension at least $m-t$, which is positive, so none of them is the origin. Hence $\widehat\Gamma_a$ is a complete intersection of codimension $t$ in $\mathbb{A}^m$. It is reduced, because a complete intersection has no embedded components. At each of its singular points other than the origin, the coordinates take fewer than $t$ distinct values, one of which is $0$. So its singular locus has dimension at most $t-2$. Now $m-t-(t-2)\geqslant K-2t+2$, and this is at least $2$ because $t\geqslant 3$. So $\widehat\Gamma_a$ is normal, by Serre's criterion, and being a cone it is irreducible. By Theorem~\ref{thm:EM}(ii), applied on the complement of the origin, the variety $\widehat\Gamma_a$ has log canonical singularities outside the origin. The projection from the complement of the origin in $\widehat\Gamma_a$ to $\Gamma_a$ is smooth. So $\Gamma_a$ is a normal complete intersection in $\mathbb{P}^{m-1}$ with log canonical singularities. Its dimension $m-1-t$ is positive, and its dualizing sheaf is $\mathcal{O}(K-m)$. Since $\widehat\Gamma_a$ is normal, it is the cone over $\Gamma_a$ with respect to $\mathcal{O}(1)$ in the sense of \cite[Chapter~3]{Kol2013}. Since $K-m\leqslant 0$, this cone has log canonical singularities \cite[Lemma~3.1]{Kol2013}. Hence $(\mathrm{LC}_a)$ holds, as was noted after Definition~\ref{def:LC}.
\end{proof}

By Lemma~\ref{lem:flatF}, the other assertions of Theorem~\ref{thm:LCplus} follow from $(\mathrm{LC}_a)$. So Proposition~\ref{prop:induction} and Lemma~\ref{lem:translation} give a proof of Theorem~\ref{thm:LCplus} for Vinogradov's system that does not depend on \S\ref{sec:analytic}. For systems other than Vinogradov's, the powers $x^{k_j}$ do not span a space of polynomials with the interpolation property used in Lemma~\ref{lem:clusters}. For such systems with $t\geqslant 3$ we do not know a geometric proof of Theorem~\ref{thm:LCplus}.

\section{Pairs of equations}\label{sec:pairs}

In this section we give a geometric proof of the following special case of $(\mathrm{LC}_a)$. It makes no use of \S\ref{sec:analytic}.

\begin{theorem}\label{thm:pairs}
Let $t=2$ and $a\in(\mathbb{C}^\times)^K$, and when $\mathbf{k}=(1,2)$ suppose that $a_1+a_2+a_3\ne 0$. Then $(\mathrm{LC}_a)$ holds.
\end{theorem}

For $\mathbf{k}\ne(1,2)$ this is contained in Theorem~\ref{thm:LCplus}, and for $\mathbf{k}=(1,2)$ it is the case $m=3$ of Lemma~\ref{lem:conic}. Together with Theorem~\ref{thm:general}, in which one takes $m=K$, Theorem~\ref{thm:pairs} yields the conclusions of Theorems~\ref{thm:main} and \ref{thm:coeff} for pairs of equations independently of \S\ref{sec:analytic}. With the arguments of \S\ref{sec:thin}, it yields those of Theorems~\ref{thm:sets} and \ref{thm:weights} in the same way. Indeed, when $\mathbf{k}\ne(1,2)$ the condition holds for every block of $K$ variables. When $\mathbf{k}=(1,2)$ any four nonzero numbers include three whose sum is not zero, as in the proof of Lemma~\ref{lem:usable}. So every set of four indices contains a block of three to which Theorem~\ref{thm:pairs} applies. By Lemma~\ref{lem:flatF}, in the situation of Theorem~\ref{thm:pairs} the morphism $F_a$ also has the other properties asserted in Theorem~\ref{thm:LCplus}.

Throughout this section we suppose that $t=2$ and that $a$ is as in Theorem~\ref{thm:pairs}, we take $m=K$, and we write $g=k_2-k_1$. Let $\mathcal{F}$ be the hypersurface in $\mathbb{P}^{K-1}$ defined by $F_{a,1}=0$. It is smooth and irreducible, and it is a hyperplane when $k_1=1$. The scheme $\Gamma_a$ is the divisor cut out on $\mathcal{F}$ by the form $F_{a,2}$.

\begin{lemma}\label{lem:singpts}
The scheme $\Gamma_a$ is a reduced complete intersection of codimension two in $\mathbb{P}^{K-1}$, and it has only finitely many singular points. Let $\zeta$ be a point of $\Gamma_a$, and put $S=\{i:\zeta_i\ne 0\}$. Then $\zeta$ is a singular point if and only if the numbers $\zeta_i^g$ with $i\in S$ are all equal and, in case $k_1=1$, one has $S=\{1,\dots,K\}$. For a singular point one has $|S|\geqslant 2$. When $K=3$ there are no singular points.
\end{lemma}

\begin{proof}
A point $\zeta$ of $\Gamma_a$ is singular exactly when the $2\times K$ matrix with columns
\[
(k_1a_i\zeta_i^{k_1-1},k_2a_i\zeta_i^{k_2-1})\quad(1\leqslant i\leqslant K)
\]
has rank at most one. A column with $\zeta_i\ne 0$ is a nonzero multiple of $(k_1,k_2\zeta_i^g)$. A column with $\zeta_i=0$ vanishes if $k_1\geqslant 2$, and equals $(a_i,0)$ if $k_1=1$, in which case it is proportional to none of the columns with index in $S$. This gives the description of the singular points. One has $|S|\geqslant 2$ for every point of $\Gamma_a$, because $\sum_{i\in S}a_i\zeta_i^{k_1}=0$. Up to scaling, only finitely many points satisfy the conditions. When $K=3$ we have $\mathbf{k}=(1,2)$ and $g=1$, so a singular point would be $[1:1:1]$, which does not lie on $\Gamma_a$ because $a_1+a_2+a_3\ne 0$.

The form $F_{a,2}$ is not divisible by $F_{a,1}$, for otherwise the matrix above would have rank at most one at every point of $\mathcal{F}$. Hence $\Gamma_a$ is a complete intersection of codimension two. It is smooth outside a finite set, and therefore reduced when $K\geqslant 4$. When $K=3$ it is smooth.
\end{proof}

\begin{lemma}\label{lem:localform}
Let $\zeta$ be a singular point of $\Gamma_a$, with $S$ as in Lemma~\ref{lem:singpts}. Then there are local coordinates on $\mathcal{F}$ centred at $\zeta$, consisting of a vector $y\in\mathbb{C}^{|S|-2}$ and a vector $x=(x_i)_{i\notin S}$, in which the divisor $\Gamma_a$ has a local equation of the form
\[
G(y,x)=\mathcal{Q}(y)+\sum_{i\notin S}a_ix_i^{k_1}+G_1(y,x).
\]
Here $\mathcal{Q}$ is a nondegenerate quadratic form, and $G_1$ has weighted order greater than $1$ when each coordinate of $y$ is given the weight $\frac12$ and each $x_i$ the weight $\frac1{k_1}$.
\end{lemma}

\begin{proof}
Normalize $\zeta_{i_0}=1$ for some $i_0\in S$. By Lemma~\ref{lem:singpts}, one then has $\zeta_i^g=1$ for every $i\in S$. In the chart $z_{i_0}=1$ use the coordinates defined by $z_i=\zeta_i(1+p_i)$ for $i\in S\setminus\{i_0\}$ and $z_i=x_i$ for $i\notin S$, and put $p_{i_0}=0$. Put $b_i=a_i\zeta_i^{k_1}$ for $i\in S$, so that $\sum_{i\in S}b_i=0$ and $a_i\zeta_i^{k_2}=b_i$, and let
\[
B_e=\sum_{i\in S}b_ip_i^e\quad\text{and}\quad A_k=\sum_{i\notin S}a_ix_i^k.
\]
Then
\[
F_{a,1}=\sum_{e\geqslant 1}\tbinom{k_1}{e}B_e+A_{k_1}\quad\text{and}\quad F_{a,2}=\sum_{e\geqslant 1}\tbinom{k_2}{e}B_e+A_{k_2}.
\]
The linear form $B_1$ is nonzero, since $|S|\geqslant 2$. Fix $i_1\in S\setminus\{i_0\}$. On $\mathcal{F}$ we may solve the equation $F_{a,1}=0$ for $p_{i_1}$, and we use as coordinates the vector $y$ of the $p_i$ with $i\in S\setminus\{i_0,i_1\}$, together with $x$. In terms of the weights in the statement, the function $p_{i_1}$ is then a linear form in $y$ plus terms of weighted order at least $1$. Now subtract $k_1$ times $F_{a,2}$ from $k_2$ times $F_{a,1}$, and use the identity $k_2\binom{k_1}{2}-k_1\binom{k_2}{2}=-\frac12k_1k_2g$. We find that $\Gamma_a$ is defined on $\mathcal{F}$ by an equation of the form
\[
-\tfrac12k_1k_2g\,B_2+k_2A_{k_1}+(\text{terms of weighted order}>1)=0.
\]
Indeed, the terms $B_e$ with $e\geqslant 3$ have weighted order at least $\frac32$, while $A_{k_2}$ has weighted order $k_2/k_1$. On $\mathcal{F}$, the function $B_2$ equals $\mathcal{Q}_0(y)$ plus terms of weighted order greater than $1$, where $\mathcal{Q}_0$ is the restriction of the quadratic form $\sum_{i\in S\setminus\{i_0\}}b_ip_i^2$ to the hyperplane $\sum_{i\in S\setminus\{i_0\}}b_ip_i=0$. This hyperplane is the orthogonal complement of $(1,\dots,1)$ for that form, whose value at $(1,\dots,1)$ is $-b_{i_0}$, and this is not zero. So $\mathcal{Q}_0$ is nondegenerate, of rank $|S|-2$. Dividing by $k_2$ gives the stated form, with $\mathcal{Q}=-\frac12k_1g\,\mathcal{Q}_0$.
\end{proof}

\begin{lemma}\label{lem:BP}
Let $G=G_0+G_1$ be a convergent power series in $r$ variables that vanishes at the origin. Suppose that $G_0$ is a polynomial, weighted homogeneous of degree $1$ for positive rational weights $\mu_i$ $(1\leqslant i\leqslant r)$, with no critical point other than the origin, and that $G_1$ has weighted order greater than $1$. If $\mu_1+\dots+\mu_r>1$, then the hypersurface germ defined by $G$ at the origin has canonical singularities.
\end{lemma}

\begin{proof}
This is standard \cite[\S4]{Rei1987}, and we sketch the argument. Let $n_i$ be the coprime positive integers proportional to the weights $\mu_i$, and let $\delta$ be the corresponding degree of $G_0$. Let $\pi$ be the weighted blow-up of the origin with weights $n_i$, and let $E$ be its exceptional divisor, a weighted projective space. The relative canonical divisor of $\pi$ is $(\sum_in_i-1)E$, and the strict transform $\widetilde X$ of the hypersurface $X$ defined by $G$ is $\pi^*X-\delta E$. Its intersection with $E$ is the hypersurface defined by $G_0$, which is quasi-smooth. So $\widetilde X$ has only cyclic quotient singularities near $E$, and these are klt. By adjunction, one has
\[
K_{\widetilde X}=\pi^*K_X+\Bigl(\sum_in_i-1-\delta\Bigr)E|_{\widetilde X},
\]
and the coefficient here is nonnegative, because $\sum_i\mu_i>1$. Since $X$ has at most an isolated singularity at the origin, it follows that $X$ is klt, and hence that it has canonical singularities. Alternatively, one may use the minimal exponent of the germ. When the germ is singular this exponent is $\mu_1+\dots+\mu_r$, as is recalled in \cite[\S1.6]{JKSY2022}, and a hypersurface germ has rational singularities exactly when its minimal exponent exceeds $1$, by \cite[Theorem~0.4]{Sai1993}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
By Lemma~\ref{lem:singpts}, the cone $\widehat\Gamma_a$ is a reduced complete intersection of codimension two in $\mathbb{A}^K$. Let $\widehat{\mathcal{F}}$ be the affine cone over $\mathcal{F}$, which is a normal hypersurface in $\mathbb{A}^K$. We show first that the pair $(\mathcal{F},\Gamma_a)$ is log canonical, then that the pair $(\widehat{\mathcal{F}},\widehat\Gamma_a)$ is, and finally that the pair $(\mathbb{A}^K,2\cdot\widehat\Gamma_a)$ is.

Let $\zeta$ be a singular point of $\Gamma_a$, and let $G$ be as in Lemma~\ref{lem:localform}. Let $X$ be an open neighbourhood of $\zeta$ in $\mathcal{F}$ that contains no other singular point of $\Gamma_a$, and on which $\Gamma_a$ is the divisor of a regular function $\gamma$. For $d\geqslant 1$ let $X_d$ be as in Lemma~\ref{lem:cyclic}. This scheme is smooth away from the point $(\zeta,0)$. Since $\gamma$ is the product of $G$ and a unit, and a unit has a root of order $d$, the germ of $X_d$ at $(\zeta,0)$ is analytically isomorphic to the hypersurface germ defined by the equation $w^d=G(y,x)$. Lemma~\ref{lem:BP} applies to this equation, with the weight $\frac1d$ for $w$. Indeed, the polynomial $\mathcal{Q}(y)+\sum_{i\notin S}a_ix_i^{k_1}-w^d$ has no critical point other than the origin, and the weights have the sum
\[
\frac{|S|-2}{2}+\frac{K-|S|}{k_1}+\frac1d.
\]
If $k_1=1$, then $|S|=K$ and $K\geqslant 4$, so this sum exceeds $1$. If $k_1\geqslant 2$, then $\frac12\geqslant\frac1{k_1}$, so the sum exceeds $(K-2)/k_1$, and $K-2>k_1$ because $k_2\geqslant 3$. So the germ has canonical singularities. This property can be tested on analytic germs, so $X_d$ has canonical singularities for every $d\geqslant 1$, and Lemma~\ref{lem:cyclic}(ii) shows that the pair $(\mathcal{F},\Gamma_a)$ is log canonical near $\zeta$. At the other points of $\Gamma_a$ this is clear, because $\Gamma_a$ is smooth there.

The cone $\widehat{\mathcal{F}}$ is the affine cone over the smooth variety $\mathcal{F}$ with respect to $\mathcal{O}_{\mathcal{F}}(1)$, and $\widehat\Gamma_a$ is the cone over the divisor $\Gamma_a$. Here we use that the smooth hypersurface $\mathcal{F}$, whose dimension $K-2$ is positive, is projectively normal, so that $\widehat{\mathcal{F}}$ is the cone considered in \cite[Chapter~3]{Kol2013}. By adjunction, the divisor $K_{\mathcal{F}}+\Gamma_a$ belongs to the class $\mathcal{O}_{\mathcal{F}}(k_1+k_2-K)$, which is trivial. By \cite[Lemma~3.1]{Kol2013}, the pair $(\widehat{\mathcal{F}},\widehat\Gamma_a)$ is therefore log canonical.

Finally, let $W$ be the closed set underlying $\widehat\Gamma_a$. Theorem~\ref{thm:EM}(ii), applied to the hypersurface $\widehat{\mathcal{F}}$ in $\mathbb{A}^K$, gives
\[
\mathrm{mld}(W;\widehat{\mathcal{F}},\widehat\Gamma_a)=\mathrm{mld}(W;\mathbb{A}^K,\widehat\Gamma_a+\widehat{\mathcal{F}}).
\]
The ideal of $\widehat\Gamma_a$ contains that of $\widehat{\mathcal{F}}$, so $\operatorname{ord}_E(\widehat\Gamma_a)\leqslant\operatorname{ord}_E(\widehat{\mathcal{F}})$ for every divisor $E$ over $\mathbb{A}^K$. Hence
\[
\mathrm{mld}(W;\mathbb{A}^K,2\cdot\widehat\Gamma_a)\geqslant\mathrm{mld}(W;\mathbb{A}^K,\widehat\Gamma_a+\widehat{\mathcal{F}})\geqslant 0.
\]
A divisor over $\mathbb{A}^K$ whose centre is not contained in $W$ has log discrepancy at least $1$ for the pair $(\mathbb{A}^K,2\cdot\widehat\Gamma_a)$. So this pair is log canonical, and $(\mathrm{LC}_a)$ holds.
\end{proof}

For example, when $\mathbf{k}=(1,3)$ and $a=(1,1,-1,-1)$, the curve $\Gamma_a$ consists of the three lines
\[
\{z_1+z_2=0=z_3+z_4\},\quad\{z_1=z_3\ \text{and}\ z_2=z_4\}\quad\text{and}\quad\{z_1=z_4\ \text{and}\ z_2=z_3\},
\]
by the identity $u^3+v^3=(u+v)^3-3uv(u+v)$. The three vertices of this triangle are its singular points. They are nodes, and the corresponding hypersurface germs $w^d=G$ are surface singularities of type $A_{d-1}$.

\section{Number fields}\label{sec:nf}

In this section we extend Theorems~\ref{thm:coeff} and \ref{thm:general} and the first assertion of Theorem~\ref{thm:main} to number fields, in the manner of the companion paper \cite{DW2026nf} to \cite{DW2026}, and likewise Theorems~\ref{thm:sets} and \ref{thm:weights}. The hypothesis remains weak Bombieri--Lang over $\mathbb{Q}$.

\subsection{Statements}
Let $\mathbb{F}$ be a number field with a fixed embedding in $\mathbb{C}$, and let $\mathcal{O}$ be its ring of integers. For $x\in\mathbb{F}$ let $\|x\|_\infty$ denote the largest of the absolute values of the conjugates of $x$, and for $P\geqslant 1$ put
\[
\mathcal{B}(P)=\{x\in\mathcal{O}:\|x\|_\infty\leqslant P\}\quad\text{and}\quad X=P^{[\mathbb{F}:\mathbb{Q}]}.
\]
Then $\#\mathcal{B}(P)\asymp X$, with implied constants depending on $\mathbb{F}$. When $\mathbb{F}=\mathbb{Q}$ one has $X=P$, and $\mathcal{B}(P)$ is the set of integers in $[-P,P]$. For $m\geqslant 1$ and $a\in(\mathbb{F}^\times)^m$, we say that $(\mathrm{LC}_a)$ holds if it holds for the image of $a$ in $(\mathbb{C}^\times)^m$. Since the scheme $\widehat\Gamma_a$ is defined over $\mathbb{F}$, and the property in Definition~\ref{def:LC} is preserved by the automorphisms of the field $\mathbb{C}$, this does not depend on the choice of the embedding.

\begin{theorem}\label{thm:nf}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $a\in(\mathbb{F}^\times)^{2K}$, and let $d$ be an integer with $d\geqslant 2$. Then the estimate
\begin{equation}\label{nfcount}
\#\Bigl\{z\in\mathcal{B}(P)^{2K}:\ \sum_{i=1}^{2K}a_iz_i^{k_j}=\nu_j\ (1\leqslant j\leqslant t)\Bigr\}\ll_{\mathbb{F},a,\mathbf{k},d}X^{K+2/d}
\end{equation}
holds uniformly for $\nu\in\mathbb{F}^t$ and $P\geqslant 1$ in each of the following two cases.
\begin{enumerate}
\item[(i)] One has $d\geqslant 3$.
\item[(ii)] One has $K\geqslant 2$, and there is an integer $m\in\{K,K+1\}$, with $t\geqslant 2$ in case $m=K+1$, for which the inequality \eqref{dcond} holds and for which every set of $K+1$ indices in $\{1,\dots,2K\}$ contains a set $J$ of $m$ indices such that $(\mathrm{LC}_{a_J})$ holds.
\end{enumerate}
\end{theorem}

Case (i) is the analogue of Theorem~\ref{thm:coeff}, and case (ii) is that of Theorem~\ref{thm:general} and Remark~\ref{rem:d2}. When $d=2$ and $t\geqslant 2$, the inequality \eqref{dcond} holds for $m=K$, and by Lemma~\ref{lem:usable} every vector $a$ then satisfies the condition in case (ii). So the estimate \eqref{nfcount} holds with $d=2$ for every system with $t\geqslant 2$. For pairs of equations it holds independently of \S\ref{sec:analytic}, by Theorem~\ref{thm:pairs} and the remarks that follow it.

We turn to mean values. Let $\mathbb{F}_\infty$ denote the real vector space $\mathbb{F}\otimes_{\mathbb{Q}}\mathbb{R}$, and let $\mathrm{Tr}\colon\mathbb{F}_\infty\to\mathbb{R}$ be the trace. Let $\mathbb{T}$ be the quotient of $\mathbb{F}_\infty$ by the lattice dual to $\mathcal{O}$ with respect to the trace form, which is the inverse different of $\mathbb{F}$, and equip $\mathbb{T}$ with its Haar probability measure. For a real number $s\geqslant 1$ put
\[
J_{s,\mathbf{k}}(P;\mathbb{F})=\int_{\mathbb{T}^t}\Bigl|\sum_{x\in\mathcal{B}(P)}e\bigl(\mathrm{Tr}(\alpha_1x^{k_1}+\dots+\alpha_tx^{k_t})\bigr)\Bigr|^{2s}\,\mathrm{d}\boldsymbol{\alpha}.
\]
When $s$ is an integer this is, by orthogonality, the number of solutions of the system \eqref{system} with $x_i\in\mathcal{B}(P)$ for $1\leqslant i\leqslant 2s$. The solutions with $x_{s+i}=x_i$ for every $i$ already number $\#\mathcal{B}(P)^s$. Moreover, the sum of the $k_j$-th powers of $s$ elements of $\mathcal{B}(P)$ lies in $\mathcal{B}(sP^{k_j})$, a set with $O(X^{k_j})$ elements. As in \S\ref{s:intro}, it follows that $J_{s,\mathbf{k}}(P;\mathbb{F})\gg X^s+X^{2s-K}$ when $s$ is an integer. The same lower bound holds for every real number $s\geqslant 1$. Indeed, the norm of the exponential sum in $L^{2s}(\mathbb{T}^t)$ is at least its norm in $L^2(\mathbb{T}^t)$, and the square of the latter is at least $\#\mathcal{B}(P)$. Moreover, the sum has absolute value $\gg X$ on a neighbourhood of the origin of $\mathbb{T}^t$ whose measure is $\gg X^{-K}$. So, in terms of the number $X$, the main conjecture \eqref{MC} has the same shape over $\mathbb{F}$ as over $\mathbb{Q}$.

\begin{theorem}\label{thm:nfmean}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d$ be an integer with $d\geqslant 3$. Then one has
\[
J_{K,\mathbf{k}}(P;\mathbb{F})\ll_{\mathbb{F},\mathbf{k},d}X^{K+2/d}.
\]
Consequently, for every real number $s\geqslant 1$ and every $\varepsilon>0$, one has
\[
J_{s,\mathbf{k}}(P;\mathbb{F})\ll_{\mathbb{F},\mathbf{k},s,\varepsilon}X^{s+\varepsilon}+X^{2s-K+\varepsilon}.
\]
\end{theorem}

When $\mathbb{F}=\mathbb{Q}$, Theorems~\ref{thm:nf} and \ref{thm:nfmean} contain Theorems~\ref{thm:coeff} and \ref{thm:general} and the first assertion of Theorem~\ref{thm:main}. As there, the implied constants are ineffective. The second estimate of Theorem~\ref{thm:nfmean} is weaker than \eqref{MCsharp} by the factor $X^\varepsilon$ in its second term. We have not examined whether the circle method argument of \S\ref{ss:circle} extends to number fields. On the unconditional side, we note that the methods of \cite{Woo2019} are applicable in number fields, as is indicated there.

Theorems~\ref{thm:sets} and \ref{thm:weights} extend in the same way. For a family $\mathfrak{w}=(\mathfrak{w}_x)$ of complex numbers indexed by the elements $x$ of $\mathcal{B}(P)$, and for $\boldsymbol{\alpha}\in\mathbb{T}^t$, put
\[
f(\boldsymbol{\alpha};\mathfrak{w})=\sum_{x\in\mathcal{B}(P)}\mathfrak{w}_x\,e\bigl(\mathrm{Tr}(\alpha_1x^{k_1}+\dots+\alpha_tx^{k_t})\bigr).
\]

\begin{theorem}\label{thm:nfweights}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d$ be an integer with $d\geqslant 3$. Let $a\in(\mathbb{F}^\times)^{2K}$ and $P\geqslant 1$. Then for every subset $\mathcal{A}$ of $\mathcal{B}(P)$ and every $\nu\in\mathbb{F}^t$, the number of solutions $z\in\mathcal{A}^{2K}$ of the equations $\sum_ia_iz_i^{k_j}=\nu_j$ $(1\leqslant j\leqslant t)$ is $O(X^{2/d}(\#\mathcal{A})^K)$, with an implied constant that depends only on $\mathbb{F}$, on $a$, on $\mathbf{k}$ and on $d$. Moreover, for every family $\mathfrak{w}$ as above, one has
\[
\int_{\mathbb{T}^t}|f(\boldsymbol{\alpha};\mathfrak{w})|^{2K}\,\mathrm{d}\boldsymbol{\alpha}\ll_{\mathbb{F},\mathbf{k},d}X^{2/d}\Bigl(\sum_{x\in\mathcal{B}(P)}|\mathfrak{w}_x|^2\Bigr)^K.
\]
\end{theorem}

The first assertion is the analogue of Theorem~\ref{thm:thin}. When $\nu=0$ and the vector $a$ has $K$ entries equal to $1$ and $K$ entries equal to $-1$, it is the analogue of Theorem~\ref{thm:sets}. As in Theorem~\ref{thm:weights}, the corresponding estimate for the moments of order $2s$ follows for every real number $s\geqslant 1$, with the factor $X^\varepsilon(1+X^{s-K})$.

\subsection{Proofs}
Theorems~\ref{thm:LCplus}, \ref{thm:LC} and \ref{thm:pairs} concern varieties over $\mathbb{C}$, and need no extension. The same is true of the results of \S\S\ref{sec:prelim} and \ref{sec:lift}, which apply to a vector $a\in(\mathbb{F}^\times)^m$ through the fixed embedding. Let $m$ and $d$ be as in \S\ref{sec:lift}, and suppose that $(\mathrm{LC}_a)$ holds. In Lemma~\ref{lem:flatF}, the set $\mathcal{U}_a$ may be taken to be defined over $\mathbb{F}$. The conditions (B1) and (B2) hold for all matrices outside a proper Zariski closed set, so they hold for some matrix $B$ whose entries are rational integers. We fix such a matrix. The proof of Proposition~\ref{prop:lift} then applies with $\mathbb{F}$ in place of $\mathbb{Q}$. It provides a dense open subset $\mathcal{U}$ of $\mathbb{A}^{m+t}$, defined over $\mathbb{F}$, such that for every $(c,\nu)\in\mathcal{U}(\mathbb{C})$ the scheme $Y_{c,\nu}$ is an integral variety of positive dimension and of general type.

The uniform form of weak Bombieri--Lang is available over $\mathbb{F}$, by Proposition~\ref{prop:uniform} and the following lemma. The lemma is \cite[Lemma~2.1]{DW2026nf}, and we include its short proof.

\begin{lemma}\label{lem:descent}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Then weak Bombieri--Lang holds over the number field $\mathbb{F}$.
\end{lemma}

\begin{proof}
We use the Lang map of Abramovich \cite[Theorem~1.1]{Abr1997a}. Let $C$ be a geometrically integral variety over $\mathbb{Q}$. Then there is a dominant rational map from $C$ to a variety $C'$ over $\mathbb{Q}$, which is either a point or of general type, with the following property. Each dominant rational map from $C_{\mathbb{F}}$ to a variety of general type over $\mathbb{F}$ factors through the induced map from $C_{\mathbb{F}}$ to $C'_{\mathbb{F}}$.

Let $V$ be a smooth projective geometrically integral variety over $\mathbb{F}$, of positive dimension and with big canonical bundle. Suppose that $V(\mathbb{F})$ is Zariski dense in $V$. Let $R$ be the Weil restriction of $V$ to $\mathbb{Q}$, which exists because $V$ is projective \cite[\S7.6]{BLR1990}. It is a scheme of finite type over $\mathbb{Q}$, and there is a morphism from $R_{\mathbb{F}}$ to $V$ that induces a bijection from $R(\mathbb{Q})$ to $V(\mathbb{F})$. Let $C$ be an irreducible component of the Zariski closure of $R(\mathbb{Q})$ in $R$. Its rational points are dense in it. Each of them lies on every geometric component of $C$, because these components are permuted transitively by the Galois group. So there is only one geometric component, and $C$ is geometrically integral. Since $V(\mathbb{F})$ is dense in $V$, we may choose $C$ so that the morphism from $C_{\mathbb{F}}$ to $V$ is dominant. By the property of the Lang map, this morphism factors through a dominant rational map from $C'_{\mathbb{F}}$ to $V$, and so $\dim C'\geqslant\dim V>0$. The image of $C(\mathbb{Q})$ is dense in $C'$. Hence a smooth projective model of $C'$ is a geometrically integral variety over $\mathbb{Q}$, of positive dimension and with big canonical bundle, whose rational points are Zariski dense. This contradicts weak Bombieri--Lang over $\mathbb{Q}$.
\end{proof}

\begin{lemma}\label{lem:nfblock}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $m$ and $d$ be as in \S\ref{sec:lift}, and let $a\in(\mathbb{F}^\times)^m$ be such that $(\mathrm{LC}_a)$ holds. Then there is a nonzero polynomial $\Delta$ in $m$ variables, with coefficients in $\mathbb{F}$, such that
\[
\#\bigl\{x\in\mathcal{B}(P)^m:\ F_a(x)=\nu\ \text{and}\ \Delta(x)\ne 0\bigr\}\ll_{\mathbb{F},a,\mathbf{k},d}X^{m-K+2/d}
\]
uniformly for $\nu\in\mathbb{F}^t$ and $P\geqslant 1$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{lem:block}. With $B$ and $\mathcal{U}$ as above, the family \eqref{Y} is defined over $\mathbb{F}$. By Lemma~\ref{lem:descent}, Proposition~\ref{prop:uniform} applies over $\mathbb{F}$. It gives a dense open subset $\mathcal{Y}^\ast$ of the component $\mathcal{Y}^\circ$ and a constant $b$ such that $Y_{c,\nu}$ has at most $b$ points in $\mathcal{Y}^\ast$ with coordinates in $\mathbb{F}$, for all $(c,\nu)\in\mathbb{F}^{m+t}$. Define the polynomials $\Lambda$ and $\Delta$ over $\mathbb{F}$, and the integer $n_0$, as before.

Let $N$ be the number to be estimated, and let $M$ be the number of elements of $\mathcal{B}(P^{1/d})$, so that $M\asymp X^{1/d}$. We may suppose that $M\geqslant 2n_0$. Let $x$ be one of the points being counted. The polynomial $u\mapsto\Lambda(x-L(u),u)$ is nonzero and of degree at most $n_0$, so it vanishes at no more than $n_0M^{D-1}$ points of $\mathcal{B}(P^{1/d})^D$. For each of the remaining points $u$ of this set, of which there are at least $M^D/2$, put $c=x-L(u)$. Since the entries of $B$ are rational integers and $\|u_h^d\|_\infty\leqslant P$, the vector $c$ lies in $\mathcal{B}(C_6P)^m$, where $C_6$ depends only on $B$. Moreover, the point $[u:1]$ of $Y_{c,\nu}$ has coordinates in $\mathbb{F}$ and lies in $\mathcal{Y}^\ast$. The pair $(c,u)$ determines $x$, and for each $c$ there are at most $b$ such points $u$. Hence
\[
\tfrac12M^DN\leqslant b\cdot\#\mathcal{B}(C_6P)^m\ll X^m,
\]
and since $M^D\asymp X^{D/d}=X^{K-2/d}$ the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nf}]
Consider first case (ii). For each set $J$ of $m$ indices for which $(\mathrm{LC}_{a_J})$ holds, let $\Delta_J$ be the polynomial given by Lemma~\ref{lem:nfblock} for the vector $a_J$. As in the proof of Theorem~\ref{thm:general}, the solutions $z$ with $\Delta_J(z_J)\ne 0$ for some such $J$ number $O(X^{2K-m}X^{m-K+2/d})$. The remaining solutions lie on the closed subset $\mathcal{E}$ of $\mathbb{A}^{2K}$ defined by the vanishing of all these polynomials $\Delta_J(z_J)$, which has dimension at most $K$. By Lemma~\ref{lem:cartesian}, applied to the set $\mathcal{B}(P)$, it contains $O(X^K)$ points of $\mathcal{B}(P)^{2K}$.

Now consider case (i). When $K=1$ the system is the equation $a_1z_1+a_2z_2=\nu_1$, which has at most $\#\mathcal{B}(P)$ solutions in $\mathcal{B}(P)^2$. When $K\geqslant 2$ we take $m=\kappa$. Then \eqref{dcond} holds, because $d\geqslant 3$, and $(\mathrm{LC}_{a_J})$ holds for every set $J$ of $m$ indices, by Theorem~\ref{thm:LCplus}. So case (ii) applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nfmean}]
The first assertion is the case of Theorem~\ref{thm:nf}(i) in which $\nu=0$ and the vector $a$ has $K$ entries equal to $1$ and $K$ entries equal to $-1$. The second assertion follows as in \S\ref{sec:count}. For $s\geqslant K$ one uses the trivial bound $\#\mathcal{B}(P)\ll X$ for the exponential sum. For $1\leqslant s<K$ one applies H\"older's inequality between the moments of orders $2$ and $2K$, together with the bound $J_{1,\mathbf{k}}(P;\mathbb{F})\leqslant k_1\#\mathcal{B}(P)$. The latter holds because the equation $x_1^{k_1}=x_2^{k_1}$ has at most $k_1$ solutions $x_1$ in $\mathbb{F}$ for each $x_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nfweights}]
Suppose first that $K=1$. Then the system is the equation $a_1z_1+a_2z_2=\nu_1$, which has at most $\#\mathcal{A}$ solutions in $\mathcal{A}^2$, and the integral in the second assertion is the sum of the numbers $|\mathfrak{w}_x|^2$, by orthogonality. Suppose now that $K\geqslant 2$. The proofs of Theorems~\ref{thm:thin} and \ref{thm:weights} in \S\ref{sec:thin} apply, with the following changes. In place of \eqref{block}, Lemma~\ref{lem:nfblock} with $m=K$ supplies, for each set $J$ of $K$ indices for which $(\mathrm{LC}_{a_J})$ holds, a nonzero polynomial $\Delta_J$ such that the equation $F_{a_J}(x)=\nu'$ has $O(X^{2/d})$ solutions $x\in\mathcal{B}(P)^K$ with $\Delta_J(x)\ne 0$, uniformly for $\nu'\in\mathbb{F}^t$. Lemma~\ref{lem:cartesian} is applied to the set $\mathcal{A}$, which is a set of complex numbers by means of the fixed embedding of $\mathbb{F}$. This gives the first assertion. For the second, we apply the first with $\nu=0$ and with the vector $a$ whose first $K$ entries are $1$ and whose last $K$ entries are $-1$. In the proof of Theorem~\ref{thm:weights}, the orthogonality relation on $\mathbb{T}^t$ takes the place of \eqref{orth}, and the integer $j_0$ is defined by the condition $4^{j_0}\geqslant\#\mathcal{B}(P)$, so that again $j_0\ll\log 2X$.
\end{proof}

\section{Further remarks}\label{sec:remarks}

\subsection{Weights}
The factor $X^\varepsilon$ in the second estimate of Theorem~\ref{thm:weights} is removed in Corollary~\ref{cor:powers} when $t=1$ and $k_1\geqslant 3$. For the unweighted sum, Theorem~\ref{thm:main} removes it for every system when $s>K$. We have not examined whether it can be removed for general weights when $t\geqslant 2$. For the curve $(x,x^3)$, the unconditional estimate of \cite{HW2022} with $s=5$ carries the same factor.

\subsection{Other systems}
The geometric part of the argument uses only the homogeneity of the equations, and we expect it to apply to other systems, such as one diagonal form together with linear forms, whenever the analogue of $(\mathrm{LC}_a)$ can be verified for the blocks.

\subsection*{Statement on the use of artificial intelligence}
The second author used Claude (Anthropic) to prepare this paper, which builds on the uniformity argument of \cite{DW2026}. The authors have confirmed that the arguments of the proofs appear to be correct, and Lean formalisations are in progress.
\bibliographystyle{amsbracket}

\end{document}